\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,needspace}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
 pdftitle={A Uniform Finite-Volume Spectral Gap for SU(2) Yang–Mills Theory in 2+1 Dimensions},
 pdfauthor={Yu Tong},bookmarksnumbered=true,bookmarksopen=false,
 bookmarksdepth=3}
\usepackage[capitalise,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\su}{\mathrm{SU}(2)}
\newcommand{\mc}[1]{\mathcal{#1}}
\newcommand{\A}{\mathcal A}
\newcommand{\Q}{\mathcal Q}
\newcommand{\W}{\mathcal W}
\newcommand{\T}{\mathcal T}
\newcommand{\phys}{\mathrm{phys}}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\gap}{gap}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\sech}{sech}

\newcommand{\C}{\mathbb C}

\newcommand{\LL}{\mathcal L}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}

\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\title{A Uniform Finite-Volume Spectral Gap for\\[2pt]
SU(2) Yang--Mills Theory in \(2{+}1\) Dimensions}
\author{Yu Tong\thanks{GPT-6.3 Astra did all the work.}}
\date{}

\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
Consider the Kogut--Susskind Hamiltonian on a periodic square of
side $L$ with $N$ lattice intervals per side and continuous time.
We prove a positive lower bound on the physical excitation gap,
uniform in even $N\ge4$ and in $x=g^2L$ on compact subintervals of
$(0,\infty)$. To prepare the vacuum we first pin two spatially
averaged holonomies. The resulting gap, measured in units of $1/L$,
stays positive as $g^2L$ tends to zero and as we remove the pin at
the target size. The proof compares two time slices at positive
box size and two heat traces in a shrinking box. We have formalized
the spectral bounds in Lean. For fixed polynomial-time computable
$g^2L>0$ we give a quantum circuit which prepares the vacuum to
trace distance $\varepsilon$ at cost polynomial in $N$ and
$\log(1/\varepsilon)$. We compare the output with the ground state
in the full link Hilbert space.
\end{abstract}

\begingroup
\makeatletter
\renewcommand*\l@section{\addvspace{2pt}\@dottedtocline{1}{0pt}{1.9em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Put a pure $\su$ gauge theory on a square torus of side $L$ and
divide each side into $N$ intervals. Why might the excitation gap
tend to zero as we increase $N$? The smallest nonzero momentum
stays at $2\pi/L$. But the magnetic energy vanishes on every flat
connection, and on a torus these need not be gauge equivalent.
Put the same matrix on every horizontal link and the identity on
every vertical link. All plaquettes are trivial, yet the trace of
the holonomy around a horizontal cycle can take any value in
$[-2,2]$. How much energy does it cost to change this holonomy?
A bound on the nonzero momentum modes leaves the question open.

At fixed $N$ the configuration space is compact and the heat kernel
is strictly positive, so the vacuum is simple and isolated. The
difficulty is quantitative. Multiplying lower bounds for the
individual link kernels gives a bound that deteriorates rapidly
with $N$. We will identify a set of Euclidean histories of large
probability. Two spatial fields drawn independently from its
one-slice marginals can occur together in a single history at a
cost bounded uniformly in $N$.

There is a second reason to ask about the gap. Suppose we want
to prepare the vacuum on a quantum computer. We might start with
a small box, where the coupling is weak, and slowly increase the
size of the box. In the quadratic approximation the nonzero
momenta give harmonic oscillators. What state should we prepare
for the zero momentum modes? We will arrange that these modes,
too, are oscillators. Near the trivial field, the two holonomies around the torus supply
exactly the six missing real coordinates. We add an interaction
which favors the identity for both holonomies and turn it off
once the box has reached the desired size.

\subsection{The Hamiltonian and the three results}

We measure energies in units of
$g^2$ and lengths in units of $1/g^2$, and put
\[
                       x=g^2L,\qquad a=x/N .
\]
The sites are $\Lambda_N=(\Z/N\Z)^2$. Write $E_N$ for the positively
oriented nearest-neighbor links. A configuration $U$ assigns an
element of $G=\su$ to each link, with $U_{wv}=U_{vw}^{-1}$ on
reversal. We use product Haar probability $\Pi$ on $G^{E_N}$. A
gauge transformation $h\in G^{\Lambda_N}$ acts by
\[
                  (h\cdot U)_{vw}=h_vU_{vw}h_w^{-1}.
\]
The physical Hilbert space $\mc H_{\phys}$ is the invariant subspace
of $L^2(G^{E_N},\Pi)$. We use the bi-invariant metric for which
$\ii\sigma_j/2$, with $\sigma_j$ the Pauli matrices, are orthonormal.
Thus $G$ is a round three-sphere of radius two, and the positive
Casimir $-\Delta_e$ has eigenvalue $j(j+1)$ at spin $j$.

For a plaquette $p$ let $U_p$ be the ordered product around its
boundary, and let $\tr$ denote the two-dimensional trace, with
$\tr 1=2$. In these conventions the Kogut--Susskind Hamiltonian
\cite{KS} is
\begin{equation}\label{eq:H}
 H_{N,x}=-\frac12\sum_{e\in E_N}\Delta_e+
                 \frac{2}{a^2}\sum_{p}(2-\tr U_p).
\end{equation}
Each spatial plaquette occurs once. The gradient form on
$H^1(G^{E_N})$ and the bounded magnetic potential define a
self-adjoint operator commuting with the gauge transformations.
Write $E_0,E_1$ for its two lowest eigenvalues on $\mc H_{\phys}$,
counted with multiplicity.

\Needspace{3.5\baselineskip}
\pdfbookmark[3]{Theorem 1. The unmodified Hamiltonian}{mainthm1}
\begin{theorem}[The unmodified Hamiltonian]\label{thm:gap}
For every $0<x_0\le X<\infty$ there is a number $\gamma(x_0,X)>0$
such that
\begin{equation}\label{eq:gap}
       E_1(N,x)-E_0(N,x)\ \ge\ \gamma(x_0,X)
       \qquad (N\ge4\ \text{even},\quad x_0\le x\le X).
\end{equation}
\end{theorem}

Fix $g^2$ and $L$ and let $N$ tend to infinity through even
integers. The physical lattice spacing $L/N$ tends to zero, yet
every excitation costs at least $g^2\gamma(x,x)$ in energy.
There is no cutoff on the representations carried by a link.
Whether these lattice theories converge to a continuum theory
is a separate question.

To describe the preparation, it is convenient to measure energy
in units of the inverse side length. Put $D=-\sum_e\Delta_e$ and
$V=\sum_p(2-\tr U_p)$. We use the family
\begin{equation}\label{eq:family}
 \LL_{x,u}=xH_{N,x}+\frac{u}{x}P_N
          =\frac{x}{2}D+\frac{2N^2}{x}V+\frac{u}{x}P_N,
 \qquad 0\le u\le1 .
\end{equation}
Each occurrence of the gap below refers to the gauge-invariant
subspace unless we specify the full space. The lowest two energies
are always counted with multiplicity.

The pin $P_N$ depends on a fixed integer $m$. Represent $\su$ by
unit quaternions. At each of a sequence of spatial scales, replace a
link by an average of nearby transports with its endpoints held fixed.
Normalize the average by the $C^4$ rule in \cref{sec:pin}. On the
last lattice form the two straight transports $Y_1,Y_2$ once around
the torus from the origin. Set
\begin{equation}\label{eq:pin}
                 P_N=2\big(|Y_1-1|^2+|Y_2-1|^2\big).
\end{equation}
On a flat field these are the original holonomies. In general a
smoothed $Y_i$ can have length less than one. For this reason the
squared distance in \eqref{eq:pin} is important.

\Needspace{3.5\baselineskip}
\pdfbookmark[3]{Theorem 2. The preparation path}{mainthm2}
\begin{theorem}[The preparation path]\label{thm:path}
There is an integer $j_0$ such that for every integer $j\ge j_0$,
with $m=2^j\ge36$, and every $X>0$ there is a $\gamma(m,X)>0$ for which,
simultaneously for all even $N\ge4$,
\begin{align}
 \gap\LL_{x,1}&\ge\gamma(m,X) &&(0<x\le X),\label{eq:increase}\\
 \gap\LL_{X,u}&\ge\gamma(m,X) &&(0\le u\le1).\label{eq:remove}
\end{align}
Moreover there is an $x_*(m)>0$ independent of $N$ such that
\begin{equation}\label{eq:explicit}
          \gap\LL_{x,1}\ge \frac{\log 2}{41}>\frac1{60}
                       \qquad(0<x\le x_*(m)).
\end{equation}
\end{theorem}

The order of choices matters. We can choose $m$ before specifying
the target $X$. At zero pinning $\LL_{X,0}=XH_{N,X}$, so the
two operators have the same vacuum. The path visits $x$ arbitrarily
close to zero only with $u=1$. Nothing in \eqref{eq:increase}
asserts a uniform gap as $x\downarrow0$ on the lower edge of
\cref{fig:path}. We do not compute $j_0$ or $x_*(m)$.

\begin{figure}[htb]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(322,104)
\put(29,17){\vector(1,0){275}}
\put(29,17){\line(0,1){56}}
\put(29,81){\vector(0,1){17}}
\put(308,14){\makebox(10,8){$x$}}
\put(15,91){\makebox(10,8){$u$}}
\put(10,13){\makebox(12,8){$0$}}
\put(10,74){\makebox(12,8){$1$}}
\put(29,77){\circle{7}}
\thicklines
\put(33,77){\vector(1,0){108}}
\put(141,77){\line(1,0){98}}
\put(239,77){\circle*{5}}
\put(239,77){\vector(0,-1){35}}
\put(239,42){\line(0,-1){25}}
\put(239,17){\circle*{5}}
\put(232,0){\makebox(14,10){$X$}}
\put(48,85){\makebox(170,10){\small Increase the box size}}
\put(246,40){\makebox(72,13)[l]{\small Remove the pin}}
\put(80,27){\makebox(145,13){\small Unmodified Hamiltonian}}
\end{picture}
\caption{The two stages of preparation. The open circle is a limit.
The circuit starts at a small positive $x_i$ which depends on the
lattice size and the required precision.}\label{fig:path}
\end{figure}

\clearpage
\pdfbookmark[3]{Theorem 3. Quantum vacuum preparation}{mainthm3}
\begin{theorem}[Quantum vacuum preparation]\label{thm:circuit}
Fix a positive polynomial-time computable $X$. There is a uniform
family of quantum circuits which, for even $N\ge4$ and
$0<\varepsilon<1/4$, prepares the vacuum of $H_{N,X}$ with success
probability at least $2/3$. Conditional on success, the output
registers in the Peter--Weyl basis have trace distance at most
$\varepsilon$ from the vacuum in the full,
untruncated space $L^2(G^{E_N},\Pi)$. The number of elementary gates, the number of qubits, the classical
preprocessing time and the maximum spin on any link are bounded by
\[
                 \poly_X\big(N,1+\log(1/\varepsilon)\big).
\]
The circuit needs no oracle for the energy or the gap.
\end{theorem}

We give the circuit the integer $p=\lceil\log_2(1/\varepsilon)\rceil$
and require accuracy $2^{-p}$. Trace distance means half the trace
norm of the difference of the density operators. Polynomial-time
computability means that
we can obtain $b$ bits of $X$ in time polynomial in $b$. The
polynomial in the theorem is for each fixed $X$. In particular,
it gives no cost bound uniform in the volume. The program uses
one fixed integer depending on $X$ for which we prove existence
without giving a numerical value. In fact the success bit in our
construction can always be set to one. The error bound is on the
selected register after we discard the measurement records. We
allow a small component outside the physical space. This is why
we will need to control the charged sectors at the endpoint.

\subsection{How the two gaps enter the computation}

Consider a single oscillator of frequency $\omega$. Its partition
function at inverse temperature $t$ is
$Z(t)=e^{-t\omega/2}/(1-e^{-t\omega})$, so
\[
           \frac{Z(t)^2}{Z(2t)}
             =\frac{1+e^{-t\omega}}{1-e^{-t\omega}} .
\]
Two features of this formula survive in the interacting theory.
Any additive constant in the energy cancels. Also, if there are
two almost degenerate lowest levels, the ratio cannot be close
to one. In a small box we will exploit both facts. We keep the
pin while reducing the field to a Gaussian with a boundary condition
that implements the gauge projection. We shall need a common
normalization of the two traces, even for modes of frequency much
higher than the sampling rate.

For $x$ bounded away from zero the ratio may be quite large.
A uniform upper bound still limits the number of low levels.
To separate the lowest two, we ask how strongly the fields on
two opposite time slices can be correlated. A lower bound on
the joint density excludes a second nearly stationary state.
The bounded interaction $uP_N/x$ changes the comparison constants
by controlled factors on this range.

At the starting point we can prepare a Gaussian in coordinates
obtained by fixing a tree of links. Jordan, Lee and Preskill \cite{JLP} used adiabatic evolution
to turn a free vacuum into an interacting one in a scalar field
theory. In our gauge theory the analogous evolution also has
to remove the pin. The gap controls the time required for the
transport. It leaves two further
questions. How do we implement the spatially extended interaction
in a finite spin register? How do we improve the accuracy without
taking a number of time steps proportional to $1/\varepsilon$?
To see why these questions are related, imagine measuring the
energy of a trial state whose squared overlap with the vacuum is
$1/2$. An ideal energy measurement already prepares the exact
vacuum half the time. Which half? We do not know the vacuum
energy, but if we repeat the experiment on fresh systems, with
high probability the lowest energy we find is the right one.

Lin and Tong \cite{LT} discuss ground state preparation given
overlap and gap bounds, including how to proceed without knowing
the ground energy. Here we use slow evolution only to obtain
substantial overlap. We can afford a fairly coarse approximation
during this stage. All paths lead to the same local Hamiltonian,
for which every plaquette can change a link spin by at most
$1/2$. Bounds on changes of local quantum numbers are useful in
controlling the truncation of gauge theories \cite{TAMPS}. In
our case this simple rule implies an exponential tail for the
vacuum at the endpoint. We can then make the final energy
measurements very reliable at polynomial cost in the number of
bits of accuracy.

\subsection{Scope and relation to other results}

What happens if we now let $L$ tend to infinity? Our lower bound
could tend to zero. In their formulation of the Yang--Mills
existence and mass gap problem, Jaffe and Witten \cite{JW} ask for a
nontrivial quantum theory on $\R^4$ for each compact simple gauge
group, with a positive gap above the vacuum. They point out that a
gap uniform in the volume could itself help in constructing the
infinite-volume limit. Here we study the dependence of the gap on
the lattice spacing at finite volume, in one fewer spacetime
dimension.

Why might gauge invariance help to produce a gap? Feynman
\cite{Feynman} considered this question for the pure $\su$ theory in
two spatial dimensions. The kinetic energy measures how rapidly a
wave functional varies as we change the connection. Since a physical
wave functional is constant along each gauge orbit, the relevant
distance is the distance \emph{between} orbits. Singer \cite{Singer}
studied the geometry of this space. Moncrief, Marini and Maitra
\cite{MMM} and Mondal \cite{Mondal} investigated a curvature
criterion that also takes account of the ground-state density.
Karabali, Kim and Nair \cite{KKN} studied the kinetic operator in
gauge-invariant variables on the plane. Nair \cite{Nair} has
recently outlined an approach based on a lower bound for the
Laplacian in these variables.

In a periodic box the flat connections of our opening example make
the spatially constant modes especially important. L\"uscher
\cite{LuscherBox} and Koller and van Baal \cite{KvB} studied the
spectrum on a spatial three-torus by retaining these modes in an
effective Hamiltonian. Another way to look for the first excited
state is to measure a Euclidean correlation function. Let $\Omega$
be the normalized vacuum and let $A$ be a bounded gauge-invariant
observable with zero vacuum expectation. In an orthonormal energy
basis $\psi_0=\Omega,\psi_1,\ldots$ of $\mc H_{\phys}$,
\[
 \langle A\Omega,e^{-t(H_{N,x}-E_0)}A\Omega\rangle
  =\sum_{n\ge1}e^{-t(E_n-E_0)}|\langle\psi_n,A\Omega\rangle|^2 .
\]
For numerical studies of the $2+1$ dimensional spectrum by this
method see Teper \cite{Teper} and, for twisted boundary conditions,
Garc\'ia P\'erez, Gonz\'alez-Arroyo, Koren and Okawa~\cite{Twist}.

How do we know that $A\Omega$ has any overlap with the first excited
state? Suppose we multiply each horizontal link crossing a fixed
vertical cut of our torus by $-1$. This operation leaves every
plaquette unchanged but reverses the sign of the trace around a
horizontal cycle. It commutes with $H_{N,x}$, so the unique positive
vacuum is even. A state odd under this symmetry carries electric
flux in the sense of 't~Hooft \cite{tHooft}. Every product of
plaquette traces acting on the vacuum misses this entire sector. We
will compare the joint law of \emph{all} the spatial links at two
Euclidean times with a product of one-slice laws. A single time
separation of order one in our units will suffice to bound the
excitation energy in every sector.

In the continuum one can go much further and use correlation
functions to construct the Hilbert space and the Hamiltonian.
Wightman's reconstruction theorem \cite{Wightman} starts from vacuum
expectation values in Minkowski spacetime. Osterwalder and Schrader
\cite{OS1,OS2} gave conditions under which Euclidean correlation
functions determine such a theory. For accounts of the constructive
and probabilistic approaches see Glimm and Jaffe \cite{GJ} and
Chatterjee \cite{ChatSurvey}.

For the gauge theory of Yang and Mills \cite{YM}, Wilson's lattice
formulation \cite{Wilson} makes it possible to keep exact gauge
invariance while introducing a short-distance cutoff. L\"uscher
\cite{Luscher} constructed a positive transfer matrix. Osterwalder
and Seiler \cite{OSe} proved physical positivity and, at strong
coupling, established the infinite-volume limit and a confinement
bound. Brydges, Fr\"ohlich and Seiler \cite{BFS} developed
diamagnetic inequalities for lattice gauge theories. Borgs
\cite{Borgs} treated continuous time and proved confinement at
strong coupling and low temperature.

In taking the thermodynamic limit one holds the lattice couplings
fixed while increasing the number of sites. By studying Langevin
dynamics, Shen, R.~Zhu and X.~Zhu \cite{SZZ} proved exponential
decay of correlations in the infinite-volume theory at strong
coupling. In three dimensions Shen \cite{Shen} obtained decay of
plaquette correlations for an arbitrary inverse coupling in one
plaquette orientation, provided the other two are sufficiently
small. Our question requires varying the lattice couplings. In
\eqref{eq:H} the coefficient of the magnetic term grows like
$a^{-2}$ as we refine the spatial lattice. A strong-coupling
expansion about independent links does not cover this regime.

The dependence on dimension is particularly striking for compact
$\mathrm{U}(1)$. Polyakov \cite{Polyakov} argued for confinement in
$2+1$ dimensions. G\"opfert and Mack \cite{GM} proved confinement at
every coupling for the three-dimensional Villain action. In four
dimensions Fr\"ohlich and Spencer \cite{FS} proved the existence of
a massless phase.

How is confinement related to a spectral gap? One test for
confinement is an area law. It bounds the absolute value of the
expectation of a rectangular Wilson loop by $C e^{-cS}$, where
$S$ is the area of the rectangle and $c>0$. Chatterjee
\cite{ChatConf} gives a sufficient condition for such a bound
when the center of the gauge group is nontrivial. He requires
exponential decay of correlations uniformly over boundary
conditions. Our estimate concerns only periodic fields.

How does one describe a gauge field when the cutoff is removed? The
simplest case is that of two \emph{Euclidean} dimensions. Atiyah and
Bott \cite{AB} studied the Yang--Mills functional on a Riemann
surface by Morse theory. Witten \cite{Witten} used the quantum
theory to compute volumes of moduli spaces of flat connections.
Gross, King and Sengupta \cite{GKS} constructed parallel transport
by stochastic integration, Driver \cite{Driver} proved lattice
convergence on the plane, and L\'evy \cite{Levy} constructed random
holonomies on compact surfaces. Dang and Nohra \cite{DN} have
studied the common scaling limit of a class of lattice actions on
such surfaces.

In three Euclidean dimensions a field as rough as the Gaussian free
field cannot simply be integrated along a curve. Following work of
Charalambous and Gross \cite{CG}, Cao and Chatterjee \cite{CC} used
Yang--Mills heat flow to describe distributional gauge orbits on the
three-torus and to regularize Wilson loops. Chandra, Chevyrev,
Hairer and Shen \cite{CCHS} constructed the stochastic quantization
dynamics of the three-dimensional Yang--Mills--Higgs system on gauge
orbits up to possible explosion. The auxiliary time in this
construction parametrizes a process on three-dimensional fields. In
our problem $e^{-tH_{N,x}}$ propagates a field on a two-dimensional
spatial slice through Euclidean time $t$.

Our treatment of short distances is closest to Ba{\l}aban's work on
block transformations and ultraviolet stability for Euclidean
lattice gauge theories in three and four dimensions
\cite{BalabanProp,Balaban,Balaban4}. Federbush \cite{Fed} developed
a related choice of field variables at successive resolutions.
Magnen, Rivasseau and S\'en\'eor \cite{MRS} studied the
four-dimensional theory with a fixed infrared cutoff. Dybalski,
Tanimoto and Stottmeister~\cite{DST} discuss Ba{\l}aban's approach
to the mass gap problem.

The four-dimensional construction formalized in Lean by OpenAI
\cite{OpenAIYM} illustrates the distinction between the two limits.
According to the assessment by Douglas, Jaffe, Nissim and
Rajasekaran~\cite{Assessment}, one first takes the continuum limit
of Wilson lattice correlations at fixed volume. One then takes an
infinite-volume limit along a subsequence and reconstructs a quantum
field theory in each pure phase. Uniqueness of the infinite-volume
limit and the mass gap remain open.

For the Kogut--Susskind Hamiltonian in $2+1$ dimensions, a recent
preprint by Cohen \cite{Cohen} studies the change in the logarithm
of the partition function when all three periods are doubled. We
will double only the time period, keeping the spatial lattice fixed.
In the ratio of traces in \eqref{eq:cap} the vacuum energy then
cancels. An upper bound on this ratio limits the number of low-lying
states. A bound of this kind can still allow the two lowest energies
to approach one another. To separate them we need to know how the
fields at the two observation times are correlated.

For this reason we keep track of the averaging map as we integrate
out short-distance fluctuations. We sample the exact heat kernel at
selected times, average spatial transports and retain the averaged
spatial field on those time slices. The quadratic problem is then a
Maxwell problem with constraints on the boundaries of time slabs. We
will also need to join two independently drawn fields on the coarse
lattice. Here the small-curvature principle familiar from
Uhlenbeck's gauge theorem \cite{Uhlenbeck} has a simple lattice
counterpart. In \cref{sec:bands} we construct the required gauges by
parallel transport and extension on cells.

\subsection{Organization and formal verification}

\Cref{sec:spectrum,sec:histories,sec:bands} prove the gap on
compact positive intervals from one proposition on Euclidean
histories. \Cref{sec:linear,sec:fiber,sec:iteration,sec:initial,sec:tails}
prove that proposition. The same estimates apply in the shrinking
boxes used in \cref{sec:weak,sec:layers,sec:shrink}. The direct
oscillator estimate of \cref{sec:well} has two uses. It covers the
coarser lattices in a small box and identifies the wave function
used to start the circuit. Readers interested primarily in the
algorithm can proceed from \cref{thm:gap,thm:path} to
\cref{sec:well,sec:prep,sec:circuits,sec:precision}.

We have formalized the two spectral bounds in Lean~4.37.1
\cite{Lean}. The source, build instructions and independent
kernel checks are available at
\begin{center}
\url{https://github.com/YuTong94/KogutSusskindGroundState}
\end{center}
The following declarations, relative to the namespace
\texttt{KSVacuum.Physical}, give the precise statements.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Declaration \\
\midrule
Unmodified gap, \eqref{eq:gap} &
\href{https://github.com/YuTong94/KogutSusskindGroundState/blob/6d35c5eaeecb4fc881ac6a1551f310dc5f74f6b8/KSVacuum/PhysicalUniformGap.lean}{\texttt{UniformGap.theorem\_one}}\\
Both stages, \eqref{eq:increase} and \eqref{eq:remove} &
\href{https://github.com/YuTong94/KogutSusskindGroundState/blob/6d35c5eaeecb4fc881ac6a1551f310dc5f74f6b8/KSVacuum/PhysicalPinnedGap.lean}{\texttt{FixedBox.theorem\_one}}\\
Small box, \eqref{eq:explicit} &
\href{https://github.com/YuTong94/KogutSusskindGroundState/blob/6d35c5eaeecb4fc881ac6a1551f310dc5f74f6b8/KSVacuum/WeakGaussianAll.lean}{\texttt{eventual\_floor}}\\
Operator form of \cref{thm:path} &
\href{https://github.com/YuTong94/KogutSusskindGroundState/blob/6d35c5eaeecb4fc881ac6a1551f310dc5f74f6b8/KSVacuum/PhysicalPinnedPath.lean}{\texttt{FixedBox.theorem\_one\_operator}}\\
\bottomrule
\end{tabular}
\end{center}
The last result identifies the variational spacing with the
distance from the simple lowest energy to the rest of the complex
spectrum. The proof of \cref{thm:circuit} is in
\cref{sec:prep,sec:circuits,sec:precision} and is given in prose.

\section{Two slices of a Euclidean time circle}\label{sec:spectrum}

Write $H=H_{N,x}$ and let $\mc P$ be the orthogonal projection onto
$\mc H_{\phys}$, obtained by integrating over the vertex gauges.
At positive time the free heat operator is trace class. Indeed its
one-link trace is
$\sum_{j=0,1/2,\ldots}(2j+1)^2 e^{-t j(j+1)/2}$, and at fixed
$N$ we take a finite product. The magnetic potential is nonnegative
and bounded. A bounded perturbation preserves compact resolvent,
and the min--max principle bounds the heat trace of $H$ by the
free trace. By the Feynman--Kac formula
its heat kernel is bounded below by the free kernel times the
exponential of $-t$ times the maximum potential. The one-link kernel
is strictly positive, as follows also by composing its small-time
lower bound in \eqref{eq:heat}. This proves strict positivity on the
product space.

A real ground state with nonzero parts of both signs would have a
strictly larger heat pairing on replacing it by its absolute value.
Hence a real ground state has one sign, and the kernel equation makes
it strictly positive up to an overall sign. Two such states cannot
be orthogonal. Since $H$ is real, the complex ground space is also
one dimensional. Each gauge transformation preserves the positive
normalized ground state, so it belongs to $\mc H_{\phys}$.

This reasoning applies at fixed $N,x$ to \eqref{eq:family} as
well. The pin is a nonnegative bounded gauge-invariant multiplier.
To see explicitly which operator is involved, take the product
basis of link matrix elements, with label $i$ specifying spins
$j_e$ and matrix indices, and put $d_i=\sum_e j_e(j_e+1)$.
The electric term is diagonal in this basis. If $c_i(f)$ are the
coefficients, the physical form domain and operator domain are,
respectively, the invariant vectors for which
\[
 \sum_i d_i|c_i(f)|^2<\infty,\qquad
 \sum_i d_i^2|c_i(f)|^2<\infty .
\]
Indeed the electric form is the sum of squared link gradients,
and bounded self-adjoint multiplication leaves the two domains
unchanged. The projection onto the physical subspace commutes
with both terms. On the operator domain,
\[
 c_i(\LL_{x,u} f)=\tfrac{x}{2}d_i c_i(f)
                  +c_i\big((2N^2 V+uP_N)f/x\big).
\]
The coefficients here run over all product modes. In particular
a finite spin cutoff in the circuit will be an approximation to
a specified operator. The formulas for the matrix elements are
given in \cref{sec:pw}.

For a circle of circumference $T$ put
\[
 Z(T)=\Tr_{\phys} e^{-TH},\qquad
 Q(T)=e^{TE_0} Z(T)=\sum_{n\ge0}e^{-T(E_n-E_0)} .
\]
Here the $E_n$ are the physical energies of $H$. Let $K(U,V)$
be the kernel of $\mc P e^{-\tau(H-E_0)}$ on the full space.
It is real, symmetric and nonnegative, and the operator has norm
one. Cutting a circle of length $2\tau$ at $0$ and $\tau$ gives
the probability measure
\begin{equation}\label{eq:opposite}
 \mu_{12}(\dd U,\dd V)=
       \frac{K(U,V)^2}{Q(2\tau)}\,\dd\Pi(U)\,\dd\Pi(V).
\end{equation}
In fact each half contributes one kernel and $\mc P^2=\mc P$.
The vacuum energy cancels in the ratio. We write $\mu_1,\mu_2$
for the two marginals.

Suppose the first two eigenvalues of $K$ were both close to one.
In the space they span we could form a wave function with comparable
positive and negative parts. The kernel would have to transmit very
little amplitude between the two parts, since changing their relative
sign could hardly increase the heat pairing. The following lemma
quantifies the obstruction to this behavior.

\Needspace{3.5\baselineskip}
\begin{lemma}\label[lemma]{lem:gap}
Let $0<\tau\le2$ and $Q(2\tau)\le C_*$. Suppose there are
subprobability measures $\nu_i\le\mu_i$, $i=1,2$, and $c_*>0$ such
that
\begin{equation}\label{eq:target}
   C_*(1-\nu_i(1))\le 10^{-6},\qquad
   \mu_{12}\ge c_*\,\nu_1\otimes\nu_2 .
\end{equation}
Here $\nu_i(1)$ is the total mass. Then
\[
             \gap H\ge
             \min\left\{\frac1{200},\frac{18}{25}
                                      \sqrt{\frac{c_*}{C_*}}\right\}.
\]
\end{lemma}
\begin{proof}
Set $Q=Q(2\tau)$ and define nonnegative functions by
\[
 h_0(U)^2=\int K(U,V)^2\,\dd\Pi(V),\qquad
 h_i(U)^2=Q\,\frac{\mathrm d\nu_i}{\mathrm d\Pi}(U).
\]
Both marginals of \eqref{eq:opposite} have density $h_0^2/Q$.
Consequently $h_i\le h_0$ almost everywhere and
\[
 \|h_0-h_i\|_2^2\le\int(h_0^2-h_i^2)\,\dd\Pi
             =Q(1-\nu_i(1))\le10^{-6}.
\]
Taking square roots of the density inequality in \eqref{eq:target}
gives
\begin{equation}\label{eq:rank}
          K(U,V)\ge\sqrt{c_*/C_*}\,h_1(U)h_2(V)
\end{equation}
almost everywhere.

Put $\zeta=e^{-\tau(E_1-E_0)}$. In the real span of the first two
eigenfunctions take a unit vector $f=f_+-f_-$ with
$\|f_+\|_2^2=\|f_-\|_2^2=1/2$, where $f_\pm=\max(\pm f,0)$.
Such a vector exists since the difference of the two squared norms
changes sign along a semicircle from a vector to its negative.
Then $\ip{f}{Kf}\ge\zeta$. If $\zeta\ge0.99$, each of
$\ip{f_\pm}{K f_\pm}$ is at least $0.49$. Indeed the other
self-pairing is at most $1/2$ and the cross pairing is nonnegative.
By Cauchy--Schwarz in each row of $K$,
\[
   0.49\le \ip{f_\pm}{K f_\pm}
       \le 2^{-1/2}\int f_\pm h_0\,\dd\Pi .
\]
It follows that $\int f_\pm h_i\,\dd\Pi\ge0.6$. Using \eqref{eq:rank}
we now obtain
\[
  1-\zeta
  \ \ge\ \ip{|f|}{K|f|}-\ip{f}{Kf}
  \ =\ 4\ip{f_+}{K f_-}
  \ \ge\ 4(0.6)^2\sqrt{c_*/C_*}.
\]
For $\zeta<0.99$ we have $1-\zeta>0.01$. The claim follows from
$-\log\zeta\ge1-\zeta$ and $\tau\le2$.
\end{proof}

Two features of the lemma will be useful. First, we can bound the
shifted trace without determining $E_0$. Since $Q$ is nonincreasing,
\begin{equation}\label{eq:cap}
 Q(2\tau)\le \frac{Q(2\tau)^2}{Q(4\tau)}
             =\frac{Z(2\tau)^2}{Z(4\tau)}.
\end{equation}
Any term in $\log Z(T)$ proportional to $T$, however large, drops
out. Second, the amount of probability we may discard in
\eqref{eq:target} depends only on $C_*$. We can fix this tolerance
before we find out how small $c_*$ is. We shall use one scale to
bound \eqref{eq:cap} and a second, finer scale to obtain
\eqref{eq:target}.

\section{Fields at successive scales}\label{sec:histories}

\subsection{The measure and the averaging map}\label{sec:average}

We use unit quaternions for $G$ and write $e(A)=\exp(A/2)$ for
the group element with angle $A\in\R^3$, regarded as an imaginary
quaternion. Thus $d_G(e(A),1)=|A|$ for $|A|\le2\pi$, and
\[
 q(U)=1-\tfrac12\tr U=\tfrac12|U-1|^2
      =2\sin^2\!\left(\frac{d_G(U,1)}4\right).
\]
In particular $q$ is comparable to squared distance on all of $G$.
Write $V_0(U)=4\sum_{p\ {\rm spatial}}q(U_p)$, so that
$H=-\Delta/2+V_0/a^2$ with $\Delta=\sum_e\Delta_e$.

Fix a small number $c>0$. For $T/(ca)=n_t$ integral let
$K_{a,c}$ be the kernel of $e^{-caH}$ on the full configuration
space. Denote by $U_j$ the spatial field at time $jca$, and by
$g_j(v)$ a temporal link from $(v,j)$ to $(v,j+1)$. Use the
following measure on the spacetime links, with $U_{n_t}=U_0$,
\begin{equation}\label{eq:ring}
  \dd\mathcal M_T=
  \prod_{j=0}^{n_t-1} K_{a,c}(U_j,g_j\cdot U_{j+1})\,\dd\Pi_a .
\end{equation}
Here $\Pi_a$ is product Haar probability on \emph{all} spatial and
temporal links. Integrating over $g_j$ inserts the gauge projection
at that step. Since it commutes with the heat operator, the mass of
$\mc M_T$ is exactly $Z(T)$. We denote the probability measure by
$\mu=\mc M_T/Z(T)$. For $T=2\tau$ its projection to the two
opposite spatial planes is \eqref{eq:opposite} whenever $\tau$ is
a sampling time. There is no time discretization error in
\eqref{eq:ring}.

We describe the coarsening of the sampled field. Fix a sufficiently
large power of two $m$. The choice of $m$ will be independent of
$x_0$ and $X$. On a square let $N_1=32m^j$
be maximal subject to $mN_1\le N$, and put $n=\lfloor N/N_1\rfloor$.
If there is no such $N_1$ with $j\ge0$, we keep the original
lattice. Otherwise $m\le n<m^2$. For the first step retain the spatial sites whose
coordinates lie at the knots
\[
      p_i=\lfloor iN/N_1\rfloor,\qquad p_{i+N_1}=p_i+N .
\]
The intervals have lengths $n$ and $n+1$. Retain every $n$th
time plane. Subsequent steps group $m$ intervals in each direction.
The nominal spatial spacings are
\[
            a,\quad na,\quad nma,\quad \dots,\quad nm^ja .
\]
At spacing $z$ the temporal spacing is $cz$ and the actual spatial
widths lie in $[z,(1+1/n)z]$. We stop at a listed spacing $b$
and choose $T$ so that $T/(cb)$ is a multiple of 32. For $N\ge32m$ the last possible spacing
is at least $x/64$, since $n\ge (N/N_1)/2$. Thus any fixed threshold
sufficiently small compared with $x_0$ lies below the last possible
spacing, and for large $N$ at least one step fits below the threshold.

Call the fine field at a step the child and the coarse field its
parent. In a step from $z$ to $z'=lz$, the ratio $l$ is $n$ or $m$.
Consider a parent link from an anchor $v$ to the next anchor $w$.
Average the child transports along the paths
\begin{equation}\label{eq:paths}
          v\longrightarrow v+s\longrightarrow w+s
                     \longrightarrow w,\qquad s=(s_1,s_2,0).
\end{equation}
A connector takes direction one and then direction two, with the
appropriate signs. The last leg is the reverse of the connector
out of $w$. The middle leg is straight. The two offsets are
independent with the same probabilities
\[
               h_l(t)=\frac{(l-|t|)_+}{l^2},\qquad t\in\Z .
\]
Average as vectors in $\R^4$, then divide by the length of the
mean. If the mean vanishes take the unshifted transport. Use the
inverse on the reversed link. This rule, denoted by $\mc B$, is
Borel and gauge covariant at the anchors. It applies also to
temporal links. The absence of time offsets is important. The
coarse spatial field on a retained plane depends only on the
spatial links of that plane.

\subsection{The two spatial holonomies}\label{sec:pin}

What should we do with an average very close to zero? The map
$\mc B$ is useful for integration, but its derivative can then
be very large. We make a different choice for the Hamiltonian.
Starting on a spatial plane, perform exactly the sequence of
spatial reductions just specified, all the way to count 32 if
there is a reduction. At each step take the same weighted sum $q$
of the words \eqref{eq:paths}, using quaternion conjugation for
a reversed edge, and put
\begin{equation}\label{eq:smoothing}
 \begin{split}
  \mc B_{\rm sm}(q)&=q/h(|q|),\\
  h(t)&=\tfrac12+\tfrac1{10}\sum_{k=0}^{10}
        \binom{10}k v^k(1-v)^{10-k}(k/10-1/2)_+,
       \qquad v=10t-\tfrac92
 \end{split}
\end{equation}
for $9/20\le t\le11/20$. Use $h(t)=1/2$ below the interval and
$h(t)=t$ above it. The polynomial is a Bernstein average of the
positive part. Convexity gives $h(t)\ge\max(1/2,t)$. At the lower
end the correction to the constant vanishes to order six. By
symmetry the correction to the linear function does the same
at the upper end. In particular the rule is $C^4$ even at the
joins, and near $q=0$ it is linear.

Take the ordered product from the origin along each positive
coordinate axis, closing after exactly one turn of the last
lattice. These products are the $Y_i$ of \eqref{eq:pin}. Each
averaged link transforms by multiplication by the two endpoint
gauges, and the $Y_i$ transform by conjugation. Since every link
has norm at most one, $0\le P_N\le16$. If the field is flat, all
the detours are equal to the straight transport by commuting steps
on the cover. The reductions then preserve the two holonomies
exactly.

For example take a constant horizontal link $e(z/N)$ and vertical
link $1$. Its potential $V$ vanishes, while
$P_N=2|e(z)-1|^2=|z|^2/2+O(|z|^4)$ near the identity. At $z=0$ the
tangent vector that varies $z$ has squared norm $N^2|dz/N|^2=|dz|^2$.
Thus the restoring force acts at order one in the coordinates of
unit kinetic norm. In \cref{sec:well} we check that mixing with
the nonconstant modes does not destroy this bound.

For the comparison with the spacetime integrals, consider a step
from a field whose plaquette distances are at most $\Delta$. The
loop formed by a detour and the reverse straight segment can be
filled using at most $C l^2$ faces, by interchanging adjacent
coordinate steps. Its transport has distance at most $C l^2\Delta$
from the identity by bi-invariance. Consequently if $l^2\Delta$
is sufficiently small the mean has length at least $11/20$ and the
two rules agree. Hence on a history regular through a sufficiently fine stopping
scale $b$, all the child tests up to $b$ ensure agreement. We
can compute the pin from the field at $b$ by applying the remaining
smoothed reductions.

\subsection{Two ranges of box sizes}\label{sec:boxes}

Let $U^z$ be the fields so obtained by exact averaging, $v_z$ the number of spacetime
sites at scale $z$, and $\Pi_z$ product Haar probability on the
$3v_z$ links. We shall also need spatial rectangles with arbitrary
periodic sequences of first lengths $n,n+1$ on the two axes,
including the case of equal lengths, and grids with every ratio
equal to $m$. The microscopic spacing remains $a$. Write $L_1,L_2,L_3$ for the physical
periods in the three directions, including $L_3=T$. We shall use
two ranges.
\begin{enumerate}
\item In the compact range all three periods lie in a fixed compact
subinterval of $(0,\infty)$, and $b$ is sufficiently small.
\item In the shrinking range all three periods lie between $d_-x$
and $d_+x$ for fixed $0<d_-<d_+$. Here $x\downarrow0$,
$R=\log(1/x)$ and $b\le x/R^2$.
\end{enumerate}
We require the counts in all three directions to be multiples
of 32 at the stopping scale. The unequal first step allows
microscopic spatial counts which are not multiples of 32. Uniformly
over these grids,
\begin{equation}\label{eq:volumes}
 v_z\asymp L_1 L_2 L_3 z^{-3},\qquad
 \frac{v_z}{v_b}\le C(b/z)^3,\qquad
 \sum_{z\le b}v_z z^4\le C v_b b^4 .
\end{equation}
Sums over $z$ run over the listed spacings. Distances in cells
at a given scale are measured in lattice steps, using the maximum
of the coordinate distances and the shorter distances on a torus.
Constants may depend on the chosen ranges. We use $C_m$ for
constants that may also depend on $c$ and $m$, hence on the finite
set of allowed ratios. A fixed enlargement of either range is
allowed by adjusting the thresholds.

We record the separation between the period and a logarithmic
number of steps. In the compact range the shortest period in steps
at scale $z$ is at least $c_0/z$. In the shrinking range it is at
least $c_0 w$ with $w=x/z\ge R^2$, and
\[
       \log(1/z)=R+\log w\le\sqrt w+\log w=o(w).
\]
Thus for the shortest period $P_{\min}$ in lattice steps, in either
range and at every retained scale, we have
\begin{equation}\label{eq:periodseparation}
     e^{-\epsilon P_{\min}}=O(z^k)
     \qquad\text{for every fixed }\epsilon>0,\ k>0.
\end{equation}
This is the place where having many cells across a small box is
useful. The total volume of the box may be vanishingly small.

\subsection{Regular histories}

A typical small fluctuation in an angle with quadratic action of
order $1/z$ has size $\sqrt z$. We allow a slightly larger angle.
Set
\[
          \eta=\frac{49}{100},\qquad \kappa=1-2\eta=\frac1{50}.
\]
For $0<\rho\le1$ a field at spacing $z$ is $\rho$-regular if
$d_G(U_p,1)\le\rho z^\eta$ on every spacetime plaquette. Let
$\A_b^\rho$ be the event that all the fields through $b$ are
$\rho$-regular, including $U^a$ and $U^b$. We say simply
\emph{regular} for $\rho=1$. A history is a sequence of fields,
one at each spacing. We use the same symbols $\mc M_T,\mu$ for
the induced measures on histories. Under these measures each
parent is the average of its child.

The next proposition collects the short-distance estimates. One
of them describes how to generate finer fields given a coarse one.
This will let us observe microscopic links even after using a
coarse description of the partition function.

\Needspace{3.5\baselineskip}
\begin{proposition}\label[proposition]{prop:histories}
Fix $c>0$ sufficiently small and then take any sufficiently large
power of two $m$. For each fixed $0<\rho\le1$ the following estimates
hold in both ranges of \cref{sec:boxes}, for sufficiently small
$b$ in the compact range and sufficiently small $x$ in the
shrinking range.
All bounds are independent of $a$, the number of steps and the
allowed periods.

\emph{(i)} For any face $p$ at any listed $z\le b$,
\begin{equation}\label{eq:tails}
 \begin{split}
 \mu\{d_G((U^z)_p,1)>\rho z^\eta\}&\le e^{-c_\rho z^{-\kappa}},\\
 \mu((\A_b^\rho)^c)&\le C_\rho v_b e^{-c'_\rho b^{-\kappa}} .
 \end{split}
\end{equation}

\emph{(ii)} The image under $U^b$ of $\mc M_T$ restricted to
$\A_b^1$ has density, relative to $\Pi_b$, equal on the regular
fields to
\begin{equation}\label{eq:density-main}
            \exp\{T A_b-S_b(B)+O(v_b b^4)\}
\end{equation}
and zero elsewhere. At fixed spatial grid, spacings and $c$, the
number $A_b$ is independent of $T$. The action $S_b$ is gauge
invariant and satisfies
\begin{equation}\label{eq:floor}
 \begin{aligned}
   -C_m v_b\le S_b(B)&\le C_m v_b/b
                    &&\text{on regular fields},\\
          |S_b(B)|&\le C_m v_b
                    &&\text{if }\max_e d_G(B_e,1)\le\sqrt b .
 \end{aligned}
\end{equation}

More precisely, if $\chi_X$ denotes the local tree logarithms of
\cref{sec:fiber} and $F_{b,X}$ the dimensionless Maxwell energy
in the cell at $X$ of \cref{cor:cells}, then on regular fields
\begin{equation}\label{eq:quadratic-density}
       S_b(B)=b^{-1}\sum_{X\bmod\Lambda}
           F_{b,X}(\chi_X(B),\chi_X(B))+O_m(v_b b^{47/100}).
\end{equation}
The forms are evaluated on the cover, including all images of
their arguments. The error tends to zero in the shrinking range
when $b>x/(mR^2)$, since then $v_b=O_m(R^6)$.

\emph{(iii)} There is a probability law $\lambda$ on histories,
starting from $\Pi_b$ and proceeding towards finer scales, such that
on $\A_b^1$
\begin{equation}\label{eq:ratio-main}
        \frac{\mathrm d(\mc M_T|_{\A_b^1})}
             {\mathrm d(\lambda|_{\A_b^1})}
        =\exp\{T A_b-S_b(U^b)+O(v_b b^4)\}.
\end{equation}
In a step from a regular parent $B$ at $z'=lz$ to the child at $z$,
sample independent internal vertex gauges with Haar law and a
vector $y$ in a fixed product of intervals with density
\begin{equation}\label{eq:cube-law}
       \frac{\exp(-\mc E_B(y)/z)}
            {\int_{\mc C}\exp(-\mc E_B(y')/z)\,\dd y'}\,\dd y
                   \qquad (y\in\mc C).
\end{equation}
The coordinate labels are attached to parent cells with bounded
multiplicity. There are $6(v_z-v_{z'})$ scalar coordinates.
The child links are functions of the parent links, coordinates
and gauges within a fixed distance in parent cells. The tests of
child regularity are independent of the internal gauges.

For some $g_*,\alpha>0$ the smooth energies on the cubes satisfy
\begin{equation}\label{eq:local-bounds}
 \mc E_B''\ge g_* I,\qquad
 \sup_i\sum_j e^{\alpha d(i,j)}
           \sup_y|\partial_{ij}\mc E_B|
       +\sup_i\sum_{j,k}\sup_y|\partial_{ijk}\mc E_B|\le C_m .
\end{equation}
If two regular parents agree within distance $D$ of $i$, then
\begin{equation}\label{eq:ext}
 \sup_y |\partial_i(\mc E_B-\mc E_{\widetilde B})(y)|
                         \le C_m e^{-\alpha D}.
\end{equation}
The minimum $y_B$ has a fixed positive distance from every face
of the cube. For some $b_0>0$, $\|y-y_B\|_\infty\le b_0 z^\eta$
ensures a regular child. If parent and child are both
$\rho$-regular, then
\begin{equation}\label{eq:thin}
             \|y-y_B\|_\infty\le C_m(\rho z^\eta+z).
\end{equation}
The constants in these last estimates can be chosen independently
of $\rho$.
\end{proposition}

The error in \eqref{eq:ratio-main} may depend on the whole history.
An estimate of the density of $U^b$ alone would not imply it. We
prove \cref{prop:histories} in \cref{sec:linear,sec:fiber,sec:iteration,sec:initial,sec:tails}.
First we use it to isolate the long-distance part of the argument.

\subsection{Choosing the two scales}

From now until the end of \cref{sec:bands} we work on the square
with $x_0\le x\le X$. Take $b_1$ to be the largest listed spacing
at most a fixed small $b_*$. For all sufficiently large $N$,
$b_*/m\le b_1\le b_*$. Choose
\[
      \tau=32c b_1\left\lceil\frac{1}{32c b_1}\right\rceil
           \in[1,2].
\]
For the extension to all pin strengths reserve the factor
$D_*=\exp(64/x_0^2)$, an upper bound on
$\exp(2\tau\cdot16/x_0^2)$.
The two circumferences $2\tau$ and $4\tau$ use the same spatial
grid and the same sequence of spacings. Their final counts in
time are multiples of 32. Choose $b_*$ small enough that the
probability of failing a regularity test through $b_1$ is below
$1/2$ at both circumferences. This is possible by \eqref{eq:tails}.

The number of links at $b_1$ is now bounded independently of $N$.
For a lower bound in \eqref{eq:density-main}, integrate over
a product of balls of radii $\sqrt{b_1}/8$ about the identity.
This set is regular and its Haar measure is bounded below by a
positive constant independent of $N,x$. For an upper bound use
the lower bound on $S_{b_1}$ and the fact that the regular
histories carry at least half the total mass. Thus
\[
          |\log Z(T)-T A_{b_1}|\le L_1,
                         \qquad T=2\tau,4\tau .
\]
Equation \eqref{eq:cap} gives $Q(2\tau)\le C_*=\exp(3L_1)$.
We keep this $C_*$ fixed.

Now take the largest listed $b$ below a second, smaller threshold
and use only the circumference $2\tau$. The planes at $0,\tau$
are still retained. We shall specify a small fixed $\rho>0$ in
\cref{sec:bands}. Having fixed it, decrease the second threshold
so that
\begin{equation}\label{eq:discard}
                    D_*^2 C_*\,\mu((\A_b^\rho)^c)\le10^{-6}.
\end{equation}
We may increase the lower bound on $N$ so that $b$ is again
bounded below by the second threshold divided by $m$. Repeating
the preceding partition function estimate at $b$, and using
\eqref{eq:ratio-main} and the absolute bound in \eqref{eq:floor},
we find a finite $L_2$ such that
\begin{equation}\label{eq:change}
 e^{-L_2}\lambda|_{\A_b^1}\ \le\
       \mu|_{\A_b^1}\ \le\ e^{L_2}\lambda|_{\A_b^1}.
\end{equation}
This constant may be very large. It does not enter
\eqref{eq:discard}.

Let $\pi_1,\pi_2$ read the two microscopic spatial fields at $0,\tau$,
respectively. Set $\nu_i=(\pi_i)_*(\mu|_{\A_b^\rho})$.
The first inequality of \eqref{eq:target} follows from \eqref{eq:discard}.
For the second it suffices, by \eqref{eq:change}, to prove
\begin{equation}\label{eq:pair}
 (\pi_1,\pi_2)_*(\lambda|_{\A_b^1})
     \ \ge\ d_*\,(\pi_1)_*(\lambda|_{\A_b^\rho})
             \otimes(\pi_2)_*(\lambda|_{\A_b^\rho})
\end{equation}
with a uniform $d_*>0$. We can then take $c_*=d_*e^{-3L_2}$.
In \eqref{eq:pair} all restrictions are taken without renormalizing.
In particular we have made no assumption that the regularity tests
factor across the two halves of the circle.

\section{Joining two time bands}\label{sec:bands}

Imagine drawing two independent histories from $\lambda$, each
satisfying the more stringent tests with factor $\rho$. We want
to keep the field at time zero from the first and the field at
time $\tau$ from the second. Can we fill in the rest of the circle
so that all the ordinary tests are satisfied? At the coarsest
scale it will suffice to show that such a filling exists with
some room to spare. The number of links there is bounded. At
finer scales we must compare densities, since a fixed loss per
link or even a fixed loss per scale would spoil the estimate.

Begin at spacing $a$ with just the two sets of spatial links at
the observation times. Work up the sequence of scales to find
what is needed to reconstruct them. At a step from $z$ to $lz$,
project each set onto the coarser time axis, rounding outwards,
and enlarge it on both sides by the reconstruction range plus
\begin{equation}\label{eq:bandwidth}
             \lceil A_0\log(1/z)\rceil+2
\end{equation}
layers. Include all links needed in the resulting time bands.
Here $A_0$ is a fixed constant to be chosen below. Each increase
in physical half-width is at most $C_m(1+A_0)z(1+|\log z|)$.
The sum through $b$ is $O_m((1+A_0)b(1+|\log b|))$, less than
$\tau/8$ for sufficiently small $b$. Thus the two sets of
coordinates needed for each reconstruction are disjoint, with
at least $A_0\log(1/z)$ parent layers between them. The same
margin separates each set from the exterior of its parent band.

\subsection{Filling the coarse lattice}

At scale $b$ suppose each prescribed band separately extends to
a $\rho$-regular field. Write $\delta=\rho b^\eta$ and
$D=\lfloor\delta^{-1/2}\rfloor$. For fixed $\rho$ and small $b$,
$D$ is large compared with a lattice step and small compared with
every period and the separation of the bands, in lattice units.
We claim that each of the two extensions admits a gauge in which
all link distances from the identity are at most $C/D$.

Divide each axis into intervals of integer lengths in $[D,2D]$,
distributing the remainder among the intervals. In each closed
rectangular cell use the gauge obtained by transport from the
lower corner, taking the coordinate directions in order. In this
gauge every link in the cell is within $CD\delta\le C/D$ of the
identity. To see this, commute the link past the later coordinate
runs of the transport path. Each interchange costs at most one
plaquette distance, and at most $4D$ interchanges are needed.
The local gauges need not agree on shared faces.

To construct a single gauge, set its value to the identity at the
corners. Extend first over edges of the cells, then over faces,
then over interiors, treating each shared cell only once. In the
local gauge $g_T$ of a cell write the prescribed gauge as $u g_T$
on its boundary. Adjacent values of $u$ differ by $O(1/D)$ since
the links in both gauges obey this bound there. For an edge join
the endpoint values by a shortest arc. For a face or a three-cell
the boundary graph distance is at most a constant times the
ambient distance. Thus in coordinates rescaled by $D$, the
boundary values of $u$ have a bounded Lipschitz constant.

Here we use the fact that $\su$ is a three-sphere. The boundary
in question has dimension at most two. It can be covered by
$C\epsilon^{-2}$ balls of radius $\epsilon$ centered at boundary
vertices in the rescaled coordinates. The image is covered by
as many balls of radius $C'\epsilon$ in $G$. Even if we double
their radii, their total volume is $O(\epsilon)$. For a fixed
small $\epsilon$ there is therefore a point of the sphere a
fixed distance from the image. Stereographic projection from
this point gives bounded Lipschitz data in $\R^3$. Extend each
component $f$ by $\inf_y(f(y)+L|x-y|)$ over the boundary with
$L$ its Lipschitz constant, clip to its original range and project
back. This preserves the boundary values and gives the required
$O(1/D)$ variation on each link. Returning to the original frames
completes the claim.

In the two gauges write the links as $e(A_e)$ with
$|A_e|\le C/D$. Expanding around a plaquette shows that the
ordinary signed sum of the four angles is $O(D^{-2})$, since the
group plaquette has distance at most $\delta$ and the quadratic
error is $O(D^{-2})$. Multiply the angles in each field by a
function of time equal to one on the corresponding band and
a one-layer collar, and decreasing to zero over $D$ layers.
The change of this function across a plaquette is $O(D^{-1})$.
Subtracting a common value of the function on the four edges
shows that the signed sum is still $O(D^{-2})$. The two supports
are disjoint. Use identity links elsewhere and undo the gauges
on the vertices incident to the prescribed links, extending the
gauge arbitrarily on the remaining vertices. Both bands have
now been restored exactly. The plaquette distances are at most
$C/D^2\le C'\rho b^\eta$, which we make at most $b^\eta/2$ by
choosing $\rho$ small.

Vary each unused link in a ball of radius $b^\eta/16$ in the round
metric. By bi-invariance the joined field remains regular. The
conditional Haar mass of these fillings is bounded below by a common
$c_0>0$ since $b$ is bounded away from zero once the second
threshold has been chosen. The two separate restricted marginals
have densities at most one relative to band Haar and vanish where
no extension exists. Fubini's theorem therefore gives the desired
domination on the coarsest bands with factor $c_0$. We need no
measurable selection of fillings.

\subsection{Conditional measures on a box}\label{sec:covariance}

We next estimate the influence of distant parent links on the
distribution of the coordinates needed in a band. The useful
estimate is a bound on a \emph{ratio} of marginal densities, uniform
even when an arbitrary subset of the other coordinates is specified.
We give the box version of a weighted covariance argument of
Brascamp--Lieb type, as in the discussion of covariance estimates
in \cite{Menz}.

In this subsection $r$ denotes the spacing of the child. Let $I$ be a finite label set with distance $d$ such that balls
of radius $a$ have size at most $V(1+a)^3$. Labels at one site
may have distance zero. On a closed product box
$\mc C=\prod_{i\in I}[l_i,h_i]$ of positive widths at most $R_0$,
let $U$ be smooth on a neighborhood, with $H=U''$ satisfying
\begin{equation}\label{eq:cubehyp}
 H\ge g_0 I,\qquad
 \sup_i\sum_j e^{\alpha d(i,j)}\sup_{\mc C}|H_{ij}|\le M,\qquad
 \sup_i\sum_{j,k}\sup_{\mc C}|\partial_{ijk}U|\le M
\end{equation}
for $g_0,\alpha>0$. Use $\mu_U$ for normalized
$e^{-U/r}\dd y$ on $\mc C$, $r>0$. Every conditioning on prescribed
values of a subset of coordinates has the same bounds by restriction
to a principal submatrix and by using the original distances.
Use the continuous conditional densities also on faces of the box.

For a fixed label $i$ in the original set let $D$ be diagonal on
the remaining labels, with $D_{jj}=e^{\pm\theta d(i,j)}$. At a
sufficiently small fixed $\theta>0$,
\begin{equation}\label{eq:conjugate}
 \|D H D^{-1}-H\|\le g_0/2 .
\end{equation}
Indeed each change of factor is bounded by
$\theta d(j,k)e^{\theta d(j,k)}$. The first row sum in
\eqref{eq:cubehyp} and symmetry control rows and columns of the
difference by $C\theta$. The bound persists for segment averages
of these Hessians.

\Needspace{3.5\baselineskip}
\begin{lemma}[Weighted covariance]\label[lemma]{lem:weighted}
For smooth real $f,h$ on the box and either choice of sign,
\[
 |\operatorname{Cov}_{\mu_U}(f,h)|
 \le \frac{2r}{g_0}
 \big(\E_{\mu_U}|D\nabla f|^2\big)^{1/2}
 \big(\E_{\mu_U}|D^{-1}\nabla h|^2\big)^{1/2}.
\]
It also holds with $D=I$ and for every conditional box as above.
\end{lemma}
\begin{proof}
Suppress $\mu_U$ in expectations. Solve the weak Neumann problem
\[
 r\,\E(\nabla u\cdot\nabla v)=\E[(f-\E f)v]\qquad(v\in H^1).
\]
Existence modulo constants follows by Hilbert space representation
using the gradient norm. At fixed dimension and $r$ the density
is bounded above and below by positive constants, and the
unweighted box inequality follows by successive interval averaging
or from the cosine expansion on the box. These existence bounds may depend on the dimension.

We justify differentiating despite the corners of the box.
Testing with the inverse density times a test function gives the
ordinary weak Neumann equation
$-r\Delta u=f-\E f-\nabla U\cdot\nabla u\in L^2$.
Expand in the tensor product cosine basis of the intervals. At
each nonconstant multi-index the coefficient of the right side is
$r$ times the corresponding nonnegative Laplace eigenvalue times
the coefficient of $u$. Thus cosine truncations converge in $H^2$.
The right side now belongs to $H^1$, so they converge in $H^3$
as well. In detail the $H^1$ cosine coefficient norm with weight
one plus the eigenvalue is finite by even reflection in the faces
and the periodic Fourier identity. Multiplying the coefficient
equation by these weights gives summability of the squared $u$
coefficients with weight one plus the cubed eigenvalue. Taking
the derivatives of finite cosine sums gives the asserted convergence
by orthogonality of each resulting sine and cosine family.
The solution is also the weak solution for weighted integration
by parts with $\mathcal L=-r\Delta+\nabla U\cdot\nabla$.

For each cosine truncation $u_0$ differentiate $\mathcal L u_0$
in coordinate $j$. This gives
$\mathcal L(\partial_j u_0)+\sum_k H_{jk}\partial_k u_0$.
Integrate against $D_{jj}^2\partial_j u_0$ and sum. There is no
boundary term. On a $j$-face the test function is zero, and on
every other face the normal derivative of $\partial_j u_0$ is zero.
Passing to the $H^3$ limit gives
\[
 \E\ip{D\nabla u}{D\nabla f}
 =r\sum_{j,k}D_{jj}^2\E|\partial_{jk}u|^2
       +\E\ip{D\nabla u}{D H D^{-1}D\nabla u}.
\]
Here $\mathcal L u=f-\E f$ in $H^1$. By \eqref{eq:conjugate}
the last term is at least $(g_0/2)\E|D\nabla u|^2$, regardless
of the possible asymmetry of the conjugate. Apply Cauchy--Schwarz,
then use the weak equation with $v=h$ and the opposite weights.
This proves the lemma, including the assertion after conditioning.
For an empty free set the covariance vanishes.
\end{proof}

Two consequences will be useful. First for any coordinate $j$,
\begin{equation}\label{eq:subgaussian}
 \operatorname{Var} y_j\le 2r/g_0,\qquad
 \Prob(|y_j-\E y_j|\ge t)\le 2 e^{-g_0 t^2/(4r)} .
\end{equation}
The variance bound holds also after tilting by $e^{s y_j}$ for
arbitrary real $s$ since a linear term leaves the Hessian unchanged.
The second derivative of the log moment generating function is that
tilted variance. Integrate twice, subtract the tangent and optimize
the exponential Markov inequality for both tails.

Second, consider $U,\widetilde U$ satisfying \eqref{eq:cubehyp}
and agreeing in the following sense near each $i$ of a set $A$,
for a common distance $D_0\ge0$,
\begin{equation}\label{eq:near}
 |\partial_j(U-\widetilde U)|\le C e^{-\alpha(D_0-d(i,j))_+}
             \quad(j\in I)
\end{equation}
uniformly on the box. Let $\rho_A^U$ and $\rho_A^{\widetilde U}$
be the normalized marginal densities on $A$. Then
\begin{equation}\label{eq:marginal}
 \left|\log(\rho_A^U/\rho_A^{\widetilde U})\right|
            \le C' |A|\,r^{-1}e^{-\beta D_0}
\end{equation}
with fixed $\beta>0$. To see this interpolate $U_t=(1-t)U+t\widetilde U$
and condition on the coordinates of $A$. For $i\in A$ the
$i$-derivative of the log marginal is $-r^{-1}\E_t(\partial_i U_t)$
under that conditional measure. The $t$-derivative of the expectation
is
\[
 \E_t\partial_i(\widetilde U-U)
 -r^{-1}\operatorname{Cov}_t(\partial_i U_t,\widetilde U-U).
\]
Use \cref{lem:weighted} with positive exponent about $i$.
The first weighted gradient norm is bounded by the Hessian rows.
The second is at most $C e^{-\beta D_0}$, by
\eqref{eq:near} and polynomial ball growth. In fact with
$\beta=\theta/2$ and $\theta\le\alpha$ one can reserve
$e^{-\theta d(i,j)/2}$ for square summation. Integrating gives
the asserted per-coordinate derivative bound for the log ratio.
The box widths bound its oscillation, and the two densities both
integrate to one. This proves \eqref{eq:marginal}.

The distribution of each coordinate concentrates about its mean.
For the regularity tests we need concentration about the minimum
instead. A bound on the Euclidean distance between these two
vectors would generally grow with the number of coordinates.
We will use a mean estimate uniform in the number of remaining
coordinates. Suppose $U$ has a critical point $y^\circ$ at distance at
least $a_*>0$ from each coordinate face. Then
\begin{equation}\label{eq:mean}
                         \|\E y-y^\circ\|_\infty\le C r
\end{equation}
for $r$ sufficiently small. This also holds with prescribed
coordinates whenever the conditional minimum in the remaining box
has this margin. To prove it write $\bar y=\E y$, $v=\bar y-y^\circ$,
$H_1=\int_0^1 U''(y^\circ+t v)\dd t$. Taylor expansion of the gradient
about $\bar y$ and \eqref{eq:subgaussian} give
\[
 \E\partial_j U=(H_1 v)_j+e_j,\qquad |e_j|\le C r .
\]
Indeed the linear fluctuation has mean zero. Each product of
absolute fluctuations has expectation at most $2r/g_0$, and the
third derivative sum is bounded. Integration in coordinate $j$
also gives
\[
 \E\partial_j U=r(\rho_j(l_j)-\rho_j(h_j)),
\]
where $\rho_j$ is the one-coordinate density. We only need an
upper bound after multiplying this identity by $v_j$. If $v_j\ge0$,
the lower face is at least $a_*$ from the mean. The gradient is
bounded by $MR_0$ from the Hessian row sum and criticality, so
$|(\log\rho_j)'|\le MR_0/r$. Thus the inward interval of length
$r$ at that face has mass at least $r e^{-MR_0}\rho_j(l_j)$.
By \eqref{eq:subgaussian} this is at most $2e^{-c/r}$ when
$r\le a_*/2$. For $v_j<0$ use the upper face in the same way.
It follows that $v_j \E\partial_j U\le C|v_j|e^{-c/r}$.

For any chosen remaining label $i$ take $D$ with negative exponent
about $i$. Then $\sum_j D_{jj}^2\le C$ by polynomial ball growth.
By \eqref{eq:conjugate} and the estimates just proved,
\[
 \tfrac{g_0}2\|Dv\|^2\le \ip{Dv}{D H_1 v}
 \le C(r+e^{-c/r})\sum_j D_{jj}^2 |v_j|
 \le C' r\|Dv\| .
\]
This gives \eqref{eq:mean} by taking the $i$-coordinate. In
particular there is no loss proportional to the square root of
the total volume.

We record two stability estimates for minima. If $U,\widetilde U$
have interior minima $y^\circ,\widetilde y^{\circ}$, then \eqref{eq:near}
implies
\begin{equation}\label{eq:centeragree}
             |y^\circ_i-\widetilde y^{\circ}_i|\le C e^{-\beta D_0},\qquad i\in A .
\end{equation}
Subtract the two gradient equations and use the averaged Hessian
of $U$ on the joining segment. Its conjugate with negative weight
about $i$ has inverse norm at most $2/g_0$ by \eqref{eq:conjugate},
and the weighted gradient difference at $\widetilde y^{\circ}$ is bounded
as in \eqref{eq:marginal}.

For the second estimate fix a set $A$ of coordinates at values
$\xi$ within $\epsilon$ of $y^\circ_A$ in maximum norm. On $F=I\setminus A$
let $y^\circ(\xi)$ be the constrained minimizer on the closed box. Then
\begin{equation}\label{eq:move}
                   \|y^\circ(\xi)-y^\circ_F\|_\infty\le C_1\epsilon .
\end{equation}
At $(\xi,y^\circ_F)$ every free gradient component has size at most
$M\epsilon$. Write $w=y^\circ(\xi)-y^\circ_F$. First-order optimality in the
direction of $y^\circ_F$ separately in each free coordinate gives
$w_j\partial_j U(\xi,y^\circ(\xi))\le0$. Expand about $(\xi,y^\circ_F)$ using
the segment Hessian. The same negative-weight inequality as for
\eqref{eq:mean} gives
$(g_0/2)\|Dw\|^2\le C M\epsilon \|Dw\|$ at every chosen free
label. This proves \eqref{eq:move} without assuming the conditional
minimum is interior in advance. If $C_1\epsilon\le a_*/2$ it has
margin $a_*/2$ and \eqref{eq:mean} applies.

\subsection{Restoring the fine links}

At one step let $B$ be a regular parent and $B_1,B_2$ two
$\rho$-regular parents. Suppose $B$ agrees with $B_i$ on band $i$.
Write $U=\mc E_B$, $U_i=\mc E_{B_i}$ and let $A_i$ be the scalar
labels needed to reconstruct child band $i$. Put
$D_0=A_0\log(1/z)$. By \eqref{eq:bandwidth} the two sets are
separated by at least $D_0$, and \eqref{eq:ext} gives
\eqref{eq:near} for $(U,U_i)$ at $A_i$ by the triangle inequality.
We apply the preceding estimates with $r=z$.

First ignore all tests on the child. Fixing the $A_2$ coordinates
at two arbitrary values gives two energies on the remaining box
which also satisfy \eqref{eq:near} at $A_1$. In fact, the change
in gradient component $j$ is bounded by
$R_0\sum_{k\in A_2}\sup |U''_{jk}|$, and for $i\in A_1$,
$d(j,k)\ge(D_0-d(i,j))_+$. Apply \eqref{eq:marginal} to the two
conditional densities on $A_1$ and average one of them over the
$A_2$ marginal. Multiply by that marginal density and use
\eqref{eq:marginal} twice more to change the two parents. We get
\begin{equation}\label{eq:jointbound}
 \rho^U_{A_1\cup A_2}\ \ge\
 \exp\{-C_m |I| z^{-1}e^{-\beta D_0}\}\,
                   \rho^{U_1}_{A_1}\rho^{U_2}_{A_2}.
\end{equation}

We must still impose the ordinary child test on the left. Choose
$a_1>0$ so that $2(1+C_1)a_1\le b_0/4$ in \eqref{eq:move}.
By \eqref{eq:thin}, taking $\rho$ sufficiently small and then
$z$ small puts every coordinate from either stricter history
within $a_1 z^\eta$ of its own minimum. Take $\beta A_0\ge5$.
By \eqref{eq:centeragree} the joint prescribed coordinates are
within $2a_1 z^\eta$ of the corresponding entries of $y_B$.
By \eqref{eq:move} the conditional minimum is within
$b_0z^\eta/4$ of $y_B$ and has a fixed interior margin. Its
conditional mean is within $b_0z^\eta/2$ of $y_B$ by
\eqref{eq:mean}. Therefore the conditional probability of a regular
child is at least
\[
          1-2|I|\exp(-c_1 z^{-\kappa})
                    \ge \exp(-4|I|e^{-c_1 z^{-\kappa}})
\]
for small $z$, by \eqref{eq:subgaussian} and $|I|\le6v_z$.
On the right of \eqref{eq:jointbound}, imposing the two stricter
tests only reduces each marginal. The inequality on the restricted
measures thus holds with factor $e^{-l_z}$, where
\begin{equation}\label{eq:loss}
               l_z=C_m v_z(z^4+e^{-c_1 z^{-\kappa}}).
\end{equation}
Here $z^{-1}e^{-\beta D_0}\le z^4$ explains the logarithmic width
of the bands. The internal vertex gauges used in the two bands
are disjoint sets of independent Haar variables. We can append
these variables to the comparison and map both sides to the child
links. The reconstruction functions on each band agree because
the parent links they use agree.

We now iterate. At a given stage keep the restrictions at all
coarser scales already visited. Suppose the joint law of the two
bands for the ordinary restriction dominates $d$ times the product
of the two separate laws for the stricter restriction. Disintegrate
the first measure over its joint band values, and the other two
over their separate band values. All spaces are standard Borel.
We can integrate the first conditional measure against $d$ times
the product of the latter band laws, by the assumed domination.
For each triple of parents so obtained the preceding comparison
applies. Integrating it on any nonnegative function of the child
bands proves domination at the next stage with constant
$d e^{-l_z}$. This argument uses the restrictions as
subprobabilities throughout.

Starting from $c_0$ and using \eqref{eq:volumes} and the geometric
spacing of the levels, we obtain \eqref{eq:pair} with
\[
                       d_*=c_0\exp\left(-\sum_{z<b}l_z\right).
\]
The sum is bounded uniformly as $a$ tends to zero. The choices
above are consistent. The cube bounds fix $A_0$ and allow a fixed
$\rho$ small enough for both the joining construction and
\eqref{eq:thin}. We then choose the second stopping threshold
small enough for the bands, the estimates on the cubes and
\eqref{eq:discard}.

\begin{proof}[Proof of \cref{thm:gap} given \cref{prop:histories}]
Equations \eqref{eq:change} and \eqref{eq:pair} give
\eqref{eq:target}. By \cref{lem:gap} this proves the claim for all
sufficiently large $N$ with a common positive lower bound. For
each of the finitely many smaller $N$, the gap is positive by
\cref{sec:spectrum}. The potential in \eqref{eq:H} is continuous
in operator norm as a function of $x$ on $[x_0,X]$, so both
eigenvalues are continuous by the min--max principle. Each of these
gaps has positive minimum on the interval. Taking the least of
the resulting bounds proves the theorem.
\end{proof}

\subsection{Removing the pin at any positive box size}\label{sec:compact}

Why can we use this proof for a nonlocal interaction? Look at
$\LL_{x,u}/x=H+uP_N/x^2$. In the compact range the extra potential
lies between zero and $16/x_0^2$, uniformly in the number of links.
Here the comparison is made for a whole half-circle at once.
Comparing one link at a time would incur an unacceptable loss.

\Needspace{3.5\baselineskip}
\begin{corollary}\label[corollary]{cor:tilt}
For $0<x_0\le X<\infty$ the infimum of
$\gap\LL_{x,u}/x$ over $x\in[x_0,X]$, $0\le u\le1$ and
even $N\ge4$ is positive.
\end{corollary}
\begin{proof}
Use a tilde for quantities formed with $H+uP_N/x^2$ and keep
the same $\tau$. The ground energy increases by at most $16/x_0^2$.
Min--max for all the levels therefore gives
$\widetilde Q(2\tau)\le D_*C_*$. The bridge formula bounds each
unshifted half-circle kernel between $e^{-\tau16/x_0^2}$ times
its unperturbed value and that value. This holds also after the
positive gauge average. In particular $\widetilde\mu_{12}$ has
density $w$ relative to $\mu_{12}$ with
$D_*^{-1}\le w\le D_*$, since the normalizing traces satisfy
the corresponding bounds at time $2\tau$.

For clarity, the large-mass marginals must be changed as well.
Weight the unpinned history law by $w(\pi_1,\pi_2)$, restrict it
to $\A_b^\rho$ and project to plane $i$ to get $\widetilde\nu_i$.
Then $\widetilde\nu_i\le\widetilde\mu_i$,
$\widetilde\nu_i\le D_*\nu_i$ and
$1-\widetilde\nu_i(1)\le D_*\mu((\A_b^\rho)^c)$. Hence
\[
  D_*C_*(1-\widetilde\nu_i(1))\le10^{-6},\qquad
  \widetilde\mu_{12}\ge D_*^{-3}c_*\,
                  \widetilde\nu_1\otimes\widetilde\nu_2 .
\]
Here we used the reserve in \eqref{eq:discard}. Apply
\cref{lem:gap} with these constants. For each remaining finite
lattice, positivity and continuity on $[x_0,X]\times[0,1]$
give the conclusion as before.
\end{proof}

\section{The constrained Maxwell problem}\label{sec:linear}

It remains to prove \cref{prop:histories}. At a small spacing $z$
we will describe the effective action on regular fields by a
polynomial in the angles of certain closed paths. Its leading
quadratic part, with coefficient $1/z$, has a simple meaning.
Prescribe the linearly averaged field and minimize the microscopic
Maxwell action subject to that constraint. The value at the
minimum gives the quadratic action. Minimizing in stages gives
the same answer as imposing the final constraint at once.

We will need more than a bound on this minimum. How much of a
coarse circulation can appear on a single fine face? If the flux
were spread uniformly over a square it would be reduced by the
ratio of the areas. We obtain this estimate, with a logarithmic
loss on spatial faces. Its uniformity over arbitrarily many
averaging steps is what allows us to control the nonlinear terms
in \cref{sec:iteration}.

We work in one real color, complexifying for Fourier transforms.
The three colors decouple in the quadratic problem. The cover of a
periodic grid is the infinite lattice obtained by repeating its
sequences of intervals. We first work with square-summable inputs
there. We also use periodic quotients, including rectangles. Constants
in this section may depend on $c$ but are uniform in the periods,
the sequences of intervals, the number of steps and $n\ge m$ for
all sufficiently large $m$.
For an output spacing $R=Ka$, put $h=1/K$ and use units $R,cR$ in
space and time. In this section denote a coarse site by $X$ and an oriented output link
by $e$. Use the distance of its initial site from $X$, with the maximum
of the two spatial grid distances plus the time distance. Equivalent
lattice distances require only a change of exponent. Given a field $B$ at spacing $R$, minimize the microscopic
quadratic action subject to the condition that the averaged field
equals $B$. We denote by $T_{r,R}B$ the average of this minimizer
at any intermediate listed spacing $r$. Only the curl of this
field will matter. We specify the action and the constraint below.

\Needspace{3.5\baselineskip}
\begin{proposition}[Circulations at intermediate scales]\label[proposition]{prop:curl}
For $p'=R/r$ and a face $P$ at spacing $r$ based in the half-open
output cell $X$, on the cover and on its periodic quotients,
\[
 \sum_e e^{\gamma d(X,e)}
       |(\curl T_{r,R})_{P,e}|
 \le C(p')^{-2}
 \begin{cases}
   1+\log p'&\text{for a spatial face},\\
   1&\text{for a temporal face}.
 \end{cases}
\]
Here $\gamma>0$ is uniform. The curl is a signed sum of \emph{angles},
without division by the area. Products of successive lifts give the
same circulations.
\end{proposition}

\subsection{Averaging the linear field}

At the identity the differential of a path product in angle units
is the signed sum of its link angles. In a first calculation
omit the two connectors in \eqref{eq:paths}. As we will check,
their only effect is a gradient on the coarse lattice.

For $K>1$ write $\ell=K/n$, the product of the ratios after
the first step. On one spatial axis write $t_j=h p_{\ell j}$ with
$p_{l+1}-p_l\in\{n,n+1\}$. With $h_s(u)=(s-|u|)_+/s^2$, the nodal and longitudinal weights
on integer arguments are
\[
 \phi_j(u)=\sum_l h_\ell(l) h_n(u-p_{\ell j+l}),\qquad
 \psi_j(u)=\sum_{w\le u}\{\phi_j(w)-\phi_{j+1}(w)\}.
\]
Indeed use one draw of the offsets at both ends of a segment.
Successive middle segments concatenate in the linear rule, and the higher
offsets have law $h_\ell$ by writing two independent uniform integers
in mixed radix and taking their difference. Thus $\psi$ is the probability
that an edge lies in the half-open shifted segment. In particular
$0\le\psi\le1$, $\sum\phi=1$, $\phi\le 2/K$ since at most two first
tents overlap, and all supports have length $O(K)$. For $K=1$ use
point sampling and single edges. Using subscripts 1 and 2 on the weights to indicate the two axes, the scalar averaging map $M$ has
kernel $\phi_1\phi_2$ and the field map $L$ has three kernels
\begin{equation}\label{eq:L}
     h\psi_1\phi_2,\qquad h\phi_1\psi_2,\qquad \phi_1\phi_2 .
\end{equation}
The two spatial inputs are angle densities. The third is the sum of
microscopic temporal angles between retained planes. Its averaging
commutes with this summation. Every kernel in \eqref{eq:L} is bounded
by $Ch^2$ and has bounded support in output units. In taking
adjoints we use counting measure at the coarse sites and $h^2$
times counting measure at the fine spatial sites. In particular
$L^*$ maps bounded coarse fields to bounded fine fields with
the same locality.

Let $d$ be the spatial forward gradient divided by $h$, $C_h$ the
oriented spatial curl with the same scaling, $D X_j=X_{j+1}-X_j$ the
time difference, and $g=(d,D)$. Our signs are
$C_h X=d_1X_2-d_2X_1$ and $\Delta_t A_i-\Delta_i A_t$ for the
temporal face, using unscaled forward differences $\Delta$ of
angles. Thus a forward gradient is end value minus start value.
The action of a vertex frame $U_{vw}\mapsto g_vU_{vw}g_w^{-1}$
has the negative of this infinitesimal sign and the same gradient
subspace. Set $P_h^2=d^*d$, acting componentwise when appropriate. Then
\[
 C_h d=0,\quad C_h^* C_h+dd^*=P_h^2 I,\quad C_h C_h^*=P_h^2,\qquad
 Lg=\nabla_{\rm c} M
\]
where $\nabla_{\rm c}$ is the unscaled coarse gradient. The last identity is telescoping.
At the differential of the actual map, each omitted outgoing connector
contributes a value at its initial vertex minus the same function at
its terminal vertex. These differences remain output gradients under
further steps. On a gradient the full path sum telescopes to the difference of the vertex values at the anchors. This sampling is onto, as is $M$ by the construction below.
Consequently the feasible classes modulo fine gradients are identical
for the two prescriptions. In particular the connector changes no
minimizing curl. All such statements include the temporal links.

Write $Y_j=(X_j,b_j)$ at plane $j$, where $X_j$ denotes spatial
angles divided by $h$ and $b_j$ the temporal sum. Redistribute the time
angles to constant density on $[j,j+1]$ by a gradient zero at its
endpoints. In the coordinate $v\in[0,1]$ on that interval let
\begin{equation}\label{eq:slab}\begin{gathered}
 E_j=X'_j(v)-db_j,\qquad W_j=C_h X_j(v),\\
 \Q_j=\frac12\int_0^1
 \big(c^{-1}\|E_j\|_h^2+c\|W_j\|_h^2\big)\dd v,\quad
 \|U\|_h^2=h^2\sum_x |U(x)|^2 .
\end{gathered}\end{equation}
Here $X_j(0)=X_j$, $X_j(1)=X_{j+1}$. To check the units, a microscopic
space link is $hX$, a spatial flux $h^2W$, and time in microscopic
lattice units has differential $(c/h)\dd v$. The covariant velocity
of an angle is $h^2 E/c$. Multiplying the microscopic quadratic integral
by $K$ to change its prefactor $1/a$ to $1/R$ gives \eqref{eq:slab}.
Thus the action to be minimized at fixed $LY=B$ is $R^{-1}\sum_j\Q_j$, with absolutely continuous paths in the slabs.
Minimizing first on microscopic subintervals and then over their common
endpoints gives the same minimum, by concatenation of absolutely
continuous paths. Redistributing time angles back on any subdivision
changes the intermediate field by a gradient.

On a spatial Fourier mode let $q_i=(e^{\ii hk_i}-1)/h$, $p^2=\sum|q_i|^2$,
and write $P_L=qq^*/p^2$, $P_T=I-P_L$ when $p>0$.
Use $P_L=I$ at zero for the interpolation. Put
\[
 S_t(p)=\frac{\sinh(tcp)}{\sinh(cp)},\quad S_t(0)=t.
\]
The longitudinal interpolation is linear, the transverse one is
$S_{1-v}X_{j,T}+S_v X_{j+1,T}$. This follows from
$X''=c^2 C_h^* C_h X$. The temporal cross term with $db_j$ is an
endpoint term. At time frequency $\tau$, $D=e^{\ii\tau}-1$, integrating
the transverse energy by parts expresses twice the minimum at
fixed $Y$ as $\ip{Y}{K_{\rm el}Y}_h$ with
\begin{align}
 K_{\rm el}&=c^{-1}J^*J+C_h^* F(P_h,\tau)C_h,\qquad JY=DX-db,\label{eq:Kel}\\
 F(p,\tau)&=\frac{2p(\cosh(cp)-\cos\tau)/\sinh(cp)-2(1-\cos\tau)/c}{p^2},
 & F(0,\tau)&=c(2+\cos\tau)/3 .\nonumber
\end{align}
$C_h$ acts on the spatial pair. The limiting value follows by Taylor
expansion.

\subsection{Localization of the boundary values}\label{sec:bound}

Adding a gradient leaves the energy unchanged. To choose a representative,
minimize the sum of $\ip{Y}{K_{\rm el}Y}_h$ and
$\|g^*Y-M^*f\|_h^2$ over $Y$ and a coarse scalar $f$, subject to
$LY=B$. With multiplier $\lambda$ the equations are
\begin{equation}\label{eq:saddle}
 K_{\rm el}Y+g d_0+L^*\lambda=0,\qquad LY=B,\qquad
 -M d_0=0,\qquad d_0=g^*Y-M^*f .
\end{equation}
The extra term vanishes at the solution. Indeed $d_0\in\ker M$, so testing the first row
on $g d_0$ gives $\|g d_0\|_h^2=0$ by $K_{\rm el}g=0$ and $Lg=\nabla_{\rm c}M$. The scalar Poincar\'e estimate below gives $d_0=0$. In particular
\begin{equation}\label{eq:forces}
 K_{\rm el}Y=-L^*\lambda=(F_j^s,F_j^t)_j .
\end{equation}
For coarse data $B$ equal to one on the link $e$ and zero elsewhere, let $x_e,j_e$ be its actual spatial knot and
time plane. Define $\ell_e(x,j)=|x-x_e|_\infty+|j-j_e|$, with physical
spatial distances in output units.
\Needspace{3.5\baselineskip}
\begin{lemma}[Boundary data]\label[lemma]{lem:boundary}
The system \eqref{eq:saddle} has a unique solution. For some $\beta>0$ one has on the cover
\[
 \sum_{j,x}h^2 e^{2\beta\ell_e(x,j)}|Y_j(x)|^2\le C,\qquad
 |F_j^s(x)|+|F_j^t(x)|\le C e^{-\beta\ell_e(x,j)} .
\]
There are the same bounds with cyclic distances on finite grids.
\end{lemma}

\begin{proof}
We give the details for $K>1$. At $K=1$, $Y=B$ and the estimates for
\eqref{eq:Kel} follow directly from its analytic bounded symbol at $h=1$
or the argument below with $L=M=I$.

First construct exact, commuting right inverses $R_0,R_1$ for $M,L$
bounded into the spatial first-order norm. On each physical interval
$[t_j,t_{j+1}]$ interpolate nodal values by
$u_j+H(s)(u_{j+1}-u_j)$ where $s$ is fractional position and $H$ is a
fixed smooth increasing transition from $0$ to $1$ supported in the
sense $H=0$ on $s\le .46$, $H=1$ on $s\ge .54$.
Use the scaled forward difference of $H$ times the coarse edge value
as preliminary edge extension. The extensions commute with gradients,
and their values and first differences have bounded norms by the
length bounds, the flat ends and bounded derivatives through order two.

Compose the nodal extension with averaging. Row $j$ of the resulting
matrix has coefficients $\beta_j,1-\beta_j-\alpha_j,\alpha_j$ on
$j-1,j,j+1$. Indeed a sampled point lies between the two neighboring
knots. Its displacement in microscopic steps differs from $U-V$ by
at most $\ell=K/n$, where $U,V$ are independent and uniform on
$\{0,\ldots,K-1\}$. The discrepancy comes from the extra step in
each long interval. A contribution to the right coefficient requires
$U-V>.4K$, and one to the left requires $V-U>.4K$. Each probability
is at most $1/5$ for $n\ge100$, by summing $(K-|s|)/K^2$.
Take a primitive of the edge data on the line and difference the
averaged nodal values. The corresponding edge matrix has row
$\beta_j,1-\alpha_j-\beta_{j+1},\alpha_{j+1}$. Lifting the primitive
to the line allows nonzero mean on a cycle. Both matrices have
diagonal at least $3/5$ and off-diagonal row and column sums at most
$2/5$. Factor out the diagonal and invert by a Neumann series.
Precompose each extension with the inverse of its matrix. The
corrected extensions still commute with gradients. Tensor the two axes using the edge extension
in the link direction and nodal extensions elsewhere, including for
time. We obtain $MR_0=I$, $LR_1=I$, $R_1\nabla_{\rm c}=gR_0$ with uniform bounds.
These maps are distinct from the next, simpler interpolation.

Let $I_0,I_1$ use linear nodal interpolation and a constant longitudinal
density (edge value divided by physical length). Then $I_1\nabla_{\rm c}=gI_0$.
The matrices $I_1L,I_0M$ have entries bounded by $Ch^2$ and fixed
spatial range. The scalar rows sum to one. Applied to spatial constants
the field matrix gives the same constant up to $O(1/n)$, since shifted
segment lengths and unshifted widths lie in $[1,1+1/n]$.
For a scalar $v$ telescoping spatial translations therefore gives
$\|v-I_0 M v\|_h\le C\|dv\|_h$. More explicitly, subtract the value
at the observed site, sum over all offsets $w$ of bounded physical
length with weights at most $Ch^2$, and use
$\|v(\cdot+w)-v\|_h\le |w|_1\|dv\|_h$ in physical units.

We now estimate the energy on the kernel of the constraint.
Work first on finite rectangular grids at real $\tau$. Write
$\mathcal E=\ip{Y}{K_{\rm el}Y}_h$ and decompose $Y=T+gv$ orthogonally,
retaining the full zero symbol in $T$. On the longitudinal-temporal
pair the nonzero eigenvalue is $(p^2+|D|^2)/c$, and on the spatial
transverse direction it is $2p(\cosh(cp)-\cos\tau)/\sinh(cp)$.
Thus $\min(1,p^2)|\widehat T|^2$ sums to at most $C\mathcal E$.
The preceding translation argument, using
$|e^{\ii k\cdot w}-1|\le C\min(1,p)$ for bounded physical $w$, gives
\[
 \|T-I_1LT\|_h\le C\sqrt{\mathcal E}+(C/n)\|T\|_h .
\]
If $LY=0$, $I_1LT=-g I_0 M v$. Orthogonality and large $n$ imply
$\|T\|_h\le C\sqrt{\mathcal E}$. Put $w=v-R_0 Mv$. Then $Mw=0$,
$\|w\|_h\le C\|gw\|_h$ and $Y-gw=T-R_1LT$.
Pair $g^*Y-M^* f$ against $w$ and use Cauchy--Schwarz. This proves
$\|Y\|_h\le C(\sqrt{\mathcal E}+\|d_0\|_h)$ on $\ker L$.
Pair $M^* f=g^*Y-d_0$ against $R_0 f$ to control $\|f\|$, hence
$\|g^*Y\|_h$, by $C(\|Y\|_h+\|d_0\|_h)$. Subtracting $R_1 LY$ gives
for all $Y,f$
\begin{equation}\label{eq:Wbound}
 \|Y\|_{\W}+\|f\|\le C(\sqrt{\mathcal E}+\|d_0\|_h+\|LY\|),
 \quad
 \|Y\|_{\W}^2=\|Y\|_h^2+\mathcal E+\|g^*Y\|_h^2.
\end{equation}
The lift has bounded $\W$ norm by \eqref{eq:Kel} and $F\le C$.
At fixed $h$ apply \eqref{eq:Wbound} to finite supports in successively
larger repetitions of the sequences of interval lengths. The multiplier in \eqref{eq:Kel} is
continuous, so the energy converges by Riemann summation. All other
terms are local. Density gives both this estimate and the scalar
estimate on the cover.

For completeness the quadratic form on $(Y,f)$ is
$\mathcal E+\|d_0\|_h^2$. On $LY=0$ it is coercive by
\eqref{eq:Wbound}. Lift arbitrary constraint data by $R_1$, solve for
the correction on $\ker L$ times the scalar space by the coercive
form theorem, then evaluate the missing functional on $R_1$ to recover
$\lambda$. This gives a bounded inverse from
$\W^*\oplus\ell^2\oplus\ell^2$ into $\W\oplus\ell^2\oplus\ell^2$
for the entire system. Its bound is uniform.

We obtain exponential decay by shifting the Fourier variables a small distance into the complex plane.
For real $\zeta$ conjugate entries by $e^{\ii\zeta\cdot(x-y)}$ with
actual fine positions and coarse knots. Allow $\zeta,\tau$ to move a
small complex distance $\epsilon$ from $0,\tau_0$, $\tau_0$ real,
continuing adjoints by the opposite phases. The estimates below use
the unshifted $\W$ norm. Each shifted difference changes by $O(\epsilon)$
in the base norm. The finite-range averages, including their adjoints,
do so by the absolute row and column bounds in their measures.
For real variables $F\asymp(1+p)^{-1}$. On a bounded range of $p$
this follows from strict positivity and the value at zero. Indeed,
the interpolating transverse energy exceeds the constant-speed
kinetic energy when $p>0$ and a transverse endpoint is nonzero.
At large $p$ use $F=2/p+O(p^{-2})$. Under the shifts we claim that
$|\Delta F|\le C\epsilon/(1+p)$. At bounded $p$ the series makes
the expression analytic in $p^2,\tau$ across $p=0$. In this
continuation $p^2$ means $\sum_i q_i^\sharp q_i$, where $q_i^\sharp$
is the continuation of the adjoint symbol. At large $p$, $p^2$
changes by $O(\epsilon p)$ so the square root with positive real part
changes by $O(\epsilon)$. Differentiating the hyperbolic formula in
this fixed strip gives the bound. In the form \eqref{eq:Kel} this costs $O(\epsilon)$ from
$\W$ to $\W^*$, since $\W$ controls $J$ and $(1+p)^{-1/2}C_h$.
For the penalty use its factored form with $g^*Y-M^* f$.
There is no estimate of a spatial difference of $M^* f$ here.

The inverse series now gives an analytic inverse with uniform bound.
For real shifts in space the response to a single link has the
corresponding phase. Continue this entrywise to imaginary shifts,
choose the signs on each quadrant and use the square norm bound.
For the time coefficient of displacement $j-j_e$, move the integral
in $\tau$ a fixed small imaginary distance in the decaying direction,
using periodicity. This gives exponential decay in $|j-j_e|$ of the
spatially weighted square norm of $Y$ and $\lambda$. Reducing the
exponent and using \eqref{eq:forces} proves the claim. At fixed $h$
the kernels are absolutely summable, as are those of the original
system (the same strip argument applies to its symbol). Summing
translates solves the periodic system by matrix multiplication and
uniqueness. Shell summation, or a covering by unit boxes followed
by a reduction of exponent, gives the cyclic estimates.
\end{proof}

\subsection{Spatial kernels}

The remaining step is to recover the electric and magnetic fields
in the slab from $Y$ and the two components of $-L^*\lambda$.
Using \eqref{eq:forces} directly is useful on unequal grids. The
spatial derivative of $M^* f$ need not have a uniform bound there,
even when $f$ is bounded.
We prove the estimates on the cover. Work at one fixed time and abbreviate
$P_h$ to $P$. For spatial convolution use kernel masses relative to
\emph{counting} measure, so a probability kernel has sum one.
A weighted kernel bound means $\sum_x |K(x)|e^{\theta |x|_\infty}$
is bounded, with $\theta>0$ sufficiently small. All the estimates below
hold also after reducing $\theta$.

Let $R_s=s^2(P^2+s^2)^{-1}$ with $s\ge s_0>0$. We will use the following
bounds, including their uniformity for $s>1/h$.
\Needspace{3.5\baselineskip}
\begin{lemma}\label[lemma]{lem:mass}
$R_s$ is a probability kernel. Products of $R_{s_l}$ or of
$t^2 I+(1-t^2)R_{s_l}$, $0\le t\le1$, have uniformly bounded weighted
kernels when $\sum_l s_l^{-2}\le C$. With $D_i$ a scaled spatial
difference and $k_s=\min(s,1/h)$, for some $\epsilon>0$
\[
 \sum_x e^{\epsilon k_s |x|_\infty}|D_i R_s(x)|\le C k_s .
\]
In particular for $f$ satisfying
$|f(x)|\le H e^{\theta |x-z|_\infty}$ and vanishing at distances
$<u$ from $z$,
\begin{equation}\label{eq:away}
 |D_i(P^2+s^2)^{-1}f(z)|
 \le C H\min\{s^{-1},(u s^2)^{-1}\}\qquad (u>0).
\end{equation}
\end{lemma}

\begin{proof}
Expand the inverse in powers of the nearest-neighbor random walk with
coefficient $4/(4+h^2s^2)<1$. For $\xi\in\R^2$ this gives
\[
 \sum_x R_s(x)e^{\xi\cdot x}
 =\left(1-\frac{2}{h^2s^2}\sum_i(\cosh(h\xi_i)-1)\right)^{-1}
\]
whenever the subtracted quantity is less than one. Thus, for
$|\xi|_\infty\le\epsilon k_s$, it is at most
$\exp(C|\xi|^2/s^2)$. Multiply the moment bounds for fixed $\xi$ and only at the
end sum over the four choices of signs to dominate the radial weight. This gives the product assertion without a constant
raised to the number of factors.

For the gradient, $R_s$ is even and decreases in $|x_1|$ for fixed
$x_2$. In fact on $x_1\ge0$ the difference
$R_s(x)-R_s(x+h e_1)$ has nonnegative source under $P^2+s^2$
and its missing boundary value at $-h$ is minus the value at zero.
A negative minimum is impossible, including at zero. Decay at infinity
follows from the mass bound. With $\lambda=\epsilon k_s$, summing
this difference against $e^{\lambda x_1}$ by parts costs, after division
by $h$, at most
\[
 h^{-1} R_s(0,x_2)
   + C\lambda\sum_{x_1\ge0}e^{\lambda x_1}R_s(x).
\]
The negative half costs at most a further bounded factor.
For the first term sum against $e^{\pm\lambda x_2}$. Fourier inversion
in $x_1$ and the random walk series give
\[
 h^{-1}\sum_{x_2} e^{\pm\lambda x_2} R_s(0,x_2)
 \le C \int_{-\pi/h}^{\pi/h}\frac{s^2}{s^2+k^2}\dd k
 \le C k_s ,
\]
using $4h^{-2}\sin^2(hk/2)\ge 4k^2/\pi^2$ and absorbing
$2h^{-2}(\cosh(h\lambda)-1)$. The second term uses the moment
bound. The other direction is identical by interchange of axes.
Take $2\theta\le\epsilon\min(s_0,1)$ and use
$k_s e^{-\epsilon k_s u/2}\le C/u$ to get \eqref{eq:away}.
\end{proof}

For $s_l=\pi l/c$, $\tilde s_l=\pi(l-\tfrac12)/c$, $l\ge1$, put
\[
 A(p)=cp/\sinh(cp),\quad B_0(p)=\sech(cp),\quad
 G_0(p)=\tanh(cp)/(2p),
\]
with values $1,1,c/2$ at zero. The identities used below are
\begin{align}
 A(P)&=\prod_{l\ge1}R_{s_l},&
 B_0(P)&=\prod_{l\ge1}R_{\tilde s_l},\label{eq:prod}\\
 S_t(P)&=t\prod_{l\ge1}\big[t^2 I+(1-t^2)R_{s_l}\big],&
 G_0(P)&=\frac1c\sum_{l\ge1}(P^2+\tilde s_l^2)^{-1}.\label{eq:series}
\end{align}
The first identity is Euler's product for $\sinh x/x$. Use
$\sinh(2x)=2\sinh x\cosh x$ for the second and a quotient of
products for $S_t$. Differentiating $\log\cosh x$ gives the last
series. The products and series converge locally uniformly, with
the removable values understood at zero.
For fixed $h$ the products converge in kernel mass norm since
$\|I-R_s\|_{\ell^1\to\ell^1}\le 8h^{-2}/s^2$.
Weighted bounds pass by Fatou.

\Needspace{3.5\baselineskip}
\begin{lemma}[Smoothing and interpolation]\label[lemma]{lem:smooth}
For $0\le t\le1$, $S_t$ has a uniformly bounded weighted kernel.
The operators $A,B_0$
and their first spatial differences map weighted spatial $\ell^2_h$
to weighted supremum norm, with weight $e^{\theta|x-y|_\infty}$ about
any $y$. The kernels of
\begin{equation}\label{eq:DL}
 D_i\,\frac{1-A(P)}{P^2},\qquad
 D_i\,\frac{t-S_t(P)}{P^2}
\end{equation}
have uniformly bounded weighted sums, with quotients continued at zero.
\end{lemma}
\begin{proof}
For either product in \eqref{eq:prod}, the convolution $K$ of its
first two fixed masses has $\|K\|_\infty\le Ch^2$ by Fourier inversion
because the product of the multipliers is bounded by $C(1+|k|^2)^{-2}$
on the frequency square. Hence
$h^{-2}\sum_x K(x)^2 e^{2\theta|x|_\infty}\le C$ by \cref{lem:mass}.
Cauchy--Schwarz gives the smoothing claim with the derivative, when
needed, put on the third factor. All remaining factors together have
bounded weighted sums.

For \eqref{eq:DL} let $M_l=t^2 I+(1-t^2)R_{s_l}$.
Telescoping gives
\[
 \frac{I-\prod_l M_l}{P^2}
   = (1-t^2)\sum_{l\ge1}s_l^{-2}R_{s_l}\prod_{k<l}M_k .
\]
In the expansion of each product use the first resolvent retained
among $1,\ldots,l$, retaining $l$ for certain. Its index $J$ has
$\Prob(J\ge j)=t^{2(j-1)}$ for $1\le j\le l$. Put the derivative on
that factor. Its weighted norm is at most $CJ$ and all other factors together
cost at most $C$. Equivalently, the coefficients of the first index are
$(1-t^2)t^{2(j-1)}$ for $j<l$ and $t^{2(l-1)}$ for $j=l$, so that
\[
 (1-t^2)\E J=(1-t^2)\sum_{j=1}^l t^{2(j-1)}=1-t^{2l}\le1 .
\]
The series after differentiation is bounded by $C\sum s_l^{-2}$. Take $t=0$ for the first operator and
multiply by $t$ for the second. The endpoint $t=1$ is immediate.
\end{proof}

\subsection{Electric and magnetic fields in a slab}

Use $W_j^0=C_h X_j$. With the sign convention of \eqref{eq:forces},
variation at the shared plane and in the temporal angle gives
\begin{equation}\label{eq:jump}
 E_{j-1}(1)-E_j(0)=c F_j^s,\qquad
 d^*J_j=-c F_j^t,\qquad J_j=X_{j+1}-X_j-db_j .
\end{equation}
In fact $J_j=\int_0^1 E_j(v)\dd v$, and $d^*E'_j=0$.
Take $C_h$ of the first equation and use $C_h E=W'$ and the
interpolation for $W$. This gives
\begin{align}
 W_j^0&=G_0(P)\, C_h F_j^s+
 \tfrac12 B_0(P) C_h (X_{j-1}+X_{j+1}),\label{eq:Wtrace}\\
 W_j(v)&=S_{1-v}(P)W_j^0+S_v(P)W_{j+1}^0 .\label{eq:Wint}
\end{align}
Indeed for $p>0$ the jump of the two derivatives is
$cp\{2\cosh(cp)W_j^0-W_{j-1}^0-W_{j+1}^0\}/\sinh(cp)$.
At $p=0$ all curls vanish.

For $h\le u\le1$ and a square $B_u(z)$ of radius $u$, define the
local norm by restricting the sum in $\|\cdot\|_h$ to that square.
The second term in \eqref{eq:Wtrace} is pointwise bounded by
$C e^{-\theta\ell_e(z,j)}$ at $z$, by \cref{lem:boundary,lem:smooth}
after reducing $\theta$. For the first term split $F_j^s$ on
$B_{2u}(z)$ and its complement. The near part has global norm
$\le Cu e^{-\theta\ell_e(z,j)}$ since the square has at most
$C(u/h)^2$ sites. Use $pG_0(p)\le1/2$ and Parseval.
For the far part, at every observation in $B_u(z)$ the input satisfies
the growth hypothesis in \cref{lem:mass} with
$H=C e^{-\theta\ell_e(z,j)}$ and vanishes within radius $u$.
Thus its pointwise contribution is bounded by
\[
 C H\sum_{l\ge1}\min\{l^{-1},u^{-1}l^{-2}\}
 \le C H(1+\log(1/u)).
\]
Splitting at $\lceil1/u\rceil$ proves the last inequality.
Summing in the local norm
and using \eqref{eq:Wint} yields
\begin{equation}\label{eq:mag}
 \|W_j(v)\|_{h,B_u(z)}
 \le C u(1+\log(1/u)) e^{-\theta\ell_e(z,j)} .
\end{equation}
For the last step apply the triangle inequality to the convolution
with $S_t$, translating the entire observed square. Its translation by
$w$ costs at most $e^{\theta |w|_\infty}$, covered by \cref{lem:smooth}.
Estimating the kernel down to $h$ without separating the near part
would instead have lost a factor involving $K$.

There is a cancellation between the two one-sided traces that removes
the order-one spatial derivative of the boundary values.
Set $H_j=(E_j(0)+E_{j-1}(1))/2$. Directly from the longitudinal and
transverse interpolants,
\begin{align}
 H_j&=\tfrac12 A(P)(J_j+J_{j-1})
 -\tfrac c2 \frac{1-A(P)}{P^2}d(F_j^t+F_{j-1}^t),\label{eq:Emean}\\
 E_j(0)&=H_j-\tfrac c2 F_j^s,\qquad
 E_j(1)=H_{j+1}+\tfrac c2 F_{j+1}^s,\label{eq:Eends}\\
 E_j(v)&=S_{1-v} E_j(0)+S_v E_j(1)
       -c\,\frac{1-S_{1-v}-S_v}{P^2}dF_j^t .\label{eq:Eint}
\end{align}
To verify \eqref{eq:Emean}, the transverse terms proportional to
$cp\coth(cp)X_{j,T}$ cancel in the sum. The remaining transverse
term is $A(P)P_T(X_{j+1}-X_{j-1})/2$.
The longitudinal average is $P_L(J_j+J_{j-1})/2$. Now
$P_LJ_j=-c\,d F_j^t/p^2$ at $p>0$ by \eqref{eq:jump}.
This proves \eqref{eq:Emean}, and the difference of traces gives
\eqref{eq:Eends}. The transverse velocity satisfies the oscillator
equation, and the longitudinal velocity is constant $P_LJ_j$.
This proves \eqref{eq:Eint}. At $p=0$, $A=1$, $S_t=t$ and
$E_j(v)=X_{j+1}-X_j$, with all terms multiplied by $d$ vanishing.
These are identities for the unprojected pair. No nonlocal Helmholtz
projection needs a weighted estimate.

In $A(P)J_j$ commute the gradient on $b_j$ onto $A$.
Apply \cref{lem:smooth} to \eqref{eq:Emean}--\eqref{eq:Eint}, writing
$1-S_{1-v}-S_v=(1-v-S_{1-v})+(v-S_v)$. We have proved the stronger
pointwise estimate
\begin{equation}\label{eq:elec}
 |E_j(x,v)|\le C e^{-\theta\ell_e(x,j)}\qquad (0\le v\le1).
\end{equation}
Both endpoint values are understood from inside the indicated slab.

We can now estimate the circulation through an intermediate face.
We use the same averaging weights as in \eqref{eq:L}, this time
with the intermediate grid as output.

\begin{proof}[Proof of \cref{prop:curl}]
Use $k=r/a$, $u=k h=1/p'$. A spatial face involves a weighted sum
of $W$ at a retained time, with weights $h^2\psi_1\psi_2$ for the
intermediate grid. This follows by differencing the two boundary
edge sums and using $\psi_j(w)-\psi_j(w-1)=\phi_j(w)-\phi_{j+1}(w)$
in each direction. The support fits a square of radius $Cu$.
The $\ell^2_h$ norm of $\psi_1\psi_2$ is at most $Cu$.
Using \eqref{eq:mag} on a bounded number of squares gives
$Cu^2(1+\log(1/u)) e^{-\theta' d(X,e)}$.
For a temporal face in direction one, use
\[
 \int_{v_0}^{v_0+u}\sum_x h\psi_1(x_1)\phi_2(x_2) E_{j,1}(x,v)\dd v .
\]
This follows by differencing the two averaged spatial links and
$Lg=\nabla_{\rm c}M$ at the intermediate scale. The weight is at most $Ch/k$ on
$Ck^2$ sites, hence has sum $\le Cu$. Equation \eqref{eq:elec} and
the interval length give $Cu^2 e^{-\theta'd(X,e)}$. Interchange axes
for the other direction. This includes $k=1$. Distances from the
square to the cell differ by a bounded amount, and the actual spatial
knot distances are comparable to output grid distances. Sum over $e$
with any sufficiently small $\gamma<\theta'$, using polynomial shell
growth. Periodization can only decrease this weighted absolute bound
when distance is replaced by cyclic distance.

The feasible sets are linear fibers. A minimum for the product of two
constraints stays minimal on its intermediate fiber, since a competitor
there gives a competitor for the product. Conversely lifting an
intermediate minimizer by the preceding minimum realizes the product
minimum. For the same data the difference of two minima has zero
energy by the parallelogram identity. In the gauge \eqref{eq:saddle}
it is a gradient, by the kernel estimate for $T$ in the proof of
\cref{lem:boundary}. For the actual constraint, convert by gradients
first. The intermediate curl is therefore independent of representatives.
For cover identities one may first use finite tori made of repeated
periods and let the number of copies tend to infinity. At fixed ratios
all kernels in the identity are exponentially summable for each
localized curl or averaged link. Thus their periodized entries converge
to the cover entries. This proves the composition statement.
\end{proof}

\Needspace{3.5\baselineskip}
\begin{corollary}[Energy in a coarse cell]\label[corollary]{cor:cells}
Assign to each output root $X$ the part $F_X$ of \eqref{eq:slab}
at the minimum in its actual half-open spatial cell and time interval,
summing over colors. Let $P_X$ be any coarse face based at $X$. Then $F_X$ is positive semidefinite and
annihilates gradients. For some $\gamma>0$,
\begin{align}
 \sup_X\sum_{e,f}e^{\gamma\max(d(X,e),d(X,f))}|F_{X;ef}|&\le C,\label{eq:cellnorm}\\
 |(\curl B)_{P_X}|^2&\le C\sum_{d(X,Y)\le C'}F_Y(B,B) .\label{eq:celltrace}
\end{align}
The assignment composes by grouping child roots and multiplying by the
ratio of spacings. More precisely, for a step from $r$ to $R$, writing
$F_{r,x}$ and $F_{R,X}$ for the corresponding forms, we have
\begin{equation}\label{eq:group}
     F_{R,X}(B,B)=\frac{R}{r}\sum_{x\in X}
                      F_{r,x}(T_{r,R}B,T_{r,R}B).
\end{equation}
Here $x\in X$ means that the child cell at $x$ lies in the parent
cell at $X$.
\end{corollary}
\begin{proof}
Use \eqref{eq:mag} at $u=1$ and \eqref{eq:elec} on both columns
of the polarized form, then Cauchy--Schwarz. Coarse gradients have
zero attainable energy. On the cover this also holds for gradients
of polynomial growth by cutoff and absolute convergence. For the
spatial output face let $I(v)$ be the averaged flux. Its weights on
$W$ are bounded by $Ch^2$ on $O(h^{-2})$ sites and its derivative is
the signed sum of the four averaged edge values of $E$, with the same
bounds by \eqref{eq:L}. The identity
$I(0)=\int_0^1[I(v)-(1-v)I'(v)]\dd v$ gives \eqref{eq:celltrace}.
A temporal face uses the integrated edge directly. This proof holds
for any bounded input on the cover by local limits, since the curl
identities are linear with absolutely summable coefficients.
For the normalization on a finite periodic input, polarization gives
\[
 \sum_{X\bmod\Lambda} F_X(B',B)
 =\tfrac12\ip{Y(B')}{K_{\rm el} Y(B)}_h
 =-\tfrac12\ip{B'}{\lambda(B)} .
\]
The factor $1/2$ here comes from the normalization of the action.
Grouping the actual half-open cells and changing the prefactor
in \eqref{eq:slab} gives the final assertion for each cell separately.
\end{proof}

\section{Integration at fixed coarse field}\label{sec:fiber}

Fix a step from spacing $z$ to $z'=lz$. We want to integrate the
fine links over the fiber $\mc B(U)=B$ of the averaging map.
There are two issues. Even over a flat field $B$ the fiber
contains entire gauge orbits. Once these have been integrated
out, we need a choice of coordinates that is local, since we
will eventually reconstruct the links near the two observation
planes. We describe the action to be integrated before constructing
these coordinates.

In either range of \cref{sec:boxes} the shortest period at
spacing $z$ is much larger than $|\log z|$. Thus finite-period
errors obey \eqref{eq:periodseparation} throughout the integration.

\subsection{The form of the action}

On the cover use the coordinate-ordered paths from $x$ which take the
signed displacement in direction one, then two, then three.
Their union is a tree. Write $\chi_{x,e}(U)$ for the logarithm of the
loop out to $e$, across it and back along this tree. Multiply the log
by a smooth conjugation-invariant cutoff supported strictly inside
its injectivity ball and equal to one in a smaller ball, setting the
result to zero elsewhere. Tree edges give zero. Write $\pi_x$ for
the linear circulation in the same loops. A path of length $s$ closed
in its coordinate box is a product of conjugates of at most $Cs^2$
plaquettes or their inverses. To obtain the product, commute adjacent
steps to coordinate order, recording one plaquette per interchange, then cancel opposite
steps. Consequently, with $D=D(x,e)$ the maximum grid distance of the edge
endpoints from the root,
\begin{equation}\label{eq:path}
 |\chi_{x,e}|\le C(1+D)^2\max_{p\text{ in the box}} d_G(U_p,1).
\end{equation}
Each fixed derivative has an absolute sum bounded by a polynomial in
$1+D$, by differentiating the path products and the smooth cutoff.
All paths on a torus are evaluated on the periodic extension.

All logarithms of group elements are in angle units, inverse to
$e(A)$ near zero. The loop variables $\chi_x$ transform by a
single adjoint rotation at $x$ under a gauge transformation.
They allow a local expansion even in a field whose transport
around the torus is far from the identity.

We use actions of the form
\begin{equation}\label{eq:list}
 \begin{aligned}
 S_z(U)&=\sum_{x\bmod\Lambda}\sum_{j=0}^4 z^{j-1}
       \sum_{k=2}^{10-2j}F^{j,k}_{z,x}[\chi_x(U)^{\otimes k}],\\
 \sup_x\sum_{\boldsymbol e}
       e^{\alpha\max_i D(x,e_i)}|F^{j,k}_{z,x;\boldsymbol e}|
        &\le M_* .
 \end{aligned}
\end{equation}
Here $\Lambda$ is the period lattice, $\boldsymbol e$ includes color slots
on the cover, and tensors are symmetric and invariant under simultaneous
adjoint rotation. Translating the roots and links also translates the sequences
of first interval lengths. The coefficients on the cover use the infinite
periodic pattern, without choosing a period in time. For $(j,k)=(0,2)$
take $F_x$ of \cref{cor:cells} restricted to nontree inputs, extending
a nontree array by zero on the tree. Indeed $\pi_x A-A$ is a gradient,
so $F_x(\pi_x A,\pi_x A)=F_x(A,A)$, even for bounded $A$ since the
tree potential has at most linear growth. For this one coefficient
the stronger bound \eqref{eq:cellnorm} is available independently of
$\alpha$.

We call the $j=0$ part of $zS_z$ the classical action.
The cutoff $10-2j$ has two uses. On regular fields the first
discarded degree costs a power strictly higher than $z^4$ per
site, since $j-1+(11-2j)\eta\ge4.39$. Each Gaussian contraction
in the integration below uses two derivatives and gains one power
of $z$. The retained degrees thus suffice also after integration.

\Needspace{3.5\baselineskip}
\begin{proposition}[Integration over one scale]\label[proposition]{prop:step}
Starting with the action at $a$ constructed in \cref{sec:initial},
there are actions \eqref{eq:list} at every listed spacing, with
common $\alpha,M_*>0$, having the following properties. Given
a regular parent $B$, one can reconstruct the child in a fixed
gauge as $\Phi_B(y)$ on a product cube $\mc C$. Independent
Haar gauges at the nonanchor vertices restore the remaining
variables. The chart contains every regular preimage of $B$.
Write $J_B(y)$ for the positive Jacobian relative to parent Haar
measure, Lebesgue measure in $y$ and the internal Haar measures.
For $\mc D=\mc C$ or its subset yielding regular children,
\begin{equation}\label{eq:step}
 \log\int_{\mc D}e^{-S_z(\Phi_B(y))}J_B(y)\dd y
     =a_{z,z'}-S_{z'}(B)+O_m(v_z z^4).
\end{equation}
$a_{z,z'}$ is the number of parent time layers times a scalar depending
only on the spatial pattern and scales. On a uniform grid it is a
constant per parent site times $v_{z'}$, independent of the periods.
The same formula holds with $\rho$-regularity at both levels for
any fixed $0<\rho\le1$, with the same action and scalar, and an
error constant allowed to depend on $\rho$. The energy
\begin{equation}\label{eq:energy}
   \mc E_B(y)=zS_z(\Phi_B(y))-z\log J_B(y)
\end{equation}
and the reconstruction satisfy the one-step bounds in
part~(iii) of \cref{prop:histories}.
In particular we have the following derivative bounds for
$p=2,3$, with some $\epsilon>0$,
\begin{equation}\label{eq:deriv}
 \sup_{i_1}\sum_{i_2,\ldots,i_p}
 e^{\epsilon\diam(i_1,\ldots,i_p)}
 \sup_{B,y}|\partial_{i_1}\cdots\partial_{i_p}\mc E_B|\le C_m .
\end{equation}
\end{proposition}

We first establish the coordinate and convexity assertions assuming
a finite bound in \eqref{eq:list}. In \cref{sec:iteration} we
prove the integral estimate and show that the bound can be chosen
uniformly in the depth. For this last argument only derivatives
at the trivial field are required.

\subsection{A local change of variables}

Color the parent vertices by the parity of the sum of their three
coordinates. All parent periods are even. We call the six links incident
to a vertex its star. At each black anchor reserve the six incident
child links, oriented outwards.
A path in \eqref{eq:paths} touches a reserved edge only at the star of its black
endpoint. Indeed, each connector moves strictly less than the minimum
anchor gap in either spatial direction. A straight segment can hit
an anchor only with zero transverse offsets. Its longitudinal endpoints
are shifted by less than the minimum neighboring gaps, so it can hit
only the two indicated anchors. Each output link belongs to exactly
one star.

Gauge fix a forest rooted at all anchors. In white half-open cells
reduce nonzero coordinates to zero in order. From a nonanchor in a
black cell advance in direction one to the next white cell, and follow
its rule. No forest edge touches a black anchor. The remaining path
length decreases at each step and is at most $4(l+1)$, including
rectangular cells. Use the transport on each path to put the forest
links at identity. The product Haar law becomes independent Haar
variables at nonanchors and product Haar on the off-forest links.
Indeed, conditional on the forest variables, left and right
invariance retain product Haar on all remaining links. Change the
forest edges to path products in order from roots outwards. This is triangular with Haar translations or inversion at
each vertex. Its inverse restores each link using only the two endpoint
gauges.

In the flat frame at a black anchor write $v_{\pm i}$ for the outgoing
star variations. The six output variations are
\begin{align}
 C_0&=\sum_{a=1}^2\frac{l-1}{2l^a}(v_{+a}+v_{-a}),\nonumber\\
 d_{\pm i}&=C_0+\frac{l+1}{2l^2}v_{\pm i}
                    -\frac{l-1}{2l^2}v_{\mp i}\quad(i=1,2),&
 d_{\pm3}&=C_0+l^{-2}v_{\pm3}.\label{eq:star}
\end{align}
The first connector uses edge $\pm a$ when earlier offsets vanish
and this offset has the required sign. In the oriented longitudinal
coordinate, the straight spatial segment uses the outgoing edge for
offset $\le0$ and the opposite incoming edge for offset $<0$,
provided the transverse offset vanishes. This is unchanged at length
$l+1$. In time both offsets must vanish. At identity normalization
acts as identity on tangents. The antisymmetric spatial eigenvalues
are $1/l,1/l$. On the symmetric spatial pair the matrix is $l^{-2}I$
plus a rank-one map with trace $1-l^{-2}$. The last diagonal block is
$l^{-2} I_2$. Thus the determinant per color is $l^{-8}$, and the
absolute Haar determinant at identity in three colors is $l^{-24}$.

Use a reference child with identity on interior links of each half-open
cell and the corresponding parent link at every crossing of its boundary.
Put it in the forest gauge by transformations equal to identity at
anchors. On each unreserved off-forest edge write the actual gauged
link as $e(y_e)$ times its reference, in a fixed orientation. Use
analogous variables on the reserved edges. On the bounded parent
neighborhood of one star choose a tree frame. By \eqref{eq:path}
the parent links, the gauged references and the residual in the six
output equations at zero are within $C_m\delta$ of their flat values
when the parent plaquette bound is $\delta$. The derivative in the
reserved block is within $C_m\delta$ of \eqref{eq:star}.
Here one extends the parent transformation to each cell before fixing
the forest. After fixing, the transformation at any vertex is the
transformation of its forest root, so a left exponential variable
rotates by the adjoint at the initial root. These rotations are
isometries in three-vector norm.

The finitely many local patterns for fixed $m$ and uniform lower
bound on the lengths of the average quaternions give uniform bounds
on each fixed derivative on a slightly enlarged neighborhood. More explicitly, subtract the
linear map \eqref{eq:star} from the equation in logarithms of output
errors and apply its inverse to the residual. On a small fixed ball
in the reserved variables this fixed point map has derivative bounded
by $1/2$, and maps zero within half its radius if $\delta$ and the
free radius are small. This gives a unique small solution, smooth by
implicit differentiation, independent from star to star given the
unreserved links. The resulting reconstruction has fixed range.
One may first work on products of three-vector balls and later put
scalar cubes strictly inside them. This keeps all local rotations
within the domain.

To see coverage, in forest gauge an edge represents a bounded path
between two roots. Its reference represents another such path made
out of parent links. Replace each parent link by the corresponding
straight child transport. When the child curvature is at most
$\delta_f$, every path product is within $C_m\delta_f$ of the straight transport
by filling. Lipschitz continuity of normalization gives the same
order of discrepancy for each replacement. The remaining paths
have the same lifted endpoints in a bounded box, so filling again
bounds their difference by $C_m\delta_f$. This applies to reserved
and unreserved links. Hence every $\rho$-regular preimage has variables of size at most
$C_m\rho z^\eta$ and belongs to the unique small branch.

Let $D_s$ denote the derivative of the six outputs with respect to the
six actual reserved links at star $s$, in Haar orthonormal frames with
all actual unreserved links fixed. For the free edges $f$ the density is
\begin{equation}\label{eq:J}
 J_B(y)=\prod_s|\det D_s|^{-1}
  \prod_f\frac{1}{16\pi^2}
       \left(\frac{\sin(|y_f|/2)}{|y_f|/2}\right)^2 .
\end{equation}
First change reserved links to $B$ keeping unreserved links fixed, then
translate the latter relative to the references at fixed $B$. Both
changes are block triangular in that order, explaining why derivatives
of the references in $B$ do not enter. The density in the second
product is the exponential volume element of the radius-two sphere
divided by its volume. Local inverse charts give the same formula on
overlaps by uniqueness. Equivalently, the parametrization and its inverse
(applying $\mc B$ and then reading off the free variables) give a diffeomorphism
on the open chart image, with Borel restriction to the sets in use.
The number of real free coordinates is
$3[3v_z-(v_z-v_{z'})-3v_{z'}]=6(v_z-v_{z'})$.
In particular all log volume terms are sums of smooth local terms.
This proves the claimed measure statement even if further distant
branches of the output equation exist outside the regular set.

\subsection{Local estimates and uniform convexity}\label{sec:local}
We record the estimates on kernels that will also be used in taking
Taylor coefficients. Label positions by parent cells, keeping orientation,
color and type as separate finite labels. For a marked kernel $K$
use
\begin{equation}\label{eq:mark}
 \max_j\sup_{i_j}\sum_{(i_s)_{s\ne j}}
    e^{\epsilon\diam(i_1,\ldots,i_a)}\sup |K(i_1,\ldots,i_a)|.
\end{equation}
A specified root is an additional label. The entrywise supremum runs
over admitted backgrounds and coordinate neighborhoods. For a derivative
of an extensive sum at least one derivative label remains. A scalar
trace is rooted at one diagonal location, summed over its whole color
block. For a connected contraction of a fixed number of such kernels,
the bound is the product of the bounds, up to finite label factors.
To see this, choose a spanning tree of the identifications, retain a prescribed
external index in its initial factor, drop surplus equalities in
absolute sums and sum leaves first. Output diameter is at most the
sum of factor diameters. This applies also to repeated labels and
self-identifications.

Use the maximum grid distance in all three axes here and for tree
radii, changing exponential rates as necessary. A term of input radius
$D$ uses, after reconstruction, a set of diameter at most $2D/l+C$.
Derivatives of fixed order, choices of path occurrences and roots of
a given radius touching a fixed label cost at most $C_m(1+D)^b$
for some fixed $b$. Indeed each path has $O(1+D)$ edges, all touched
roots lie in a box of volume $O_m((1+D)^3)$ and the chart derivatives
have fixed range. Thus at exponent $2\alpha$ the sum is bounded by
\[
 C_m M_* \sum_{D\ge0}(1+D)^b
       \exp\{-\alpha D+2\alpha(2D/l+C)\}<\infty
\]
for $m>4$. This calculation allows one to fix \emph{any} marked label.
For a periodic evaluation the same proof sums lifted occurrences with
one occurrence fixed. It also bounds dependence on exterior data because a term touching
both the observed index and a changed variable has support diameter
at least the separation. Reserve part of the
exponent for that separation, keeping the support marked when
necessary. This argument uses actual support, including undifferentiated
path factors.

\Needspace{3.5\baselineskip}
\begin{lemma}[Locality under contraction]\label[lemma]{lem:exterior}
For two backgrounds let $Z$ be the set of locations of their unequal
entries. For a kernel difference $\delta K$, use the norm in
\eqref{eq:mark} with weight
\[
 \exp\big(\lambda[\diam(i_1,\ldots,i_a)+d(i_j,Z)]\big)
\]
when $i_j$ is the retained label. Take the supremum over pairs with
this same $Z$, and then over $Z\ne\varnothing$. The action and chart
kernels just described have bounded difference norm for some
$\lambda>0$. If one forms a connected contraction, this property
is preserved at a possibly smaller fixed exponent.
\end{lemma}
\begin{proof}
For the original kernels only summands whose support meets $Z$ can
change. Both terms in the weight are bounded by the diameter of that
support. Apply the preceding bound on the diameter of the support,
with a factor two for the difference. For the contraction telescope one changed factor
at a time. In the spanning tree run from the retained label to a
label $q$ in the changed factor along shared indices. By the triangle
inequality the distance of the retained label to $Z$ is at most
$d(q,Z)$ plus the sum of diameters on that path before the changed
factor. Its weight is paid by the difference norm there and ordinary
norms at $2\lambda$ elsewhere. Summing the leaves proves the bound.
For a series of products with small ordinary norms, the choice of
changed factor costs only the number of factors. In particular
products of $a$ factors of norm at most $1/2$ give a majorant
$C a\,2^{1-a}$. One can always choose the small radius for the
undifferentiated factors at the required larger exponent.
\end{proof}

This lemma also applies to substitution into a smooth kernel if the
substituted arrays $u,\tilde u$ satisfy
$|u_i-\tilde u_i|\le C e^{-\lambda d(i,Z)}$. Split the difference
at common $\tilde u$, then integrate the derivative in $u$ along
the joining segment at fixed background. The latter is a contraction
with the single-index difference $u-\tilde u$. This argument
requires a segment only in the free coordinates. It never connects
two different gauge backgrounds by a segment of regular fields.

Let $\mc F$ denote the classical part $j=0$ of $zS_z(\Phi_B(y))$.
We will also use $\mc F_s=\mc F_{\rm quad}+s\mc R$ for $0\le s\le1$, where $\mc F_{\rm quad}$
contains the quadratic tensors in the nonlinear tree variables and
$\mc R$ the other classical tensors. At identity the first derivatives
vanish. With $B$ fixed, the differential of a free variation gives
a child one-form $A$ in forest gauge with zero linearized output.
Closing each free path as in the coverage proof, use that the weighted
average variation of the parent paths is zero. The difference between
each straight path and its average, and between the two remaining
paths, is a sum of boundedly many child curls with bounded coefficients.
Every child face is used with bounded multiplicity. Since at fixed
parent the free variations are the corresponding actual edge
variations, this gives
\[
 \|\dot y\|_2^2\le C_m\sum_p|(\curl A)_p|^2
     \le C_m'\sum_X F_X(A,A).
\]
Use \eqref{eq:celltrace} in the last inequality. This proves the
flat Hessian gap for all $s$ on tori and for finite supports on
the cover. It uses only the assigned quadratic form and the chart.

For completeness, let $Q$ be this Hessian evaluated instead at
$y=0$ and small parent curvature. Localize by translates of
$(1-d(\cdot,x)/W)_+$ divided at each location by the square root
of the sum of their squares. The denominator squared is comparable
to $W^3$ for periods bigger than $8W$. The normalized functions
$\theta_x$ satisfy $\sum_x(\theta_x(i)-\theta_x(j))^2
\le C d(i,j)^2/W^2$, by counting the nonzero summands and using
the Lipschitz bound. Since
$1-\sum_x\theta_x(i)\theta_x(j)=\tfrac12\sum_x(\theta_x(i)-\theta_x(j))^2$,
the difference between the form and the sum of its localizations
is at most $C_m W^{-2}\|\dot y\|_2^2$ by \eqref{eq:mark}.
Compare each localized form in a tree frame on its doubled window
with the flat form on the same labels. Terms reaching outside that
window cost at most $C_m e^{-\epsilon W}$ in row and column sums,
and all others change by $C_{m,W}\delta$ by \eqref{eq:path} and
the derivative bounds. The frame changes are orthogonal on each triple.
Choose $W$ large then the parent threshold small. The flat gap persists.
Uniform third derivatives in \eqref{eq:mark} extend it throughout a
fixed small cube. Adding the other terms of $zS_z$ and $-z\log J_B$
changes the Hessian by at most $C_m z$ in row and column sums.
This proves the gap, \eqref{eq:deriv} and the exterior gradient
assertion of \cref{prop:step}. The same proof works on larger product
neighborhoods of three-vectors used before restricting to a cube.

\subsection{The minimum on the fiber}\label{sec:stationary}
On the cover an extensive action is used only through its gradients,
derivatives, or individual rooted summands. Absolute sums above give
smooth maps of bounded arrays in the supremum norm. In fact Taylor's
formula on each input term with the next derivative summed in absolute
value bounds the remainder in that norm. All estimates below are uniform
on the cover and on the admitted tori.

For a symmetric matrix $Q\ge g_* I$ with \eqref{eq:mark}, let $D$ denote multiplication
by $\exp(\lambda\min(d(i,i_0),L))$. For sufficiently small $\lambda>0$,
$\|D QD^{-1}-Q\|_{2\to2}\le C\lambda$, uniformly in $i_0,L$.
Indeed $|e^t-1|\le |t|e^{|t|}$ and use the row and column sums.
Choose $\lambda$ small compared with $g_*$. The inverse series, then
$L\to\infty$, gives
\begin{equation}\label{eq:res}
 |(Q+tI)^{-1}_{ij}|\le \frac{C}{g_*+t}e^{-\lambda d(i,j)}
 \qquad(t\ge0).
\end{equation}
This is entrywise uniform. Summing at a smaller exponent gives
\eqref{eq:mark}, and the two inverse identities hold also on bounded
arrays by absolute convergence.

At $y=0$ every child plaquette is within $C_m\delta$ of identity
by local tree frames and the star equation. Equation \eqref{eq:path}
and the lack of terms below degree two therefore imply
$\|\partial_y \mc F_s(0)\|_\infty\le C_m\delta$.
Freeze the Hessian at zero and solve by the iteration
$y\mapsto y-Q(0)^{-1}\partial_y \mc F_s(y)$. By \eqref{eq:res}
and the third derivatives this is a contraction on a fixed sufficiently
small supremum ball. It has a unique solution $u_s(B)$ there, with
$\|u_s\|_\infty\le C_m\delta$. On a finite cube it is the unique
classical minimum by convexity. Write $u=u_1$.

With $Q_s=\partial_y^2 \mc F_s$, implicit differentiation gives
$D_B u_s=-Q_s(u_s)^{-1}\partial_B\partial_y \mc F_s(u_s)$.
In all higher derivatives isolate $Q_s(u_s)$ times the unknown
derivative. All other terms are connected products of previously obtained derivatives and action derivatives.
Thus \eqref{eq:mark} holds at every fixed order, possibly at a smaller
positive exponent. If $B,\widetilde B$ agree on a ball, subtract
the two gradient equations at the common point $u_s(\widetilde B)$.
The remaining difference in $u_s$ is multiplied by the Hessian
averaged on the joining segment at fixed $B$, still uniformly positive.
Its inverse has \eqref{eq:res}. Convolution with the exterior gradient
bound gives exponential insensitivity in the inner ball. To spell out
the summation, insert at location $j$ a difference bounded by
$C e^{-\lambda (D-d(i,j))_+}$, multiply by
$C e^{-\lambda d(i,j)}$, and reserve half the exponent for summation.
Differences of inverses use $Q^{-1}-\widetilde Q^{-1}
=Q^{-1}(\widetilde Q-Q)\widetilde Q^{-1}$. Now apply \cref{lem:exterior} to the inverses and to each
differentiated equation, using its substitution statement with
the bound just proved for $u_s(B)-u_s(\widetilde B)$. This gives
exterior bounds for all fixed derivatives. This reasoning compares arbitrary holonomies directly.

\subsection{The plaquettes at the minimum}\label{sec:taylorrule}

The small constant in front of the curvature at the minimum is
important. A bound by an arbitrary multiple of the parent
curvature would not ensure that the child can pass the next test.
For a rooted covariant output or invariant scalar with the preceding
locality, use the following Taylor procedure. Lift a box of radius
$D_0=L\log(1/z)$ about its root on the parent cover. Put the field
in the tree frame there, extending the gauge transformation arbitrarily
outside. Keep just the inside links, setting the other links to identity
in this frame. The change at the root is $O(C_m e^{-\epsilon D_0})$.
The kept angles are bounded by $C(1+D_0)^2\delta$ by \eqref{eq:path}.
The new field and its radial line to identity have small enough
curvature for the fixed neighborhoods by this bound. These neighborhoods
allow a fixed curvature regardless of the shrinking threshold. Taylor expansion in these
angles has the ordinary supremum-norm remainder by \eqref{eq:mark}.
Restoring the Taylor coefficients outside the box costs another
exponential tail, since the cut logs are bounded. To lift a periodic input for this comparison, group translated roots
with a derivative occurrence fixed. The periodic gradient then equals
the cover gradient on periodic arrays, so the unique stationary
solution repeats exactly.

Take a $\rho$-regular parent $B$, so that $\delta=\rho(lz)^\eta$.
Apply this procedure to the logarithm of each reconstructed child
plaquette at $u_s(B)$, in the frame of its starting forest root.
Its derivative at identity is the minimizing circulation.
Indeed differentiation of the fiber equation gives the linear
constraint, and differentiation of stationarity gives orthogonality
in the quadratic form to the kernel variations in forest gauge.
Every compatible variation is of this type modulo internal gradients
by the invertible linear star system. The positive cell assignment
therefore identifies the lift by \cref{prop:curl,cor:cells}.
The forest root is within a bounded number of parent cells, independent
of $l$. Sum the estimate of \cref{prop:curl} against the parent filling
bound $C(1+D)^2\delta$, absorbing the polynomial by the exponential.
Taking $L$ large gives the bound
\begin{equation}\label{eq:margin}
 C l^{-2}(1+\log l)\rho(lz)^\eta
 +C_m(1+|\log z|)^4(lz)^{2\eta}+C_m z^5 .
\end{equation}
Only the first $C$ must be independent of the single ratio. Choose
$m$ so that $C l^{\eta-2}(1+\log l)<1/4$ for all $l\ge m$,
then choose the last spacing small depending on $m,\rho$. All
stationary plaquettes are then within $\rho z^\eta/2$.
Write $\mc D_{\rm reg}$ for the set of $y\in\mc C$ giving a
$\rho$-regular child. Bounded local derivatives give the inclusions
\begin{equation}\label{eq:ball}
 \{\|y-u\|_\infty\le b_m\rho z^\eta\}
 \subseteq \mc D_{\rm reg}
 \subseteq\{\|y\|_\infty\le C_m\rho z^\eta\}\subseteq\mc C .
\end{equation}
For the last two inclusions use coverage, shrinking $z$ after choosing
the fixed cube. The first inclusion holds also for $u_s$.
This is the margin required for the logarithmic integration error.

To pass from the classical minimum $u$ to the minimum $y_B$ of
\eqref{eq:energy}, observe that the remaining terms have gradient
$O_m(z)$ in each coordinate and Hessian of norm $O_m(z)$. The
same contraction argument applies. Subtracting the two stationary
equations and using \eqref{eq:res} for the averaged Hessian gives
$\|y_B-u\|_\infty\le C_m z$. Both minima stay a fixed distance
from the boundary of the cube. Taking $\rho=1$ in \eqref{eq:ball}
gives the required window of radius $b_0 z^\eta$ about $y_B$ after
decreasing $b_0$. For a $\rho$-regular parent the estimate
$\|u\|_\infty\le C_m\rho(lz)^\eta$ and the second inclusion in
\eqref{eq:ball} give \eqref{eq:thin}.

\section{Iteration of the local expansion}\label{sec:iteration}

The integral in \eqref{eq:step} is finite dimensional, but its
dimension can grow as fast as $z^{-3}$. In an ordinary saddle point
calculation one might expand the exponential of the interaction
and integrate each term against a Gaussian. A square of a sum
over sites would then give two sums over the volume. We need
an error in the \emph{logarithm} with only one factor of volume.
We first make the classical action quadratic by a smooth change
of variables, then vary the variance of the Gaussian. At each
order the resulting formula contains only connected contractions.

\subsection{Quadratic coordinates near the minimum}

Suppress the parent $B$. On a neighborhood of $u=u_1$ put $x=y-u$ and
\begin{equation}\label{eq:morse}
 H(x)=2\int_0^1(1-t)\partial_y^2 \mc F(u+tx)\dd t,\qquad
 P(x)=H(x)^{1/2},\qquad w(x)=P(x)x .
\end{equation}
Then $\mc F(u+x)=\mc F(u)+|w|^2/2$ exactly. In this section $H$ and $P$ are matrices on the free coordinates. For $H$ in the uniform positive range use
\begin{align}
 H^{-1/2}&=\pi^{-1}\int_0^\infty t^{-1/2}(H+tI)^{-1}\dd t,\nonumber\\
 \log H&=\int_0^\infty
 \big[(1+t)^{-1}I-(H+tI)^{-1}\big]\dd t .\label{eq:matrix}
\end{align}
These follow from the scalar integrals by spectral calculus.
For the second use $(H-I)(H+tI)^{-1}/(1+t)$ before estimating.
Equation \eqref{eq:res} makes the integrals absolutely convergent
in a weighted row and column norm, even with entrywise suprema.
Derivatives insert differentiated Hessians between resolvents.
For each fixed derivative order all resulting products are connected
and have integrable majorants by \eqref{eq:mark}. Multiplying by $H$
gives $P$. The same statements apply to derivatives in the parent links.

Write $Dw=P(I+K)$, where
\[
 K_{ij}=\sum_{a,b}(P^{-1})_{ia}(\partial_j P_{ab})x_b .
\]
Its weighted absolute row and column sums are $O_m(\|x\|_\infty)$,
by the three marked indices of $\partial P$. Also $Dw-P(0)$
has that bound. In particular the following construction uses radii
independent of dimension. Choose an outer centered neighborhood where
the weighted norm of $K$ and the supremum operator norm of
$P(0)^{-1}(Dw-P(0))$ are at most $1/2$. Then $w$ is injective
by integrating its derivative after multiplying by $P(0)^{-1}$.
If this neighborhood contains a cube of radius $r_0$, solve
\[
 x=P(0)^{-1}w-P(0)^{-1}(P(x)-P(0))x
\]
by contraction on that cube for $\|w\|_\infty\le r_1$ with
$r_1\|P(0)^{-1}\|_{\infty\to\infty}\le r_0/2$. The inverse is
uniformly Lipschitz and has the derivative bounds \eqref{eq:mark},
by implicit differentiation using $(I+K)^{-1}P^{-1}$.
One can make all the neighborhoods in this construction products of
three-vector balls by changing the constants by fixed factors.
Then all the inverse operations are equivariant under changes of frame.

The determinant is positive by homotopy from $x=0$. Its logarithm is
\begin{equation}\label{eq:logjac}
 \log\det Dw=\tfrac12\Tr\log H+
   \sum_{a\ge1}\frac{(-1)^{a+1}}a\Tr(K^a).
\end{equation}
Keep one diagonal block as root. For fixed derivative order $s$ the
series of its rooted derivatives converges since at most $s$ factors
are differentiated, there are $O_s((1+a)^s)$ choices, and the other
factors have norm at most $1/2$. This proves locality and exterior
insensitivity for the logarithm, also by telescoping a difference of
products. The inverse coordinate map has the latter property by
subtracting its contraction equations, or inverting the average
of $Dw$ between the two solutions at fixed background. That average
is a small weighted perturbation of $P(0)$.

Write $S_z(\Phi_B)=z^{-1} \mc F+\sum_{j=1}^4 z^{j-1}U_j$.
On the inner $w$ neighborhood form the four functions
\begin{equation}\label{eq:V}
 V_1=U_1-\log J_B+\log\det Dw,\qquad V_j=U_j\quad(2\le j\le4),
 \qquad V=\sum_{j=1}^4 z^{j-1}V_j ,
\end{equation}
all evaluated through $y=u+x(w)$. The sign in \eqref{eq:V} comes from
$\dd y=(\det Dw)^{-1}\dd w$.
Extend the $V_j$ to all $w$ by first replacing each three-vector
by a smooth radial function equal to itself on the ball of radius
$r_1/4$ and of norm below $r_1/2$ everywhere, for example a smooth
radial cutoff times the vector. Choose the \emph{integration} cube
$\mc C$ centered at $y=0$ sufficiently small, and then the parent
curvature small enough, that every $y\in\mc C$ has $\|y-u\|_\infty<r_0$
and every triple of its $w$ image has norm $<r_1/4$.
This is possible by the uniform row sums of $P$. The extension now
agrees on the entire image of both domains, irrespective of its shape.
One may leave a further centered cube about $u$ containing $\mc C$
inside the region of agreement. The regular coverage and margin
\eqref{eq:ball} continue to hold. The nested construction ensures
the smoothness needed for the differentiated identities below,
which does not follow from a Lipschitz extension alone.

The resulting functions are bounded at fixed volume with
$\sup_i\|\partial_i V\|_\infty\le C_m$ and higher derivatives
satisfying \eqref{eq:mark} with a root for individual summands.
They are sums over $O_m(v_z)$ roots. All their Taylor coefficients
at $w=0$ apart from the explicit powers of $z$ are independent of
the extension and the radii.

Let $\nu$ be the normalized density proportional to
$\exp(-|w|^2/(2z)-V(w))$ on all of $\R^d$, $d=6(v_z-v_{z'})$.
Conditional on all other coordinates, the logarithm of the
factor multiplying the scalar Gaussian has Lipschitz constant
at most a fixed $L$. Completing the square on both half-lines
gives
\[
 \E_\nu(e^{s|w_i|/z}\mid w_{\ne i})\le 2e^{s^2/(2z)+Ls}
 \qquad(s\ge0).
\]
Indeed translate the positive half-line integral by $-s$ and the
negative one by $s$, bounding each translated integral by the
full one. With $s=\varepsilon z^\eta\ge4Lz$, the conditional
probability of $|w_i|>s$ is at most $2e^{-s^2/(4z)}$. This bound
survives conditioning on restrictions on any of the other
coordinates. Choose a fixed $\varepsilon>0$ sufficiently small.
By \eqref{eq:ball} and the inverse Lipschitz bound, the product
of these intervals lies in the image of either integration
domain in \eqref{eq:step}. Its probability is at least
$(1-2e^{-\varepsilon^2 z^{-\kappa}/4})^d$.
Thus, writing $\xi$ for a standard Gaussian vector in $\R^d$
and $I_{\mc D}$ for the integral in \eqref{eq:step}, we have
\begin{equation}\label{eq:interpolate}
 -\log I_{\mc D}=\frac{\mc F(u)}z-\frac d2\log(2\pi z)
        -\log\E e^{-V(\sqrt z\,\xi)}
        +O_m(v_z e^{-c_1 z^{-\kappa}}).
\end{equation}
In particular the error is $O_m(v_z z^4)$. Using a product of
conditional probabilities gives a bound directly on the logarithm.

\subsection{Varying the Gaussian variance}\label{sec:heatflow}

If we replace $z$ by $t$ in the covariance alone, then
$\E\exp(-V(w+\sqrt t\,\xi))$ solves the heat equation.
The equation for its negative logarithm has just one nonlinear
term, a squared gradient. The two factors in that term share
a differentiation index.

\Needspace{3.5\baselineskip}
\begin{lemma}\label[lemma]{lem:heatflow}
Keep the extended $V_j$ of \eqref{eq:V} fixed.
For $r,s\ge0$, $r+s\le3$, define
functions $C_{r,s}(w)$ by $C_{r,0}=V_{r+1}$ and, for $r+s\le2$,
\begin{equation}\label{eq:heatcoef}
 2(s+1)C_{r,s+1}
 =\Delta_w C_{r,s}-
 \sum_{\substack{r_1+r_2=r\\s_1+s_2=s}}
    \nabla_w C_{r_1,s_1}\cdot\nabla_w C_{r_2,s_2}.
\end{equation}
The sum includes both orders of distinct pairs. With
$P_j=\sum_{r+s=j-1}C_{r,s}(0)$ one has
\begin{equation}\label{eq:bulk}
 \left|-\log\E e^{-V(\sqrt z\,\xi)}
               -\sum_{j=1}^4 z^{j-1}P_j\right|\le C_m v_z z^4
              \qquad (0<z\le1).
\end{equation}
The $P_j$ are sums of local terms with the derivative and exterior
bounds of \cref{sec:local}.
\end{lemma}
\begin{proof}
Write $W(t,w)=\sum_{r+s\le3}z^rt^s C_{r,s}(w)$ for $0\le t\le z$.
Initially $W(0,\cdot)=V$. In the residual
\[
 R=\partial_t W-\tfrac12\Delta_w W+\tfrac12|\nabla_w W|^2
\]
the terms of total degree at most two in $z,t$ cancel by
\eqref{eq:heatcoef}. Every coefficient of the residual is bounded
in absolute value by $C_m v_z$. Indeed a Laplacian closes two
derivative indices at a single vertex and the dot product joins
two expressions at one derivative index. Keep the old root for a
Laplacian and the root of the first operand for a dot product.
By \eqref{eq:mark} the absolute sum per retained root stays bounded.
For example if $F=\sum_x F_x$ and $H=\sum_y H_y$, the product
rooted at $x$ has the estimate
\[
 \sum_{i,y}\sup|\partial_i F_x|\sup|\partial_i H_y|
 \le\left(\sum_i\sup|\partial_i F_x|\right)
          \sup_i\left(\sum_y\sup|\partial_i H_y|\right).
\]
Taking further derivatives distributes them among the factors.
No term in $C_{r,s}$ uses more than $2s$ derivatives of any input,
and the residual takes at most two more. It follows that
$\sup|R|\le C_m v_z z^3$.

Set $f=e^{-W}$ and $F(t)=\E f(t,\sqrt{z-t}\,\xi)$. On $0<t<z$,
\[
 F'(t)=\E\big[(\partial_t-\tfrac12\Delta_w)f\big](t,\sqrt{z-t}\,\xi)
      =-\E[(R f)(t,\sqrt{z-t}\,\xi)] .
\]
For the first equality, differentiation of the argument gives
$-\xi_i/(2\sqrt{z-t})$ and a single standard Gaussian integration
by parts on each $i$ cancels the square root. At each finite volume
all the functions and derivatives needed are bounded. This justifies
differentiation on compact interior intervals and continuity at the
endpoints. Positivity gives
$|(\log F)'|\le C_m v_z z^3$, with no bound needed on the ratio of
the maximum to the minimum of $f$. Integrate and use
$F(0)=\E e^{-V(\sqrt z \xi)}$, $F(z)=e^{-W(z,0)}$.

The contractions are invariant under orthogonal changes of frame
on each triple. This is why the scalar integration cube need not
itself be rotation invariant. Its boundary has already been
accounted for in \eqref{eq:interpolate}. The
bounds with parent derivatives and on exterior changes follow by
the connected product argument, keeping the indicated root.
All these rules apply on the cover before the extra periodic
identifications.
\end{proof}

As a sign and normalization check, the first two coefficients are
\[
 P_1=V_1(0),\qquad
 P_2=V_2(0)+\tfrac12\big(\Delta V_1(0)-|\nabla V_1(0)|^2\big).
\]

\subsection{Separating the scalar contribution}\label{sec:cover}

A field-independent contribution to the action may diverge as
$a$ decreases. It must be the same per unit time in the two
traces in \eqref{eq:cap}. For this reason we compute all
coefficients on the cover before evaluating them on periodic
fields. We explain the small error caused by this convention.

For the original rooted sums on a periodic field, differentiate the
sum over one period with one output derivative index fixed. Translate
each term by a period to bring the chosen occurrence to the fixed lift.
This gives precisely the cover gradient. Further periodic derivatives
sum over all lifts of their additional arguments. The same identity
for a matrix $Q$ gives its action on periodic arrays by summing the
second index over lifts. The absolutely summable cover inverse of
$Q+tI$ is the periodic inverse after this operation, by multiplying
the two matrices. The integral in \eqref{eq:matrix} obeys this rule.
The stationary point and inverse coordinate solution repeat by
uniqueness in the small neighborhoods. Differentiating those identities
gives the same rule for their rooted derivatives. All statements hold
also for smooth pointwise cutoffs.

Taking a diagonal entry after periodization can identify two distinct
cover labels. For example, with $A^\Lambda,B^\Lambda$ the periodized
matrices of two jointly periodic cover kernels,
\[
 (A^\Lambda B^\Lambda)_{\bar x\bar x}-(AB)_{xx}
       =\sum_{\ell\in\Lambda\setminus\{0\}}\sum_y A_{xy}B_{y,x+\ell}.
\]
Choose the lift of $y$ in the first matrix and translate the
second matrix by the same period. The displacement now costs at
least $P_{\min}$ in the sum of the two path lengths. This gives
the general rule below. Fix a root lift, and in each connected product successively
lift identifications along a spanning tree of the factors. This is a
bijection of the summation choices before imposing the remaining
equalities because a lifted occurrence determines the translation
of its neighboring factor. If a surplus equality holds only modulo periods,
the path through the lifted factors joins two distinct translates
of a label. The sum of their diameters is at least the shortest
period $P_{\min}$ in parent units. Reserving half the exponential
in \eqref{eq:mark} therefore bounds the difference per root by
$C_m e^{-\epsilon P_{\min}/2}$. This includes a single diagonal
identification, and applies with repeated labels. In a rooted
$\log H$ use \eqref{eq:matrix} with subtraction. For the near-identity
trace series use the geometric majorant following \eqref{eq:logjac}.
Alternatively its derivatives at $x=0$ use only finitely many powers
since $K(0)=0$. These comparisons also apply when the root is a free
link subsequently assigned to a cell. In particular a closed trace
is only exponentially close to the trace per fundamental set computed
on the cover. Replacing it by an exact identity would lose control
of the scalar. The period hypothesis makes even
$z^{-1}e^{-\epsilon P_{\min}/2}=O(z^4)$.

We now assign the classical contribution to cells. Recall the
family $\mc F_s$ and its minima $u_s$ from \cref{sec:local,sec:stationary}.
On a finite torus stationarity gives
\begin{equation}\label{eq:homotopy}
 \mc F(u)=\mc F_{\rm quad}(u_0)+\int_0^1 \mc R(u_s)\dd s .
\end{equation}
Here the suppressed argument is $B$, and $\mc F_s=\mc F_{\rm quad}+s\mc R$ as above.
Differentiate the total $\mc F_s(u_s)$ in $s$. Its gradient in $y$
vanishes, proving \eqref{eq:homotopy}. Only afterwards distribute
the summands on the right by their original child roots. A separate
stationary-value assertion at each root would be unjustified.

Group child roots into their actual parent cells. In the negative
logarithm \eqref{eq:interpolate} take \eqref{eq:homotopy} as the
order-zero contribution and \eqref{eq:bulk} for the other orders.
Assign free-link and determinant roots by any fixed local covariant
rule, using the child cell for every original input root. Keep the
Gaussian scalar separately. Use the cover versions of the rooted
coefficients as just described. At order $j$ take the Taylor polynomial
of degree $10-2j$ in the parent tree coordinates at each new root.
Specifically differentiate the corresponding rooted function at
identity along the nontree links with all tree links fixed at identity,
dividing the symmetric $k$-th derivative by $k!$. In the root frame
these are precisely the independent link angles inside the box in the Taylor procedure of \cref{sec:taylorrule}. The zeroth term goes
into the scalar. Each first-order form is invariant under simultaneous
color rotations and hence zero. With the original power $z^{j-1}$,
the error per root is at most
\begin{equation}\label{eq:taylor}
 C_m\left[
 z^{j-1}\big((1+L|\log z|)^2(lz)^\eta\big)^{11-2j}
      + z^{-1}e^{-\epsilon L\log(1/z)}\right]\le C_m' z^4 .
\end{equation}
Indeed $\min_{0\le j\le4}\{j-1+(11-2j)\eta\}=4.39$. The finitely
many polynomial factors in the logarithm are harmless. $L$ is taken
large for the common reduced exponent. To express the result with
$(z')^{j-1}$ multiply the tensor by $l^{1-j}$.

Only $\mc F_{\rm quad}(u_0)$ contributes to the quadratic term in
\eqref{eq:homotopy}. Each of its summands vanishes to first order
at the identity. Its quadratic term uses the linear minimum of the
full constrained form, independently of the representative. The child assignment of \cref{cor:cells},
multiplied by $l$ and summed over the child roots of the parent cell,
is exactly the required $F_X$ at the next level. This also follows
on the cover by taking periodic repetitions at fixed scales.
The argument identifies each assigned form separately.

There are two star parities. The regular integral is the same in both
charts by coverage and the Haar changes of variables. More explicitly,
on the open region where both coordinate descriptions hold the
transition fixes $B$ and is a smooth bijection in the remaining
variables, with the corresponding fiber Jacobian from \eqref{eq:J}.
It covers the regular subset at each such $B$. Average the two
\emph{logarithmic} approximations on this common domain. By \eqref{eq:interpolate} the result also approximates the logarithm
of the integral over either full cube to the same accuracy. This restores translation
covariance, including in time. A time shift interchanges the parities
and leaves the spatial intervals unchanged. The scalar in the positive
logarithm is $d\log(2\pi z)/2$ minus the extracted constants in the
negative logarithm. It is exactly linear in the number of time layers
when computed on the cover.

\subsection{Uniform bounds on the coefficients}

The last point in the iteration is to keep the constants independent
of the number of integrations. We order the pairs $(j,k)$ of
\eqref{eq:list} lexicographically. The coefficient at each pair
will depend on lower pairs and on a linear function of the
coefficient at that same pair one scale earlier. We will estimate
the product of these linear maps over an arbitrary number of steps
in one calculation.

For any finite bound on the input coefficients, the preceding
constructions define smooth functions near the trivial field. Their
Taylor coefficients there are independent of the size of the
neighborhood. In a term of \eqref{eq:heatcoef} made from $v$ factors
$V_{j_i}$, each dot product joins two expressions. There are $v-1$
such products. If there are also $h$ Laplacians then
$s=v-1+h$, $r=\sum_i(j_i-1)$. The total number $D_w$ of contracted
derivatives and the output order $j$ obey
\begin{equation}\label{eq:order}
 D_w=2(v-1+h),\qquad
 j=1+\sum_i(j_i-1)+D_w/2=\sum_i j_i+h .
\end{equation}
In particular $D_w\le 2(j-j_i)$ for each factor. Equality of some
$j_i$ to $j$ forces a single factor and zero contractions. For a
parent degree $k$, a factor of order $j_i$ therefore needs at most
$k+2(j-j_i)$ total derivatives before the implicit changes. The
following details explain this count for the changes themselves.

A mixed Taylor coefficient of degree $r$ of $H$ or $P$ in $(x,B)$ uses the
classical energy through degree $r+2$ and $u$ through degree $r$.
A coefficient of $K$ in \eqref{eq:logjac} has the same bound because a factor
$x$ vanishes at the expansion point. For $x(w,B)$ the equation
$w=P(x,B)x$ through degree $r$ uses $P$ only through degree $r-1$
and the inverse of $P(0,1)$, where $1$ denotes the identity field.

A degree $r$ coefficient of $u_s$ uses the classical energy through
degree $r+1$ by its gradient equation. The preceding bounds follow
inductively by the product rule. Thus at positive output order the
classical input degrees needed are at most
$k+2(j-1)+2\le10$. For the original $U_{j_i}$ the bound
$k+2(j-j_i)\le10-2j_i$ suffices. At classical output order the
rooted summands in \eqref{eq:homotopy} have zero first derivative at
the origin. Consequently a substitution through degree $k$ needs
$u_s$ only through degree $k-1$.

Derivatives of the star equation use the same fixed invertible
six-link matrix at each degree. All matrix inverses at identity used
in the stationary equation depend only on the already assigned
quadratic form and the linear chart. Thus the needed derivatives
do not require a prior bound on the output tensor being constructed.

At $j\ge1$ the only
same-order input in \eqref{eq:order} occurs by evaluating
$U_j$ at $u(B)$ without a contraction. At $j=1$ the two log
Jacobians are additional sources depending on the geometry and the
classical terms. A degree-$k$ input of order $j$ enters its own
output degree only on the linear lift since the substituted field
vanishes at identity. At $j=0$, $k\ge3$, a degree-$k$ input changes
the stationary point first at degree $k-1$. It cannot affect the
degree-$k$ substitution into lower parts of $\mc R$ since their
derivatives vanish through degree one. The first term in
\eqref{eq:homotopy} uses only the fixed quadratic tensor. Hence the
same diagonal description holds. Higher input orders or degrees
in the same order do not enter.

At the trivial field the constrained Hessian gap and exponential
decay bounds use only \eqref{eq:cellnorm}, the chart and the fixed
$m$. Choose $\alpha>0$ so that its inverse, the resolvents and the
two square roots at that field admit bounds at $2\alpha$, that the
circulation exponent in \cref{prop:curl} exceeds $2\alpha$ in the
chosen metric, and that the microscopic coefficients below admit
this exponent. The change of distance scale in \cref{sec:local} then
gives a bound at $2\alpha$ for every higher tensor initially bounded
at $\alpha$. To see why the derivatives at the identity involve only
connected products, observe that each
implicit derivative attaches the new derivatives to an existing
factor with an inverse, every differentiated matrix function is a
resolvent product with insertions, traces retain a root, and
\eqref{eq:heatcoef} only adds attached factors. The integrals over
resolvent parameters have the integrable bounds in \eqref{eq:matrix},
and the other parameters range over unit intervals. At zero the log series
for $K$ is finite at each derivative order. Restricting to nontree
directions only drops entries. Thus every off-diagonal source is
bounded at $\alpha$ by a fixed function of the bounds on earlier
entries. This step does not propagate a diminished exponent obtained
from comparing two nontrivial backgrounds.

Here is the diagonal estimate explicitly. At each child root $x$
the substituted row on a parent link field is the corresponding
linear tree circulation of the minimizing lift, with the parent
tree edges zero in the parent root frame. When multiplying these
substitutions, the intermediate $\pi_Y$ changes the field by a
gradient, invisible to the next tree circulation. By \cref{prop:curl}
the product is the direct substitution. For clarity, on the cover
one can apply the matrices to finitely supported ancestor fields.
Intermediate tree projections of bounded fields are at most of
polynomial growth. Gradients of polynomially growing potentials
are killed by absolutely convergent curl rows, by cutting off the
potential and taking limits. Thus the inserted tree projections
can be removed even for slots at arbitrarily large radius.

For a span with $p=R/r>1$, a child loop of radius $D$ has a filling
by at most $C(1+D)^2$ faces inside the coordinate box. The ancestor
cell of each such face is at distance at most $D/p+C$ from the
ancestor of $x$ in maximum distance because every full interval uses
at least its nominal length in the finer units. Thus the absolute
row sum and the row sum with ancestor weight $e^{\alpha D'}$ are
bounded respectively by
\begin{equation}\label{eq:diagrow}
 H_p(D)=Cp^{-2}(1+\log p)(1+D)^2,\qquad
 H_p(D)e^{\alpha D/p}.
\end{equation}
Here the constant shift of distance is absorbed in $C$.
For $k$ legs bound $e^{\alpha\max_i D'_i}$ by the sum of the $k$
individual exponentials. Use the weighted estimate on only the
selected leg. The factor $(1+D_{\max})^{2k}$ is absorbed by
$e^{\alpha(1-1/p)D_{\max}}$ up to a uniform constant since $p\ge2$.
There are $\le Cp^3$ child roots per ancestor, as only the initial
step has unequal intervals. Multiplication by $p^{1-j}$ yields the
operator norm for the entire span,
\begin{equation}\label{eq:diag}
 C_{j,k}\,p^{4-j-2k}(1+\log p)^k .
\end{equation}
These are exactly the row, count and scaling estimates needed in
the diagonal induction. In particular no power of a one-step norm
constant is taken.

Write the recursion as $F_{i+1}=D_i F_i+G_{i+1}$ for one entry,
with $G_0=F_0$ the initial entry. For every listed pair except
$(0,2)$, $4-j-2k\le-1$. For a span of $v$ steps,
$p\ge m^v$ and $\log p\le 2v\log m$. Summing
\eqref{eq:diag} on all earlier $G$ therefore costs a fixed constant.
Induct on the finite rank $11j+k$ starting with the assigned quadratic
bound. This gives a common $M_*$ at the chosen exponent. The argument
uses absolute sums on countable sets, justified by monotone convergence
of their majorants.

\begin{proof}[Conclusion of the proof of \cref{prop:step}]
To make the order of the choices explicit, first fix the microscopic
time aspect as justified in \cref{sec:initial}. The linear estimates
then permit a single large $m$ in \eqref{eq:margin}. The assigned
quadratic bounds and the finite local star maps determine the flat
gap and the decay exponent for derivatives at the identity. Induction
on $11j+k$ bounds all coefficients at that exponent, before choosing a uniform
radius about a nontrivial background. With this bound, choose the
localization windows, a fixed curvature neighborhood, the outer
inverse chart and then the smaller integration cube. The stationary
estimate, the Gaussian probability bound, and the period and Taylor errors
now require only that the last spacing be small enough. This last
threshold may depend on $\rho$. Equations \eqref{eq:interpolate}, \eqref{eq:bulk},
\eqref{eq:homotopy} and \eqref{eq:taylor} now prove \eqref{eq:step}
uniformly at every step, given an initial action of the form \eqref{eq:list}.
The next section constructs this action from the microscopic kernel.
\end{proof}

\section{The short-time kernel and the measure on histories}\label{sec:initial}

We have so far assumed a local expansion at the first scale. To
derive it, return to one factor of \eqref{eq:ring}. Write $A$ for
the initial spatial field and $B$ for the final field transported
by the temporal links. In particular $d_G(A_e,B_e)$ is the
distance from the identity of the corresponding temporal
plaquette. If there are $M$ spatial links, $K_{a,c}(A,B)$ is the
kernel relative to product Haar probability of
\[
           e^{-caH}=\exp\{c(a\Delta/2-V_0/a)\}.
\]
A conventional small-time expansion with constants depending on
$M$ would be insufficient. We will control the logarithm of this
kernel with an error at most $C M a^4$. After summation over the
time slices this is $O(v_a a^4)$, as required by
\eqref{eq:volumes}.

\subsection{The one-link heat kernel}

For the generator $\Delta_e/2$ let $k_t(U)$ denote the transition
density from the identity at time $t$.
For small $t>0$ and $r=d_G(U,1)$ one has
\begin{equation}\label{eq:heat}
 k_t(U)\le C t^{-3/2}e^{-c_1r^2/t},\qquad
 k_t(U)\ge c_2 t^{-3/2}e^{-C r^2/t}\quad (r\le r_0).
\end{equation}
Here and below $r_0$ can be reduced. To see this put $\theta=r/2$.
The central kernel is
\[
 \frac{16\pi^2 e^{t/8}}{(2\pi t)^{3/2}}
 \sum_{\ell\in\Z}\frac{\theta+2\pi\ell}{\sin\theta}
                    e^{-2(\theta+2\pi\ell)^2/t}.
\]
Indeed multiplication of the radial heat equation by $\sin\theta$
reduces it to $\partial_t u=(u''+u)/8$ on $[0,\pi]$. The displayed
odd periodic numerator solves that equation with zero endpoints
and has the required unit point mass after dividing by $\sin\theta$,
by the local Gaussian integral and Haar volume $16\pi^2$. The quotients
extend smoothly by oddness. On $[0,\pi/2]$ separate the zero term and
pair $\ell,-\ell$ using the mean value theorem. On $[\pi/2,\pi]$
pair $\ell,-1-\ell$ at $\pi$. The remainders after division by the
sine have at most a fixed polynomial loss in $1/t$ times a Gaussian
at distance bounded away from zero, which can be absorbed by reducing
the exponent. This proves \eqref{eq:heat}.

A one-link Brownian motion satisfies
$\Prob(\sup_{s\le t}d_G(U_s,U_0)>r)\le C e^{-c_3r^2/t}$.
In the embedding as a sphere of radius two the coordinate drifts are
bounded and each coordinate martingale has bracket at most $t$.
Apply the exponential martingale inequality to the two signs and use
comparability of arc and chord, enlarging $C$ for $r=O(t)$.
For a bridge from $A_e$ to $B_e$ of time $t$, the first half has
density bounded by $C\exp(C d_G(A_e,B_e)^2/t)$ relative to motion
from $A_e$, by the remaining transition density and \eqref{eq:heat}.
Use reversal for the second half. These facts will also be used for
fields without a regularity restriction.

\subsection{Classical action and transport coefficients}

For $0<s\le c$ and small linkwise endpoint distances put
\begin{align}
 \sigma&=\tfrac12\sum_e d_G(A_e,B_e)^2,\qquad
 E_s=\min_{U(0)=A,\ U(s)=B}
       \int_0^s\big(\tfrac12|\dot U|^2+V_0(U)\big)\dd t,\nonumber\\
 P_{a,s}&=(16\pi^2)^M(2\pi a s)^{-3M/2}
       \exp\left(-E_s/a+\sum_{j=0}^3a^j b_{j,s}\right). \label{eq:wkb}
\end{align}
We give uniform bounds for the coefficients, including the volume
dependence needed to justify the approximation.

Give every face in $V_0$ its own complex multiplier bounded by $D_0$,
to be fixed large independently of volume. In the angle convention
of \cref{sec:histories}, write
$e(Y_e)=A_e^{-1}B_e$ with $|Y_e|<2\pi$ and
$U_e(sv)=A_e e(X_e(v))$, $0\le v\le1$.
In a small fixed normal coordinate ball the Euler equation is
\[
 X''=-\Gamma(X)[X',X']+s^2\,\operatorname{grad} V_0(X).
\]
The metric and Christoffel symbols are analytic there,
$\Gamma(0)=0$, and the gradient here is written in the same coordinates.
The functions extend to fixed complex neighborhoods, since the group
is compact and each face uses only four links with bounded incidence.
On a linkwise $C^1$ ball of radius $r$ the first nonlinearity has
Lipschitz bound $Cr^2$ and the second has size and Lipschitz bound
$Cs^2D_0$. The inverse of the second derivative with zero endpoints
has bounded norm from $C^0$ to $C^1$, by its interval Green kernel.
Apply it to the equation for $X-vY$. Choose $r$ small, the endpoint
radius smaller and then $c$ small. Contraction gives an analytic
solution (uniform limit of analytic iterates on smaller neighborhoods).
The geodesic term vanishes on the straight normal coordinate ray, so
\[
 \|X-vY\|_{C^1,\infty}\le C D_0 s^2,\qquad
 |X_e(v)-vY_e|\le C D_0s^2 v(1-v).
\]
The second bound uses the two vanishing endpoint values. For the
physical multipliers this branch gives the minimum. Existence follows
from weak compactness of a bounded sequence in $H^1$ and uniform
convergence along a subsequence in one dimension. Replacing a single
link by its shortest arc costs at most $16s$ in potential since it
touches two faces. Thus $\int_0^1|U'_e|^2\dd v\le |Y_e|^2+32s^2$.
This first
puts the entire path in a normal coordinate ball on each link,
by Cauchy--Schwarz. The weak Euler equation there makes the
coordinate momentum $g(X)X'$ absolutely continuous, because the
metric derivative times $|X'|^2$ and the force are integrable.
Inverting the metric gives a continuous velocity, and the ordinary
Euler equation gives smoothness. It bounds the linkwise covariant
acceleration by $Cs^2$,
so the speed is uniformly small and the minimizing path lies in
the contraction chart.

The classical first variation, at fixed initial point and variable
endpoint and time, gives
\[
 \partial_s E_s+\tfrac12|\nabla_B E_s|^2=V_0(B),\qquad
 \sup_e|\nabla_{B_e}(E_s-\sigma/s)|\le C D_0 s .
\]
For the latter use the endpoint velocity and the $C^1$ bound.
Equivalently the energy decomposes into free link actions and
corrections of order $O_{D_0}(s)$ per link or face by inserting the
path. Keep each link kinetic integral and each face potential integral
at its initial site. This specific rooting matters at degree two.

Put $\T=\partial_s+\nabla_B E_s\cdot\nabla_B$. Define $b_j$ by the transport equations below, integrated along
the classical path to $B$ with zero initial values.
\begin{align}
 \T b_{0,s}&=-\tfrac12(\Delta E_s-3M/s),\nonumber\\
 \T b_{j,s}&=\tfrac12\left(\Delta b_{j-1,s}
       +\sum_{i+k=j-1}\nabla b_{i,s}\cdot\nabla b_{k,s}\right),
                      &&1\le j\le3 . \label{eq:transport}
\end{align}
Subpaths are the unique small solutions with their own endpoints,
so this is the characteristic integration for $\T$. For complex
multipliers use analytic continuation of the small solutions.
For the first equation, $\Delta\sigma-3M=O(\sum |Y_e|^2)$, by the
normal-coordinate expansion. At the intermediate time $sv$ the
endpoint angles are $O(v)$, cancelling the singularity of $1/(sv)$
in the integral. The other part of $\Delta E_{sv}$ is $O_{D_0}(Msv)$
by the analytic estimates and a one-coordinate Cauchy bound.
These arguments bound $b_{0,s}$ by $C_{D_0}M$ and show it tends to
zero as $(s,\|Y\|_\infty)\to(0,0)$ at fixed $M$. Iterating the integral
and Cauchy estimates gives a bound $C_{D_0}(1+M)^b s^j$ for $b_{j,s}$
through any prescribed fixed derivative order on smaller charts.
Only finitely many shrinkages occur. In an integration the new endpoint
satisfies $|X_e(v)|\le v |Y_e|+C D_0s^2v(1-v)$, so the charts can
be chosen with room for those shrinkages. The bilinear dot products
in the analytic continuation have no conjugation.

The polynomial bound in $M$ just obtained can be improved.
The point is that the logarithm of the approximate kernel is
additive when the interactions separate into independent sets
of links.
Expand in the face multipliers at zero. When only a given set of faces
is enabled, the path equations split into independent link components
connected through these faces. The classical energy and all the
solutions of \eqref{eq:transport} split additively because the
gradient dot product sums over one common link. Hence a monomial of positive degree
has connected face support, with adjacency through a shared link.
For a specified classical kinetic or potential root, the component
must touch that root. To compute a degree-$d$ coefficient one can
disable all other faces and discard the decoupled free links.
At most $4d+O(1)$ links remain. Cauchy's formula in each multiplier
therefore bounds it by
$C_{D_0}(1+d)^b D_0^{-d}$, times $s^j$ at order $b_j$.
For the classical part separate $\sigma/s$ first.
The number of connected multisets of total degree $d$ touching a
specified link is at most $C_0^d$. A depth-first walk of at most
$2(d-1)$ steps in the bounded-degree adjacency graph records the
support from a face at the link. A composition of $d$ records the
multiplicities in order of first visit. Any fixed number of endpoint derivatives and
summing their locations add only polynomial factors. Choose $D_0$
larger than $C_0$ by a fixed factor before choosing $c$.
The free terms are one-link terms. For $b_j$ spread each positive-degree
monomial equally over its support sites. We obtain exponential absolute
summability in diameter with any fixed finite derivative order, and
in particular the uniform per-link bounds $O(s^j)$ for derivatives
of $b_j$. Independent multipliers preserve spatial gauge symmetry on
the two simultaneously transformed endpoints, and temporal transport
gives the spacetime symmetry. This proves gauge invariance term by term.

On a torus a connected cluster too small to reach a translate has
exactly the cover coefficient, by the same local equations with
other multipliers zero. Fixing a root, an inconsistent lift requires
at least a constant times the shortest spatial period in sites.
Thus the discrepancy at fixed $s=c$ is exponentially small in that
period per root, also on rectangular grids. This is the required
cover prescription for the initial list.

\subsection{A relative estimate for the kernel}

\Needspace{3.5\baselineskip}
\begin{lemma}\label[lemma]{lem:kernel}
For $c$ fixed sufficiently small, $a$ sufficiently small and each
endpoint distance within a fixed sufficiently small radius,
\[
 |\log(K_{a,c}(A,B)/P_{a,c}(A,B))|\le C M a^4
\]
with $C$ independent of the spatial counts.
\end{lemma}
\begin{proof}
Set $\mc D=\partial_s-(a/2)\Delta+V_0/a$.
The Hamilton--Jacobi identity cancels the $a^{-1}$ term of
$\mc D P_{a,s}/P_{a,s}$. At orders zero through three exactly
\eqref{eq:transport} remains. The first omitted terms are
$-a^4(\Delta b_3+\sum_{i+k=3}\nabla b_i\cdot\nabla b_k)/2$.
The per-link derivative bounds, also for the remaining higher orders,
give
\begin{equation}\label{eq:residual}
 |\mc D P_{a,s}/P_{a,s}|\le C M a^4s^3 .
\end{equation}

First consider the kernel of the process killed when it leaves the
product of balls $r_e=d_G(A_e,B_e)<R_0$ inside the endpoint chart. Write $P=P_{a,s}$ in this proof.
For a smooth multiplier $f$ one has
\[
 P^{-1}\mc D(P f)=fP^{-1}\mc D P+\partial_s f-\mc L_s f,\qquad
 \mc L_s=(a/2)\Delta+b_s\cdot\nabla,\quad
 (b_s)_e=-\nabla_e(r_e^2/2)/s+O(s+a).
\]
This follows from $b_s=a\nabla\log P$ and the uniform derivative
bounds above. A direct product subsolution suffices, even though
$b_s$ depends on all links. Choose $\lambda=1/(4c)$, and let
$f_e=1-\exp[-\lambda(R_0^2-r_e^2)/a]$. If $g=r_e^2$, then
\[
 \mc L_s f_e=-e^{-\lambda(R_0^2-g)/a}
 \left(\tfrac\lambda2\Delta g+
       \tfrac{\lambda^2}{2a}|\nabla g|^2+
       \tfrac\lambda a (b_s)_e\cdot\nabla g\right).
\]
Here $|\nabla g|^2=4r_e^2$, $\Delta g$ is bounded, and the last
dot product before the factor $\lambda/a$ is
$-2r_e^2/s+O((s+a)r_e)$. On $R_0/2\le r_e<R_0$ the bracket
is nonpositive by first taking $c$ small and then $a$ small.
On the inner half, drop the negative drift contribution and use
$f_e\ge1/2$. Thus $\mc L_s f_e\ge-\delta_a f_e$ with
$\delta_a\le C a^{-1}e^{-c_4/a}$. The product $f=\prod f_e$ vanishes
on the boundary and satisfies $\mc L_s f\ge-M\delta_a f$ because
the second-order part is diagonal between links.

Fix $0<\varepsilon<c/2$. Sub- and supersolutions of $\mc D$ on
this time interval and product domain are respectively
\[
 P_{a,s} f\,\exp[-C M a^4(s^4-\varepsilon^4)-M\delta_a(s-\varepsilon)],
 \qquad
 P_{a,s}\,\exp[C M a^4(s^4-\varepsilon^4)]
 \quad(\varepsilon\le s\le c).
\]
Indeed the derivatives of their scalar factors dominate both
\eqref{eq:residual} and the product error. Write their values at
$(c,B)$ as $U_-,U_+$. Here $P_{a,s}$ always has first endpoint $A$.

We give the comparison explicitly to avoid any boundary regularity
assumption on products of balls. Start independent Brownian links
$X_t$ at $B$ with generator $a\Delta/2$, set $s_0=c-\varepsilon$
and stop at the first exit time $\tau$ or $s_0$, whichever comes first.
For either comparison function $U$, It\^o's formula applied to
\[
 \exp\left(-a^{-1}\int_0^t V_0(X_u)\dd u\right) U(c-t,X_t)
\]
gives drift equal to the same exponential times $-\mc D U$.
All derivatives are bounded at fixed $a,M,\varepsilon$ up to the stop.
The lower comparison vanishes at exit and initially at $s=\varepsilon$
is bounded by $P_{a,\varepsilon}$. The upper one is nonnegative at
exit and initially equal to that kernel. Hence
\begin{equation}\label{eq:killed}
 U_-\le J_\varepsilon:=
 \E_B\left[\one_{\{\tau>s_0\}}
  e^{-a^{-1}\int_0^{s_0} V_0(X_u)\dd u}
        P_{a,\varepsilon}(A,X_{s_0})\right]\le U_+ .
\end{equation}

For time $s_0\in[c/2,c]$ Feynman--Kac gives the full kernel as
the product of free transition densities times the expectation of
the exponential potential weight over independent link bridges of
Brownian time $as_0$. Take both $B$ and a second endpoint $C$ in
the smaller product of balls of radius $\rho_0\le R_0/4$ about $A$.
Under the tilted bridge from $B$ to $C$, condition on all paths
except link $e$. The conditional log weight has oscillation at most
$16c/a$ by the two incident faces. Since an exit requires movement
of at least $3R_0/4$ from either endpoint in one of the two half
bridges, the conditional probability of exit of this link is at most
\[
 C_1\exp\{16c/a+C_2(2\rho_0)^2/(ac)-c_6R_0^2/(ac)\}
 \le \xi_a:=C_1 e^{-c_7/(ac)}
\]
by \eqref{eq:heat} and the motion maximum. Choose $\rho_0$ small
compared with $R_0$, then $c$ sufficiently small. Successively
requiring survival of each link now gives conditional survival
of the entire product at least $(1-\xi_a)^M$. Conditioning on the
previous survival events is allowed because they concern other
paths.

At fixed $a,M$, $P_{a,\varepsilon}(A,\cdot)$ restricted to the
original balls, or to the smaller balls, converges weakly to unit
mass at $A$. Indeed $E_\varepsilon=\sigma/\varepsilon+O(M\varepsilon)$,
the transports vanish near the shrinking diagonal as proved above,
and the leading Gaussian uses the normalized Haar volume. The full
kernel is jointly continuous for times bounded away from zero.
For example, expand the bounded potential in the bridge integral.
After multiplying by the free kernel, the term of order $j$ is
bounded by the free kernel times $(s_0\|V_0\|_\infty/a)^j/j!$.
For each term use transition densities at ordered times, rescale
the time simplex to unit size and integrate the intermediate
positions first. The semigroup identity gives the same integrable
majorant on the time simplex, so continuity follows by dominated
convergence.

Bound $J_\varepsilon$ above by the full convolution on the original
balls and below by the full convolution on the smaller balls times
$(1-\xi_a)^M$. With kernel symmetry this gives
\[
 (1-\xi_a)^M K_{a,c}(A,B)
 \le \liminf_{\varepsilon\downarrow0}J_\varepsilon
 \le \limsup_{\varepsilon\downarrow0}J_\varepsilon
 \le K_{a,c}(A,B).
\]
Combine with \eqref{eq:killed}. For $B$ in the smaller balls
$-\log f(B)\le CM e^{-c_5/a}$. The log cost of survival is at most
$2M\xi_a$ for small $a$. Both costs and $M c\delta_a$ are
$O(Ma^4)$. Together with the residual this proves the lemma,
including volumes at which the probability of some exit is large.
\end{proof}

\subsection{The action at the microscopic scale}\label{sec:base}

Apply the rooted Taylor procedure of \cref{sec:taylorrule} at scale
$a$ to $E_c$ and the four terms $-b_{j,c}$ at orders $j+1$.
For the microscopic cluster functions one can discard first the
clusters reaching outside the box by the connected bounds. The
remaining functions are evaluated on the kept links in the tree
frame. Each discarded tail and each Taylor remainder satisfies
\eqref{eq:taylor} with ratio one. This reasoning needs endpoint
closeness only for the edges occurring in the cluster. It applies
to the gauge-transported endpoints on all regular microscopic
spacetime fields. The constants, including the prefactor in
\eqref{eq:wkb}, are extracted on the cover.

At the trivial field the classical stationary path is constant.
Every kinetic and potential integrand vanishes through first order.
The differential of its minimizing path solves the linear Euler
equation with the differentiated boundary data by the contraction
equation, and is the quadratic minimizer by strict positivity on
zero-endpoint variations. In this calculation temporal transport
sets the final angle relative to the initial one by subtracting
the temporal gradient, equivalently one works with $X'-db$ after
linear gauge redistribution. Since
$4q(e(A))=|A|^2/2+O(|A|^4)$, the rooted second-order term is exactly
\eqref{eq:slab} for $K=1$, assigned to its link and face starting
site. This gives the required starting $F_X$, including the factor
$1/2$. The connected estimates give the other initial coefficient
bounds with a fixed exponent. Hence the initial action has the
form required in \cref{prop:step}. For the density $p_a$ of
\eqref{eq:ring} relative to $\Pi_a$ we have proved on regular
fields that
\begin{equation}\label{eq:initial}
 \log p_a=A_a T-S_a+O(v_a a^4),
\end{equation}
where $T$ is physical time for $H$. The scalar $A_a$ is fixed per unit time for fixed spatial data.
On uniform grids, $A_a$ divided by the spatial area is independent
of all three periods. In \eqref{eq:initial} and below all
period-independent scalars refer to the chosen cover prescription.

\subsection{The two density estimates}\label{sec:ranges}

Let $a=z_0<z_1<\cdots<z_j=b$ be the listed spacings.
Abbreviate $v_i=v_{z_i}$ and $\A_i^\rho=\A_{z_i}^\rho$ when the
subscript is a level index. At a fixed $\rho$ we may take the
last spacing small enough for \cref{prop:step} at all levels.
Let $p_i^\rho$ be the Haar density at level $i$ of the pushforward
of the unnormalized microscopic measure restricted to $\A_i^\rho$.
Use the version defined by the chart integrals, zero off the terminal
regular domain. Equations \eqref{eq:initial} and \eqref{eq:step} imply,
on the $\rho$-regular domain,
\begin{equation}\label{eq:density}
 \log p_i^\rho(B)=A_{z_i} T-S_{z_i}(B)+\epsilon_i^\rho(B),\qquad
 |\epsilon_i^\rho|\le C_{m,\rho}\sum_{k=0}^i v_k z_k^4
               \le C_{m,\rho}' v_i z_i^4 .
\end{equation}
In fact multiplying the integrand by a factor between $e^{-\epsilon}$
and $e^\epsilon$ gives the same bounds on the ratio of positive
integrals. Sum the new errors using
$v_k z_k^4/(v_i z_i^4)\le C z_k/z_i$. The scalar is that of
\eqref{eq:initial} plus the sum of the extracted step scalars,
divided by $T$ as appropriate. It is independent of $\rho$ and of
the time period. On uniform grids $A_{z_i} T$ divided by physical
volume is independent of all periods, for fixed $a,c$ and sequence of ratios.
So far the restriction has never been divided out.

We verify the bounds on the action. We will use the stronger
lower bound below when we estimate the probability of large
plaquettes.
Let $W(U)=\sum_p q(U_p)$ at one spacetime level $z$, and let
$\delta\le z^\eta$ bound the plaquette distances. Put
$D_2=\sum_p d_G(U_p,1)^2\asymp W(U)$. For a face at $x$, three
of its four links are on the coordinate-ordered tree. The remaining
angle in the $x$ frame has norm $d_G(U_p,1)$, since it is within
the uncut ball. Thus \eqref{eq:celltrace} applied to the bounded
cover array $\chi_x$ gives
\[
 d_G(U_p,1)^2\le C\sum_{d(x,y)\le C'} F_y(\pi_y\chi_x,\pi_y\chi_x).
\]
This is a local inequality on the cover, so $\chi_x$ itself is not
required to be periodic.

For $D=D(y,e)$ let $m_{x,D}$ be the maximum plaquette distance
in the box of radius $C''(1+D)$ about $x$ with $C''$ sufficiently
large. Let $O$ rotate the $y$ frame back to the $x$ frame along the
$x$ tree. Then
\begin{equation}\label{eq:frames}
 |(\pi_y\chi_x)_e-O\chi_{y,e}|\le C(1+D)^6 m_{x,D}^2 .
\end{equation}
Indeed the $O(1+D)$ links in the $y$ loop in the $x$ frame have
distances at most $C(1+D)^2 m_{x,D}$ by filling. If their sum is
small, no cutoff acts and the product log differs from the signed sum
of logs by at most a constant times the square of that sum of norms.
This follows by expanding the product of exponentials to first order
with error bounded by $e^s-1-s$ for sum of norms $s$, then expanding
the log. If the upper bound $C(1+D)^3m_{x,D}$ is larger than a fixed
small constant, use the linear bound on $\pi_y\chi_x$ and the bounded
cutoff for $\chi_y$, increasing the constant of its square.

Positivity and rotation invariance bound each form on $\pi_y\chi_x$
by twice the form on $\chi_y$ plus twice the form on the error.
Summed over $x$ and the bounded neighbors, the latter costs at most
$C\delta^2 D_2$. Indeed the estimate at maximal radius $D$ uses
$m_{x,D}^4\le\delta^2\sum_{p\text{ in box}}d_G(U_p,1)^2$.
A face is counted at most $C(1+D)^3$ times over roots with multiplicity
on the periodic extension. All polynomial factors are summable by
\eqref{eq:cellnorm}. Absorbing the error gives
$\sum_y F_y(\chi_y,\chi_y)\ge c_1D_2$.
Similarly \eqref{eq:path} and \eqref{eq:list} bound the absolute
sum at degree $k\ge3$ of the classical action before division by $z$
by $C_m\delta^{k-2} D_2$. Absorb this also for small $z$. The
remaining orders are bounded by $C_m v_z$ by the cutoff. If all link
distances are at most $\sqrt z$, then every tree log is bounded by
$C(1+D)\sqrt z$ directly by path length. We obtain
\begin{equation}\label{eq:coercive}
 S_z\ge c_2 W/z-C_m v_z\quad\text{on regular fields},\qquad
 |S_z|\le C_m v_z\quad\text{on the link ball of radius }\sqrt z .
\end{equation}

The absolute bound $|S_z|\le C_m v_z/z$ follows at once from
the cutoff and \eqref{eq:list}. To obtain \eqref{eq:quadratic-density}
use \eqref{eq:path} on the regular domain. A term of degree $k$
and order $j$ in \eqref{eq:list} is at most $C_m z^{j-1+k\eta}$
per root after summing its slots, since exponential decay absorbs
the polynomial in the path lengths. Apart from $(0,2)$ the smallest
exponent is $3\eta-1=47/100$. This proves part (ii) of
\cref{prop:histories}.

For part (iii), start with $\Pi_b$ and use independent internal
Haar gauges and the probability kernel on the \emph{full} cube
\begin{equation}\label{eq:reference}
 \frac{e^{-S_z(\Phi_B(y))}J_B(y)}{I_{\mc C}(B)}\,\dd y
\end{equation}
at each regular parent $B$. This is \eqref{eq:cube-law} by
\eqref{eq:energy}. Fix one choice of black sites in each step.
These are Borel kernels by the local construction and parameter
integration. On a nonregular parent take any fixed probability law
for the next field. This extension has no effect on the restricted
measure. Since each regular child in the chart determines its parent and the forest coordinates, all chart variables
are recovered from a regular history. In the chart coordinates
write $\varepsilon_0=\log p_a-A_aT+S_a$ on the regular set and
$\varepsilon_z(B)=\log I_{\mc C}(B)-a_{z,z'}+S_{z'}(B)$
for each step (the first symbol denotes the microscopic error).
The log of the microscopic weight divided by the reference weight,
on a history with all tests passed, is exactly
\begin{align*}
 &A_a T-S_a(U^a)+\varepsilon_0
      +\sum_{z<b}\{S_z(U^z)+\log I_{\mc C}(U^{z'})\}\\
 &\hspace{15mm}=A_a T+\sum_{z<b}a_{z,z'}-S_b(U^b)
              +\varepsilon_0+\sum_{z<b}\varepsilon_z(U^{z'}).
\end{align*}
Here superscripts $z,z'$ indicate fields at those spacings and
$U^a$ is the microscopic field. For the normalized microscopic
law the Radon--Nikodym derivative has the additional factor $1/Z(T)$. All chart Jacobians cancel and the
sum of errors is $O(v_b b^4)$. The scalar is the same one as in
\eqref{eq:density}. The formula still holds, with the same scalar, after further
restriction of both measures to $\A_b^\rho$.
There is no factor for a second conditioning on regular children.
In particular we have proved \eqref{eq:ratio-main}. The error
in this identity is controlled on each regular history, before
any of its links are integrated out. This proves part (iii) of
\cref{prop:histories}.

\section{The probability of a large plaquette}\label{sec:tails}

We still have to show that the regular histories carry most of
the mass of \eqref{eq:ring}. Why isn't the lower bound on the
action in \eqref{eq:coercive} enough? A single failed test at
spacing $z$ costs only a constant times $z^{2\eta-1}$ in the
exponent. Even an error of order one per site in a partition
function estimate could overwhelm this cost. There is a further
problem. Our formula for the density at $z$ was obtained by
restricting to fields which passed the tests at finer scales.

We use reflection positivity to replace a single failure by
many simultaneous failures. An induction then separates a
bounded number of recent steps, where the energy estimate
suffices, from more distant steps, where the induction hypothesis
gives a stronger exponential bound. We first carry this out on
lattices which admit equal blocks. The resulting control of the
pressure will let us change the periods when the blocks have
unequal lengths.

\subsection{Many large plaquettes}

Use $\Prob,\E$ for probability and expectation under $\mu$ in
\eqref{eq:ring}, and put $U^i=U^{z_i}$ for the field at level $i$.
Recall that $W$ sums $q$ over spacetime faces.
By \eqref{eq:density} and \eqref{eq:coercive}, for a fixed small $\theta>0$,
\begin{equation}\label{eq:moment}
 \E\left[\one_{\A_i^\rho}
       \exp\left(\theta W(U^i)/z_i\right)\right]
 \le \exp(C v_i\log(2/z_i)).
\end{equation}
Indeed one may first divide by the mass of $\A_i^\rho$ since its
probability is at most one. The common scalar then cancels. Bound
the numerator by the lower action bound and the denominator by
integrating all links on balls of radius $c_3\sqrt {z_i}$.
Such fields are regular for small $z_i$ since $1/2>\eta$, and each Haar ball has probability at least $c_4 z_i^{3/2}$. The resulting
cost is as stated. The constants can depend on the fixed $\rho$.

At $i=0$ we need \eqref{eq:moment} \emph{without} the indicator. This
requires control outside the kernel chart. Dropping the potential gives
an upper bound on the step kernel by
$(C a^{-3/2})^M\exp[-c_5\sum_e d_G(A_e,B_e)^2/a]$ from \eqref{eq:heat}.
For a second bound run independent link motions on the first half
$0\le s\le c/2$ with Brownian time $as$. Bound the remaining transition
by its free supremum. Write $W_s(A)$ for the spatial plaquette sum at
$A$ (the subscript means spatial) and $D_e$ for each maximal motion
from its initial point on the first half. Chordal distance, telescoping
products and bounded incidence give
$W_s(A)\le 2 W_s(U(t))+C\sum_e D_e^2$ throughout this half.
Retain a small fixed fraction of the potential there. The resulting
motion expectation is bounded by
\[
 \exp[-c_6 W_s(A)/a]\,\E_{\rm free}
            \exp[(C c_6/a)\sum_e D_e^2]\le
 C^M\exp[-c_6 W_s(A)/a],
\]
choosing $c_6>0$ sufficiently small by the Gaussian maximum bound and
independence. Taking the geometric mean of the two upper bounds
over all steps controls the entire spacetime $W$ with a positive
coefficient over $a$. The resulting prefactor has log at most
$C v_0\log(2/a)$. For a lower bound on $Z$ restrict all spacetime
links to radius $c_7\sqrt a$. Then every step has endpoint distances
$O(\sqrt a)$, and straight linkwise interpolation gives $E_c\le C M a$
since all intermediate spatial links remain $O(\sqrt a)$.
By \cref{lem:kernel} and the coefficient estimates the step density is
at least $(c_8 a^{-3/2})^M e^{-C M}$. The Haar volumes cost at most
$C v_0\log(2/a)$ in the negative logarithm. This proves the
unrestricted microscopic estimate after reducing $\theta$.

\Needspace{3.5\baselineskip}
\begin{lemma}[A bounded number of steps]\label[lemma]{lem:many}
Fix an integer $K_0\ge1$. At level $i$ suppose an event $D_i$ forces
at least $J_i=v_i/8^3$ distinct faces to fail the threshold
$\rho z_i^\eta$. Put $h_0=\max(0,i-K_0)$. Then
\[
 \Prob(D_i\cap\A_{h_0}^\rho)\le e^{-c_9J_i z_i^{-\kappa}}.
\]
When $h_0=0$ the same estimate holds with no restriction.
\end{lemma}
\begin{proof}
Deterministically $W(\mc B U)\le C_m W(U)$ at every step. When all
faces in the averaging neighborhood are close to the identity,
compare with straight transports by filling as in \eqref{eq:path},
square the bound and sum with bounded overlap. If some face is
outside this fixed neighborhood of the identity, its $q$ is bounded
away from zero and the output $q$ is at most two. This includes
the case where the mean quaternion vanishes. On $D_i$,
$W(U^i)\ge c_\rho J_i z_i^{2\eta}$. Iterating at most $K_0$ times
gives $\theta W(U^{h_0})/z_{h_0}\ge c_{m,K_0,\rho} J_i z_i^{-\kappa}$.
In \eqref{eq:moment} the cost per tile is at most
$C_{m,K_0}\log(2/z_i)$, since all ratios for this bounded number
of steps are bounded. Absorb it into half the gain for sufficiently
small final spacing. At zero use the unrestricted bound.
\end{proof}

\subsection{Reflection and the transfer operator}

We give the reflection argument for the exact sampled measure.
We will use a chessboard estimate in the sense of \cite{FILS}.
The positivity of the transfer operator, familiar for the Wilson
action \cite{Luscher}, is needed here also with different kernels
on spatial and temporal faces.

At fixed microscopic spacing and volume subdivide each sampling
interval into $s$ equal substeps of physical size $\Delta t=ca/s$.
Use the symmetric product of free heat transfer and magnetic
multiplication with half weights on the boundary slices, and integrate
independent temporal Haar links at all substeps. On the resulting
three-dimensional lattice each temporal face has weight
$k_{\Delta t}(U_p)$ and each spatial face weight
$\exp[-4\Delta t\,q(U_p)/a^2]$. Temporal links between observations are
multiplied to give a single link. By a change of temporal frame at
internal slices, the auxiliary temporal integrations reduce to one
Haar integration per observed interval. For fixed endpoints the
remaining step kernel divided by the free transition density is the
free bridge expectation of the magnetic Riemann-sum weight. It
converges to the Feynman--Kac ratio by path continuity and bounded
convergence. The projected densities are dominated by the product
of the fixed free step densities, so converge in $L^1$. Thus all
bounded Borel functions of the sampled links pass to the limit,
including tests on configurations where the mean quaternion vanishes.

Across a coordinate direction put all tangential links of one plane
in its state space with product Haar measure. Give each boundary
plane half its within-plane weight. Integrating the normal links of
an unmarked step implements a plane gauge projection between two
plane configurations. To see this, fix the crossing links.
The crossing factors then give central convolutions of the first configuration with the gauge
transform of the second by the crossing links. Their product
convolution commutes with simultaneous plane gauge transformations.
It is positive as an operator. A heat convolution is the square of its half-time convolution.
For a spatial weight use
$e^{-4\Delta t/a^2}\exp((2\Delta t/a^2)\tr U)$, whose series has
nonnegative coefficients multiplying characters of tensor powers.
A character kernel $\tr(\rho(U)\rho(V)^*)$ is positive by the
matrix inner product. The commuting projection preserves positivity,
as does multiplication on the two sides by the same half weight.
Denote this ordinary transfer by $T_0$. Its kernel is bounded at
fixed split and counts. The unmarked integral in this direction is
$\Tr T_0^M$ for $M$ planes. Write $Z_a(L_1,L_2;L_3)$ for the
partition function at spacing $a$ on a spatial rectangle of sides
$L_1,L_2$ with time circumference $L_3$. It follows that
\begin{equation}\label{eq:pressure}
 P(L_1,L_2,L_3)=\frac{\log Z_a(L_1,L_2;L_3)}{L_1L_2L_3}
 \quad\text{is nonincreasing separately in each length}.
\end{equation}
For a spatial direction, $M^{-1}\log(\Tr T_0^M)$ decreases with
$M$ by monotonicity of the $\ell^p$ norm of the eigenvalues.
Here we hold the transverse lattice and the time mesh fixed
before taking the limit. Space lengths are integer
multiples of $a$. For time the same argument uses the physical
semigroup, or monotonicity of the power sum at positive real times.
We use only lengths with at least two transfer steps.

A bounded nonnegative mark on a closed rectangular tile is a
function of the links entirely in that tile, including links lying
in its boundary. The kernel of a marked interval with a whole
transverse array of such marks is obtained by integrating its
interior with the same half boundary convention. Reflection in that
axis takes the kernel to its adjoint because crossing links reverse,
face weights are invariant under reversal, and the boundary data
interchange. In the time direction multiplication of the substep
links commutes with reversing order and taking inverses.
Products of adjacent kernels therefore allow arbitrary simultaneous
marks on their shared plane.

We use H\"older's inequality for the trace,
$|\Tr(A_1\cdots A_k)|\le\prod_j\|A_j\|_{p_j}$ for
$\sum_j 1/p_j=1$, where $\|A\|_p=(\Tr |A|^p)^{1/p}$.
The bounded kernels on the plane configuration space are
Hilbert--Schmidt, so these norms are finite for $p\ge2$.
Only an unmarked gap can require a smaller exponent. Its operator
is then a power of $T_0$ with at least two factors and is trace class.

For an equal rectangular tiling with even tile counts $p_i$,
apply this inequality in direction one with exponents $p_1$.
The $p_1$-th power of each norm is the integral of that strip
repeated by alternating reflection, since
$\|A\|_{p_1}^{p_1}=\Tr(AA^*)^{p_1/2}$. Apply the same procedure
to directions two and three. Dividing by $Z$ gives the chessboard
inequality
\begin{equation}\label{eq:chess}
 \E\prod_u f_u\le\prod_u\left(\E\prod_v f_u^{(v)}\right)^{1/J},
 \qquad J=\prod_i p_i ,
\end{equation}
where $f_u^{(v)}$ are copies obtained from $u$ by successive
reflections. Unmarked tiles use the constant one. All formulas persist
under the $L^1$ limit.

At level $i$ a tile consists of eight actual intervals in each axis.
Its test fails if some plaquette entirely in the closed inner box
of margin two fails $\rho z_i^\eta$. The eight choices of offsets
$0,4$ per axis jointly cover every plaquette when counts permit,
since the intervals $[8a+2,8a+6]$ and $[8a+6,8a+10]$ partition
an axis with common endpoints. Elsewhere one can simply center a
single tile on the face. Distinct tiles in one tiling have disjoint
inner plaquettes.

The test is a closed-tile observable on the microscopic lattice.
In a uniform composition, the collar in either spatial direction
is at most the product of the ratios minus one fine step, by the
geometric sum of the offset ranges. With an unequal initial step,
the higher offsets stop at least one first interval short of the
next retained knot. The remaining offset of at most $n-1$ fits
inside that interval. Coordinate-ordered connectors stay inside the
same bounding rectangle, and there is no time collar. Reflection
through a tile face reverses the sequence of first lengths on that axis.
At each averaging operation reflect the corresponding offsets and
use their symmetric laws. Coordinate order is preserved under axis
sign changes. Reversing the middle direction inverts the path with
the connectors at its two ends interchanged. Inversion of unit quaternions is quaternion conjugation, which
is linear on $\R^4$ and commutes with normalization. When the mean
vanishes the straight path also reverses. Thus reflecting one tile
gives precisely the failed-tile event for the reflected hierarchy. The same description
works for uniform grids, including reflection through a shifted
tiling boundary at a retained plane.

\subsection{Equal intervals}\label{sec:uniformtail}

Take uniform ratios $m$, all terminal counts divisible by 32.
At level $i$ let $J_i=v_i/8^3$, and let $p_i$ be the largest
$J_i$-th root of the probability that every tile fails, over the
eight tilings. By \eqref{eq:chess} any $k$ specified tile failures
on one tiling have probability at most $p_i^k$. Choose $K_0$
so large that $m^{K_0\kappa}>16$ and $m^{K_0}\ge 8$.
Take a maximizing tiling and write $D_i$ for its full failure.
By \cref{lem:many} it suffices when $i>K_0$ to control the part
where some earlier face at $k\le i-K_0$ fails.

Take such a face, and a level-$k$ tile having it in the inner box.
Group the maximizing tiles in blocks of two along each axis, choosing
one of the two grouping offsets in each axis so the earlier tile
lies in one block. This is possible since the earlier tile has width
less than one level-$i$ tile and the two sets of candidate cuts are
one such width apart. There are $J_i/8$ blocks, with even counts
in each direction. In all except the exceptional block keep the
product of the eight failures. In the exceptional block keep just
the earlier tile failure. Reflecting an ordinary block gives $D_i$.
Reflecting the exception gives $J_i/8$ distinct earlier tile failures
on a single earlier tiling because block boundaries are multiples
of four in earlier units and reflections preserve the chosen offset modulo
eight. Apply \eqref{eq:chess} on blocks and then on the earlier tiles.
This gives
\begin{equation}\label{eq:except}
 \Prob(D_i\cap\{\text{specified earlier face fails}\})
 \le \Prob(D_i)^{1-8/J_i}p_k=p_i^{J_i-8}p_k .
\end{equation}
Combining with \cref{lem:many} by the union bound yields
\begin{equation}\label{eq:recur}
 p_i^{J_i}\le e^{-c_9J_i z_i^{-\kappa}}
      +C p_i^{J_i-8}\sum_{k\le i-K_0} z_k^{-3}p_k
\end{equation}
with only the first term needed for $i\le K_0$.

The argument is uniform over all the allowed counts. If
$p_i>e^{-\omega z_i^{-\kappa}}$ for the first time, $0<\omega<c_9$,
divide \eqref{eq:recur} by $p_i^{J_i}$. The resulting upper bound for
one is
\[
 e^{-(c_9-\omega)J_i z_i^{-\kappa}}+
 C\sum_{k\le i-K_0} z_k^{-3} e^{-\omega z_k^{-\kappa}/2},
\]
since $z_k^{-\kappa}>16 z_i^{-\kappa}$. To see uniform convergence to zero, absorb the fixed power into
half the exponential. The inequality
$z_{k-1}^{-\kappa}\ge m^{\kappa}z_k^{-\kappa}$ gives a summable sequence
bounded by a geometric series for small last spacing. This
contradiction gives the uniform-grid bound. In particular the union
of failures costs at most $C v_j e^{-\omega' z_j^{-\kappa}}$
by summing the level bounds as in \cref{sec:finaltail} below.

\subsection{Changing the periods}

If the first intervals have two different lengths, the image
of a tile by reflection need not occur elsewhere on the same
torus. We will compare the probability of its failure with a
probability on a slightly shorter torus tiled by its reflections.
The relevant quantity is the change in pressure. We first bound
this change using only the result for equal intervals.

For fixed $a$ choose $z=a m^i$ maximal at or below a fixed small
threshold $z_*$ in the compact range. In the shrinking range
take $z_*=x/R^2$ and again choose $z$ maximal with $z\le z_*$.
We may assume $a\le z_*$. Round each spatial
length up or down to a multiple of $32z$ and the temporal length
to a multiple of $32cz$. Choose $z_*$ small enough relative to the
shortest length for these rounded boxes to lie in a fixed enlargement
of the allowed range. Both rounded boxes admit the same uniform list
through $z$. The preceding union estimate gives discarded probability
below $1/2$ there since $v_z\le C z^{-3}$. By \eqref{eq:density},
\eqref{eq:coercive} and the same Haar link ball lower bound as for
\eqref{eq:moment}, both log partition functions per volume are within
$C z^{-3}\log(2/z)$ of the \emph{same} scalar per volume.
By monotonicity in \eqref{eq:pressure}, the pressure on the
original torus lies between those on the two rounded tori. Since
$z\ge z_*/m$, this proves
\begin{equation}\label{eq:osc}
 \osc P\le
 \begin{cases}
     C & \text{in the compact range},\\
     C R^7/x^3 & \text{in the shrinking range}.
 \end{cases}
\end{equation}
In the second line the inverse cell volume costs $O_m(R^6/x^3)$
and the logarithm $O_m(R)$. This comparison uses only equal
intervals at fixed $a$. We allow a fixed enlargement of the
period range in the rounding. Put $\Xi=1$ in the first case and
$\Xi=R^7$ in the second. On multiplying by the physical volume
the error in either case is bounded by $C\Xi$.

Consider a Cartesian array of $k_1k_2k_3$ marks, each a copy of one
closed microscopic tile of widths $w_i\asymp r$ with $r$ a listed
spacing (fixed time aspect included). Intervals along an axis are
disjoint in their interiors. Each may be reflected or translated,
with its orientation fixed independently of the two transverse
indices. Let $L_i$ be the periods and, for this paragraph only, put
\[
 p_i=L_i/w_i,\quad p_i'=4\lfloor p_i/4\rfloor,\quad \ell_i=p_i'w_i .
\]
The $p_i$ are large, $p_i'\ge p_i/2$. Denote marked and unmarked
integrals by $Z_M,Z$. Replace the $i$ direction by alternating
reflections of one marked strip of width $w_i$, with the transverse
array kept, giving $Z'_M,Z'$ at period $\ell_i$. At split mesh the
marked strip operators are $A$ or $A^*$. Trace H\"older with exponent
$p_i$ for each and exponent $L_i/d$ for each nonempty unmarked gap
of width $d$ gives
\[
 Z_M\le \|A\|_{p_i}^{k_i} Z^{1-k_i/p_i}
     \le (Z'_M)^{k_i/p_i'} Z^{1-k_i/p_i}.
\]
Indeed an unmarked gap is a power of $T_0\ge0$ with the indicated
norm $Z^{d/L_i}$, and Schatten norms decrease in the exponent.
In particular the normalization correction is
\begin{equation}\label{eq:arrayone}
 \log(Z_M/Z)\le
 \frac{k_i}{p_i'}\{\log(Z'_M/Z')
       +\ell_i L_j L_k(P'-P)\},\qquad \{i,j,k\}=\{1,2,3\}.
\end{equation}
Take the limit at fixed lattice and all periods, using nonnegative
integrals before logs if a mass vanishes. Subsequent directions
still have a Cartesian array. Apply this inequality three times.
By \eqref{eq:osc} and the volume upper bound, for indicator
marks we get
\begin{equation}\label{eq:array}
 \Prob(\text{all indicated marks})\le
 e^{C\Xi k_1 k_2 k_3}
 \Prob_{\rm rep}(\text{all reflected marks})^{k_1 k_2 k_3/(p_1'p_2'p_3')}.
\end{equation}
Indeed, put $a_i=k_i/p_i'$ and let $E_i$ be the correction
$\ell_i L_jL_k(P'-P)=\log Z'-(p_i'/p_i)\log Z$ at the $i$th
step. Each $|E_i|\le C\Xi$ by \eqref{eq:osc} at the \emph{current}
transverse lengths. The total additive error in the log probability
is $a_1 E_1+a_1a_2 E_2+a_1a_2a_3 E_3$. Since each $a_i\le2$,
its absolute value is at most $14C\Xi$. Every period is shortened by less than $4w_i$. The repeated torus
has a multiple of four tiles per axis and hence a multiple of 32
retained intervals. This argument applies even if translates of
the original tile cannot fill the torus.

\subsection{Unequal intervals}\label{sec:finaltail}

Fix $a,n,m$ and the sequence of spacings. Choose $0<L_-<L_+$
with the prescribed lengths strictly inside this interval by
a fixed margin in the compact range. In the shrinking range
choose $L_\pm$ to be fixed multiples of $x$, with a margin
proportional to $x$. In both cases use \eqref{eq:osc} on a fixed enlargement.
At each $i$ define $P_i^*$ as the largest $J_i$-th root of the full
failure probability on tori obtained by alternating reflection of
a single level-$i$ tile, allowing arbitrary admissible sequences of first lengths,
origins and orientations. Each axis has a multiple of four tiles
and physical length in
\[
 [L_-+A z_i,L_+].
\]
$J_i$ denotes the number of tiles in that particular torus.
The constant $A$ is fixed large enough below. At $i=0$ use the
microscopic lattice alone. At fixed microscopic parameters the
possible sequences and integer lengths form a finite set. The families
are nonempty for small enough last spacing, for example by uniform
first lengths and rounding. Reflection of a tile gives a consistent
sequence of intervals by the collar and symmetry argument above.

Take a maximizing torus. Use \cref{lem:many} and group its level-$i$
tiles in the same blocks of eight as for \eqref{eq:except}.
At $k\le i-K_0$ the earlier tile containing the failed face is
smaller than one level-$i$ tile on every axis even after the factor
$1+1/n$. Use an appropriate grouping offset. Each axis of the
level-$i$ tiling has equal microscopic widths, and neighboring
labels are reflections by construction. Therefore the ordinary
block repeats to the full original event, also for the shifted
grouping. The exceptional block repeats to a Cartesian array of
$J_i/8$ copies of the earlier tile, with disjoint interiors. The
earlier tile is allowed to sit strictly inside its block, and its
reflected positions may have gaps. Equation \eqref{eq:array}
bounds the probability of this array by
\[
 e^{C\Xi J_i/8}(P_k^*)^{J_i/8}.
\]
Indeed after repeating the array the new periods lose at most
$C_0 z_k$ each, so they are at least $L_-+A z_k$ if
$A(m-1)\ge C_0$, since $z_i\ge m z_k$. All intermediate periods
remain in the enlarged ranges. The original torus also allows this
shortening for a single tile at any listed level by taking $b$ small
relative to its margin.

Applying \eqref{eq:chess} on blocks takes the $8/J_i$-th power of
the exceptional cost. More precisely, for one earlier failed face
event $F_{k,p}$ this gives
\[
 \Prob(D_i\cap F_{k,p})\le
 \Prob(D_i)^{1-8/J_i}
       \big(e^{C\Xi J_i/8}(P_k^*)^{J_i/8}\big)^{8/J_i}
 = (P_i^*)^{J_i-8} e^{C\Xi} P_k^*.
\]
The exponent on $P_k^*$ is exactly one. The old and new numbers
of level-$k$ cells have canceled.
Summing the earlier possibilities gives
\[
 (P_i^*)^{J_i}\le e^{-c_9 J_i z_i^{-\kappa}}
       +C e^{C\Xi}(P_i^*)^{J_i-8}
                       \sum_{k\le i-K_0} z_k^{-3}P_k^* ,
\]
with the sum omitted when $i\le K_0$. The same division argument as
for \eqref{eq:recur} proves $P_i^*\le e^{-\omega z_i^{-\kappa}}$
because $\Xi=o(b^{-\kappa})$. Indeed in a shrinking box
$b^{-\kappa}\ge e^{\kappa R}R^{2\kappa}$. In both cases we can
ensure $C\Xi\le\omega b^{-\kappa}/4$. At a first
violation the exponent in each term after division satisfies
\[
 C\Xi+8\omega z_i^{-\kappa}-\omega z_k^{-\kappa}
 \le -(\omega/4) z_k^{-\kappa}.
\]
This leaves a fixed fraction of the gain for summing the earlier
locations and levels, independently of $J_i$.
This induction never assumes an unequal-grid pressure estimate
derived from unequal-grid failure probabilities.

Apply \eqref{eq:array} with just one tile covering the desired
plaquette on the original torus. Absorb $e^{C\Xi}$ by decreasing
$\omega$ once more. This proves
\begin{equation}\label{eq:fail}
 \Prob\{d_G((U^i)_p,1)>\rho z_i^\eta\}
       \le e^{-c_\rho z_i^{-\kappa}}.
\end{equation}
Finally write $s_i=b/z_i\ge m^{j-i}$. With $v_i\le C v_j s_i^3$,
\[
 \sum_{i=0}^j 3 v_i e^{-c_\rho z_i^{-\kappa}}
 \le C v_j\sum_{i=0}^j s_i^3
       e^{-c_\rho b^{-\kappa}s_i^{\kappa}}
 \le C_\rho v_j e^{-c'_\rho b^{-\kappa}} .
\]
For the last inequality use a part of the exponent to bound
$s_i^3$, and sum the rest using
$m^{t \kappa}\ge 1+t(m^{\kappa}-1)$ for integers $t\ge0$.
This proves \eqref{eq:tails}, the remaining part of
\cref{prop:histories}. This completes the proof of \cref{thm:gap,cor:tilt}.

\section{The six constant modes and a single potential well}\label{sec:well}

What changes when we make the box small? The comparison in
\cref{sec:compact} loses a factor exponential in $1/x^2$.
On the other hand a large coefficient in front of the potential
is just what we need for an oscillator approximation. Near the
trivial field, in link angle variables $A$, the magnetic potential
to second order is $\|d_s A\|^2/4$, where $d_s$ is the unscaled
oriented sum around each spatial plaquette. Indeed
$2-\tr e(a)=|e(a)-1|^2=|a|^2/4+O(|a|^4)$. Let $B$ be the differential
of $(Y_1,Y_2)$ in angle units at the identity. Thus
$Y_i=1+(BA)_i/2+O_N(\|A\|^2)$ and the quadratic part of $P_N$ is
$|BA|^2/2$. The problem is to control the remainder as $N$ grows.

There are two regimes. Put $R=\log(1/x)$. For $N<m^2 R^2$ the
whole lattice fits into the following direct estimate. For
$N\ge m^2 R^2$ there can be arbitrarily many fine links at fixed
$x$. In that regime we shall integrate out the fine links before
making a quadratic approximation. Throughout the small-box proof
fix the aspect $0<c\le1/4$ sufficiently small, then take $m=2^j$
sufficiently large for \cref{prop:histories} and the elementary
bounds below. Neither choice requires a value of $X$.

\subsection{What does the pin measure?}\label{sec:linearperiod}

On one spatial slice of the microscopic lattice let
$D_o:\R^\nu\to\R^{6N^2}$ be the gradient on based vertex triples,
$\nu=3(N^2-1)$. In our convention
$(D_o\phi)_{vw}=\phi(w)-\phi(v)$ and $\phi(o)=0$ at the origin.
This is the infinitesimal action of the gauges $e(-\phi)$ at the
trivial field. Let $\mc S=(\operatorname{ran}D_o)^\perp$,
$s=\dim\mc S=3(N^2+1)$, with its Euclidean volume, and orthogonal
projection $P$. Let $T_0:\R^s\to\R^{6N^2}$ put nontree entries in
the spatial links with zeros on the tree. Write
\[
 W_0^2=N^2 d_s^*d_s\big|_{\mc S},\qquad W_0\ge0,\qquad
 M=N^2d_s^*d_s+B^*B+(I-P).
\]
The last formula extends the squared oscillator frequency to
the link space by the identity on gradients. We take the tree to consist
of the bottom row and all vertical columns, omitting the wrapping
edges. There are $N^2+1$ free spatial edges. All these maps intertwine
the simultaneous color rotations, with $B$ taking values in
$\R^6$. Write $\omega_i$ for the eigenvalues of $W_0$, including
six zeros, in an orthonormal basis. The six-dimensional kernel is
the constant subspace by spatial Fourier transform. Equivalently a
closed form is the sum of a periodic gradient and a constant fixed
by its periods.

The linearized gauge transformations are precisely the gradients.
The six remaining constant components have a useful normalization.
For a pair of triples $z=(z_1,z_2)$ put the angle $z_i/N$ on all
links of direction $i$. This field has Euclidean norm $|z|$ and
linear periods $z$. At nonzero centered momentum $j$ the gradient
occupies one spatial direction per color. On the other the frequency
is
\[
  2N\sqrt{\sin^2(\pi j_1/N)+\sin^2(\pi j_2/N)}\ge 4|j|.
\]
This follows from the two-component Fourier curl and
$\sin v\ge2v/\pi$ on $[0,\pi/2]$. Counting complexified dimensions
counts the correct real multiplicities, including the Nyquist modes.

\Needspace{3.5\baselineskip}
\begin{lemma}[Linear winding estimates]\label[lemma]{lem:winding}
For the plan of \cref{sec:average,sec:pin} with any integer
$d\ge2$ in place of $m$,
$\|B\|^2\le32d$. On $\mc S$ the squared frequency at strength
one satisfies
\[
 W_0^2+B^*B\ \ge\ \tfrac56 I .
\]
\end{lemma}
\begin{proof}
In direction one the period is a convex combination of the row
sums of the horizontal field, and in direction two it is a convex
combination of the column sums of the vertical field. In fact the
derivative of normalization on tangents at one is identity.
The sums of connector derivatives cancel around a period. By
linearity use the same offset for each segment of that period,
so the middle paths concatenate, even at the unequal step. Repeat
for each lower level. This proves the assertion, including
annihilation of gradients and identity on period coordinates of
constants.

Write $p_y$ for the resulting distribution of the transverse row
index. If there is no reduction then $N<32d$ and the squared norm
of the row functional is $N\sum_y p_y^2\le N$. Otherwise let
$n_1=\lfloor N/(32d^j)\rfloor$ be the first pitch and $K_1=n_1d^j$.
In the first output units the sum of the higher offsets has the
law of the difference of two independent uniform digits from
$0$ to $d^j-1$, by base-$d$ expansion of each digit. Thus
its masses are at most $1/d^j$. At each selected knot in
microscopic units the first offset has weight
$(n_1-|s|)_+/n_1^2$. Knots are at least $n_1$ apart, so their
translated tents sum at most $1/n_1$ at each integer (at most
two nonzero terms, including across the periodic boundary).
Distinct higher displacements give distinct knot indices modulo $32d^j$.
It follows that $\max p_y\le1/K_1$. Hence
$N\sum p_y^2\le N/K_1\le32(1+1/n_1)\le32d$. The two functionals
use disjoint link directions, giving the bound for $B$.

Now write $Y=z/N+Y_f$ with zero-mean $Y_f\in\mc S$. For any
mean-zero vector sequence on the cycle,
\[
 |r_y|^2\le\frac{N^2-1}{12N}\sum_j |r_{j+1}-r_j|^2.
\]
Indeed expand $r_y=N^{-1}\sum_j(r_y-r_{y+j})$ by telescoping.
The coefficients of the differences, after subtracting their
mean since the differences sum to zero, are up to sign
$(j-(N-1)/2)/N$. Their squared sum gives the displayed constant.
Apply this to the row sums of $Y_f$. Their first differences
are signed row sums of $d_sY_f$ by telescoping in the other
direction. Cauchy--Schwarz costs a factor $N$. Sum the two
directional estimates after averaging the rows or columns to obtain
$|B Y_f|^2\le N^2\|d_sY\|^2/6$. Thus
\[
 |z|^2\le\tfrac65 |BY|^2+6 |BY_f|^2,\qquad
 \|Y_f\|^2\le N^2\|d_sY\|^2/16
\]
by the nonzero momentum bound for the last inequality.
Adding yields
$\|Y\|^2\le(6/5)|BY|^2+(17/16)N^2\|d_sY\|^2$,
which gives the desired bound.
\end{proof}

\subsection{Tree coordinates}\label{sec:tree}

An oscillator trial state is useful only if no other well has
comparable energy. A flat field can have nontrivial periods, so
tests of the plaquettes alone would be insufficient. We will use
them together with the two winding tests to put all low-potential
fields in one coordinate chart.

For each free edge $e$ with endpoints $v,w$
set $R_e(U)=f_v U_e f_w^{-1}$, where $f_v$ is the tree word from
the root to $v$. Write $\mathcal R=(R_e)_e$. Conditional on
all tree links, the residuals $R_e$ are independent with Haar law,
since each is obtained from a different free link by a left and a
right translation. Thus pullback by $\mathcal R$ is an isometry.
Write $B_0$ for the differential of $\mathcal R$ at the identity
in angle units, on the full link space or restricted to $\mc S$. It kills gradients
and $B_0 T_0=I$, so $B_0\big|_{\mc S}$ has inverse $PT_0$.
Each row has at most $4N+1$ signed occurrences. In particular all
singular values on $\mc S$ lie in $[1,CN^2]$ by the inverse bound
and the sum of squared row norms.

In angle coordinates $R_e=e(z_e)$ with $|z_e|<2\pi$ the one-link
Haar density is
\begin{equation}\label{eq:rho-angles}
       \rho(z_e)=\frac{1}{16\pi^2}\sinc^2(|z_e|/2),
       \qquad \sinc(t)=\frac{\sin t}{t},\quad\sinc(0)=1 .
\end{equation}
In polar coordinates on the sphere of radius two the area factor
at distance $r$ is $(2\sin(r/2))^2$ per unit solid angle. Dividing
by $r^2$ and by the total volume $16\pi^2$ gives this formula.

\subsection{One chart contains every sufficiently low potential}
Write $W=2N^2V+P_N$ for the numerator at strength one,
$\Delta_0=\max_p d_G(U_p,1)$, and $R_e$ for the residual word of
\cref{sec:tree}. Since $2-\tr U=|U-1|^2$ and $d_G(U,1)\le
\pi |U-1|$, we have
\[
 \Delta_0\le C\sqrt{W}/N,\qquad |Y_i-1|\le\sqrt{W/2}.
\]
There is a uniform global bound
\begin{equation}\label{eq:globaltree}
 \max_e d_G(R_e(U),1)\ \le\ C_m N^5\sqrt{W(U)} .
\end{equation}
To prove it, suppose first $\Delta_0\le c_0 N^{-3}$, with $c_0$
a small absolute constant. At one pitch $r$ the signed word for
a detour followed by the reversed straight line encloses a filling
of at most $C r^2$ elementary squares on the cover, by interchanging
adjacent steps and cancelling reversals. Thus for input plaquette
bound $\Delta$ each detour lies within $Cr^2\Delta$ of the straight
line. When this is sufficiently small the smoothed reduction agrees
with normalization. Its result is within $C' r^2\Delta$ of the
straight line in round distance, since
$|q/|q|-v|\le2|q-v|$ for $|v|=1$ and $q\ne0$. Each new plaquette
then has distance at most $C''r^2\Delta$, by the four link errors
and the filling of the straight rectangle. The lengths $r,r+1$
both obey these estimates. Choose $m$ large enough to have
$C''r^2\le r^3$ for all $r\ge m$. Inductively the current bound is
at most $(\prod_{\rm past}r)^3\Delta_0$. Since the product of all
pitches is at most $N$, the smallness prerequisite holds throughout.

The change of a root winding in one step is bounded by $CNr^2\Delta$
because consecutive straight segments give the old winding.
Consequently the accumulated change over at most $N$ steps is at
most $C N^5\Delta_0$. In the absence of reductions the change is
zero. Every residual word is a loop of length at most $4N+1$.
Commute adjacent steps in its lift to the cover at cost
$C N^2\Delta_0$ to put it into coordinate order and cancel opposite
steps. The resulting runs have lengths divisible by $N$ and are
bounded powers of the two original windings. The triangle
inequality gives \eqref{eq:globaltree}. If $\Delta_0>c_0N^{-3}$
the initial plaquette bound makes $N^5\sqrt W$ bounded below by
an absolute positive constant, so the group diameter suffices.

Fix a small angle radius $a_0>0$ and use the chart
\[
 R_e=e(z_e),\quad |z_e|<a_0,\qquad
 A=PT_0 z\in\mc S,\quad z=B_0 A .
\]
For all sufficiently small $s_0>0$ with $C N^2 s_0$ small, the
whole ball $|A|\le 2s_0$ lies in the chart by the row bound on
$B_0$. Conversely if a configuration is off the chart or has
$|A|\ge s_0$, then
\begin{equation}\label{eq:outerwell}
                  W(U)\ge c_m s_0^2 N^{-12}.
\end{equation}
Indeed off the chart one residual has distance at least $a_0$.
On it $|A|\le |z|\le\sqrt{N^2+1}\max_e d_G(R_e,1)$.
Apply \eqref{eq:globaltree} in each case.

\subsection{Pullback of the physical form}
Gauge fixing identifies invariant functions with functions of $\mathcal R$
invariant under simultaneous conjugation. For smooth functions this
follows by transforming to the tree representative and observing
the remaining constant gauges. The general assertion follows by
density and the exact Haar product law. In the chart a physical
function is $f(A)$ invariant under simultaneous color rotations.
The natural unitary change to flat volume is $F(A)=J(A)^{1/2}f(A)$,
where
\[
 J(A)=|\det(B_0|_{\mc S})|\prod_e\rho((B_0 A)_e).
\]
There are only free links in this product. In particular
\begin{equation}\label{eq:metric}
 \|\nabla_A\log J(A)\|\le C N^4 s_0,\qquad
 \|G(A)-I\|\le C N^4 s_0\qquad(|A|\le2s_0)
\end{equation}
provided $CN^4s_0\le1$, where $G$ is the matrix for the squared
link gradient on these functions.

Here are the details of the second assertion. Compute the differential
$L_U$ of $U\mapsto PT_0(\operatorname{angularLog} R_e(U))_e$ in
orthonormal left-translation frames at a tree representative.
This suffices for the integrated physical energy, since based
gauge changes are isometries and preserve $\mathcal R$. The squared
link gradient has matrix $G=L_U L_U^*$. At identity
$L_1=PT_0 B_0=P$ as a map onto $\mc S$. At the representative all
tree links equal one and each residual word has just its free link
possibly different from one. In an individual derivative, matrices
are products of isometries of left and right translation and the
derivative of the local logarithm. At each occurrence the change
from the identity-field matrix has norm at most $C\max_e |z_e|$,
by bounded second derivatives on the fixed link ball. The number
of occurrences in any row is at most $4N+1$. Summing the row norm
bounds in squares over $3(N^2+1)$ output rows before applying
$PT_0$ gives
$\|L_U-L_1\|\le C N^2\max_e|z_e|\le C N^4s_0$. This yields
\eqref{eq:metric} for $G$. For the density use
$|\nabla\log\rho(z_e)|\le C|z_e|$ and $\|B_0\|\le CN^2$ twice.

There is also the estimate
\begin{equation}\label{eq:wellcubic}
 \left|W(U)-\tfrac12\ip A{M A}\right|\le C_m N^{12}|A|^3 ,
                   \qquad |A|\le2s_0 ,
\end{equation}
with $M$ restricted to $\mc S$. To check the powers, in
maximum-link norm derivatives of orders $k=1,2,3$ of one reduction
of pitch $r$ are bounded by $(C r)^k$. Differentiate the products
of at most $6r$ unit-ball factors and use the fixed smooth radial
map, whose derivatives through order three are bounded on the ball.
If the previous derivative bounds are $L^k$, the next bounds are
$(C' r L)^k$ by the chain rule through order three, with an absolute
$C'$. Take $m\ge C'$ and use $\prod r\le N$. The final two periods
have length $32$ in the reduced case and length less than $32m$
in the other. The corresponding bounds for $P_N$ as a function
of unblocked angles are $C_m N^{2k}$, including the angular
exponential in the input. The third derivative of $2N^2 V$ is
bounded by $C N^4$ on the same space. Substitution of $T_0 B_0 A$
in the angle representative costs at most $(C N^2)^3$ in the
third derivative. The constant and first derivatives vanish, and
the quadratic term is $\tfrac12(N^2\|d_s A\|^2+|B A|^2)$, since
$T_0B_0 A-A$ is a gradient and the differential of $e$ divides
angles by two. This proves \eqref{eq:wellcubic}.

Write $q$ for the physical energy form at $(x,1)$ and
\[
 q_0[F]=\int_{\mc S}
 \left(\tfrac x2|\nabla F|^2+\tfrac1{2x}\ip A{M A}|F|^2\right)\dd A .
\]
For $f$ supported in $|A|\le2s_0$ extend $F$ by zero outside that
region. Then
\begin{equation}\label{eq:wellcompare}
 |q[f]-q_0[F]|\le \lambda(q_0[F]+\|F\|^2),
             \qquad \lambda=C_m N^{12}s_0
\end{equation}
for $0<x\le1$ and $N^{12}s_0$ sufficiently small. Indeed use
\cref{lem:winding} for the relative potential error in
\eqref{eq:wellcubic}. The kinetic integrand is $x/2$ times the
squared $G$-norm of $\nabla F-\tfrac12F\nabla\log J$. Inserting
\eqref{eq:metric} and $2|F||\nabla F|\le|F|^2+|\nabla F|^2$
gives the remaining error. The computations for smooth functions
extend to the form domain by smooth density, gauge averaging and
a smooth cutoff inside the chart.

\subsection{Two eigenvalues and the Gaussian vector}
Take $s_0=x^{1/4}$. The following bounds hold when $N^{15}s_0$
is sufficiently small depending on $m$. On flat volume the unit
ground vector of $q_0$ and its energy are
\[
 G_0(A)=\text{const.}\,\exp\big(-\ip A{M^{1/2}A}/(2x)\big),
 \qquad E_{\rm osc}=\tfrac12\Tr_{\mc S} M^{1/2}\le C_m N^3 ,
\]
where the positive constant is chosen for unit norm. It is color
invariant. The first excitation is at least
$\gamma_0=\sqrt{5/6}$ above the ground by \cref{lem:winding}.
For instance diagonalize $M$ and rescale each coordinate. In one
dimension the normalized Gaussian times polynomials orthogonal
for its square density give the eigenbasis. Conjugating by the
Gaussian gives $-\tfrac12\partial^2+t\partial$ after subtracting
the ground energy and dividing by the frequency. It preserves
degree with leading eigenvalue the degree. Symmetry gives the
orthogonal polynomial eigenfunctions. Completeness follows since
a function orthogonal to all polynomials in Gaussian $L^2$ has
zero entire Laplace transform against that density by its Taylor
series, hence zero Fourier transform. Tensor products give the claim.
For the energy bound, $\|d_s\|^2\le8$ by Cauchy--Schwarz on
each plaquette and the two occurrences of each link. Thus the
maximum frequency is $O_m(N)$ and there are $3(N^2+1)$ modes.

Choose a smooth angle function $\beta(|A|/s_0)$ equal to zero
up to radius $s_0$ and $\pi/2$ from $2s_0$ onwards. Put
$\chi=\cos\beta$, $\chi_{\rm out}=\sin\beta$, extending by zero
and one respectively off this chart. These are smooth invariant
cutoffs. The squared gradients in configuration space sum to at
most $C/s_0^2$ by \eqref{eq:metric}. Expanding the two kinetic
squares, the cross terms cancel by differentiation of the sum of
squared cutoffs. Hence
\[
 q[f]\ge q[\chi f]+q[\chi_{\rm out} f]-C s_0^2\|f\|^2 .
\]
For the outer term use the floor $c_m N^{-12}s_0^{-2}$ from
\eqref{eq:outerwell}, which exceeds $E_{\rm osc}+2$ under the
stated smallness condition. On the inner term use
\eqref{eq:wellcompare}. For a lower bound on the second level
impose the single linear condition
$\ip{G_0}{J^{1/2}\chi f}=0$. Min--max now yields for the physical
levels of $\LL_{x,1}$, denoted here by $E_0,E_1$,
\[
 E_0\ge E_{\rm osc}-C_mN^{15}s_0,\qquad
 E_1\ge E_{\rm osc}+\gamma_0-C_mN^{15}s_0 .
\]

For an upper trial use $J^{-1/2}\chi G_0$ and normalize. Its
squared norm before normalizing is at least $1-C N^2s_0^2$
because $\E_{G_0^2}|A|^2=\tfrac x2\Tr_{\mc S}M^{-1/2}\le Cx N^2$.
The eigenfunction identity tested against $\chi^2G_0$ yields
\[
 q_0[\chi G_0]=E_{\rm osc}\|\chi G_0\|^2
                     +\tfrac x2 \int G_0^2|\nabla\chi|^2\dd A .
\]
The second term is $O(s_0^2)$. Equation \eqref{eq:wellcompare}
therefore gives upper trial energy $E_{\rm osc}+C_m N^{15}s_0$.
It follows that
\begin{equation}\label{eq:independentwell}
 \gap\LL_{x,1}\big|_{\phys}\ge\gamma_0-C_m N^{15}x^{1/4},\qquad
 \inf_{|\theta|=1}\|\psi_{\rm tr}-\theta\psi_i\|
 \le C_m (N^{15}x^{1/4})^{1/2},
\end{equation}
where $\psi_{\rm tr}$ is the normalized trial and $\psi_i$ is the physical ground at $x$. For the
vector bound divide the Rayleigh excess by the gap, and use
$2(1-|\ip vw|)\le2(1-|\ip vw|^2)$ for unit vectors. In particular
\begin{equation}\label{eq:smallcount}
 N<m^2R^2\quad\Longrightarrow\quad
               \gap\LL_{x,1}\ge 7/10
\end{equation}
for sufficiently small $x$, since
$N^{15}x^{1/4}\le m^{30} R^{30} e^{-R/4}\to0$ uniformly there.
We will use the vector estimate of \eqref{eq:independentwell}
in \cref{sec:starting} with an initial $x$ small enough to
satisfy $N^{15}x^{1/4}\ll1$ even for the largest input lattice
at the chosen computational accuracy.

\section{The heat trace in a shrinking box}\label{sec:weak}

For the rest of the proof of \cref{thm:path} the central question
is how to compare partition functions at times $t$ and $2t$.
One might try to expand the energy near its minimum as in
\cref{sec:well}. Even small errors per link can add up to an
arbitrarily large change of the partition function. We shall use
the cancellation in \eqref{eq:cap} twice. The local integration
of the physical field contributes a term proportional to the
time. A second such term comes from the determinants in a Gaussian
integration. We need the error left over after these cancellations
to be small in absolute value in the logarithm.

\subsection{Three traces on the same mesh}

Work in inverse side-length units, so that a duration $t$ for
$\LL_{x,0}$ corresponds to a circumference $xt$ for $H_{N,x}$.
For the following limits $x\downarrow0$ and $R=\log(1/x)$.
In the range left open by \eqref{eq:smallcount}, use the largest
listed spacing $b\le x/R^2$. Then
\begin{equation}\label{eq:count}
 \begin{gathered}
 N\ge m^2R^2,\qquad a=x/N,\qquad \frac{x}{mR^2}< b\le\frac{x}{R^2},\\
 K=b/a,\qquad \sigma=c/N,\qquad \delta=K\sigma=cb/x .
 \end{gathered}
\end{equation}
Indeed the first step has pitch less than $m^2$ and fits below
the threshold. The last possible spacing is at least $x/64$.
All subsequent ratios are $m$. Let $N_b$ be the spatial count
at $b$. Since the actual intervals have lengths between $b$ and
$(1+1/m)b$, we have
\[
             R^2/(1+1/m)\le N_b\le m R^2.
\]
Although spatial intervals may be unequal, the number of microscopic
time intervals between successive observations is exactly $K$.

Choose
\[
 t_*=40,\qquad \ell=32\left\lceil\frac{t_*}{32\delta}\right\rceil,
 \qquad t=\ell\delta,\qquad n=k\ell,\quad k=1,2 .
\]
Then $40\le t<40+32\delta\le41$ and $96m\delta^2\le1$ for small
enough $x$. The periods $x,x,xkt$ meet the shrinking-box conditions
of \cref{sec:boxes} with $v_b=nN_b^2\le C_m R^6$. Write
\begin{equation}\label{eq:sample}
 Z_n(\alpha)=\Tr_{\phys}
          (e^{-\delta\alpha P_N/x}e^{-\delta\LL_{x,0}})^n .
\end{equation}
In this notation the subscript specifies the number of observations
and the mesh is $\delta$. By \eqref{eq:ring}, $Z_n(\alpha)$ is
the integral of the product of the pin factors over the unnormalized
histories with $nK$ microscopic steps. This follows by inserting
the gauge projection and composing the heat kernels between
observations. Let $I_{k,\alpha}$ be the part restricted to $\A_b^1$
with the further condition $|Y_i-1|\le x^\eta$ on both windings at
every observation.

The comparison we need is
\begin{equation}\label{eq:matching}
 \begin{aligned}
 \log Z_n(\alpha)&=kt A+\log Z_n^{\rm G}(\alpha)+o(1),\\
 \log Z_n(\alpha)&\ge\log Z_n(0)-C_m R^7 .
 \end{aligned}
\end{equation}
Here $Z_n^{\rm G}$ is the sampled oscillator trace defined in
\eqref{eq:gaussian} below. The number $A$ may depend on $N,x$
and on the mesh, but the same $A$ must work for
\[
       (k,\alpha)=(1,1),\quad(2,1),\quad(2,1/2).
\]
The last comparison will bound the expectation of the pin while
we refine the mesh on the longer circle. The bounds in this section
are uniform in \eqref{eq:count} and hold for $1/2\le\alpha\le1$.

\subsection{Restricting the integral}

Let $\mc U_b$ be the set of regular fields at the last level, and
use $\Pi_b$ for product Haar probability on its $3v_b$ links.
By \eqref{eq:density-main} the image of the unpinned measure
restricted to regular histories through $b$ is
\[
 \one_{\mc U_b}\exp(C_k-S_{*,k})\,\dd\Pi_b,\qquad
 C_k=xkt A_b=k C_1,\qquad |S_{*,k}-S_b|\le C_m v_b b^4
                   \quad\text{on }\mc U_b .
\]
Here
$S_{*,k}$ includes the actual logarithmic error. We take a Borel
gauge-invariant version. Indeed the regular pushforward is invariant
under all terminal gauges since they lift to microscopic gauges at
the anchors, and the straight fallback is equivariant. First clamp
a Borel density on the regular set to the displayed lower and upper
bounds and set it to zero elsewhere. This changes it only on a null
set. Average it over terminal gauges. By Fubini it represents
the same measure, is invariant at every field, and lies between
the same two positive pointwise bounds on $\mc U_b$ by invariance
of $S_b$. Take its negative log after removing $C_k$ there, and set
$S_{*,k}=0$ off $\mc U_b$. This choice avoids comparing different
versions of a density on a tree section of zero product measure.

With the forms of \cref{cor:cells}, applied to each of the
three colors, \eqref{eq:floor} and \eqref{eq:quadratic-density}
give
\begin{align}
 S_{*,k}&\ge-C v_b\quad\text{on }\mc U_b,\qquad
 S_{*,k}\le C v_b\quad\text{on the link ball of radius }\pi x^2 ,
 \label{eq:boxfloor}\\
 \left|S_{*,k}-b^{-1}\sum_X F_{b,X}(\chi_X,\chi_X)\right|
 &\le C v_b b^{47/100}\quad\text{on }\mc U_b .\label{eq:terminalquad}
\end{align}
The ball bound follows since $\pi x^2=o(\sqrt b)$. In
particular the chordal box of radius $x^2$ lies in the ball
at each link, and all such fields are regular.

On the restricted histories the normalized averages up to $b$ are
exactly the smoothed ones for $P_N$. Indeed every contributing word
on each small stencil is within $C_m r^\eta$ of the straight word
at spacing $r$ by filling, so the average is in the upper linear
part of the denominator. Thus each observation uses only the
remaining spatial plan $r_b$ starting at $b$. Its depth is
$O_m(1+\log R)$ and every single step has bounded first three
derivatives and bounded overlap, with the bound allowed to depend
on $m$. The resulting derivatives of orders up to three cost
$C_m R^{C_m}$ in the maximum norm by the chain rule. This also
holds along straight angle segments in the small terminal chart.
Hence on the link ball of radius $x^2$ the total sampled cost is
$O(R^C x^3)$ and the periods pass the cuts. Integrating over this
ball, whose Haar probability is at least $(c_1 x^6)^{3v_b}$, gives
$I_{k,\alpha}\ge \exp(C_k-C R^7)$.

The unpinned integral with regular histories is at most
$\exp(C_k+C v_b)$ and is at least half the full unpinned integral
by \eqref{eq:tails}. Thus $I_{k,\alpha}/Z_n(0)\ge e^{-C R^7}$. A failed period
cut costs at least $2\alpha\delta x^{-\kappa}$ in the exponent of a
nonnegative insertion. The unrestricted unpinned failure probability
for any regularity test is at most $C R^6 e^{-c_2 b^{-\kappa}}$. Consequently
\begin{equation}\label{eq:boxdiscard}
 0\le\frac{Z_n(\alpha)-I_{k,\alpha}}{I_{k,\alpha}}
 \le e^{C R^7}\left(C R^6 e^{-c_2 b^{-\kappa}}+
                         e^{-\delta x^{-\kappa}}\right)=o(1).
\end{equation}
The estimate uses only the cost of a single failed cut, independent
of which cut failed. In particular it is a relative estimate even
if the pinned trace is a very small fraction of the unpinned trace.

\subsection{Exact Haar coordinates at the terminal scale}\label{sec:haar}
On each slice use the spatial tree of \cref{sec:tree} with the
horizontal row from the origin, omitting its wrap, and the upward
vertical columns without their wraps. Its transport change of variables
takes tree links to independent Haar gauges at the nonroot sites.
Conditional on these, all other links still have product Haar law
after tree fixing, by translations. Denote the temporal root links
after this operation by $h_0,\ldots,h_{n-1}$. Set $g_0=1$ and
$g_{j+1}=g_j h_j$ up to $j=n-2$. Conjugate slice $j$ by $g_j$
and transform temporal links by left and right endpoint multiplication.
Now the root links are $1$ except for the last, which is
$\Omega=h_0\cdots h_{n-1}$. The change to $g_1,\ldots,g_{n-1},\Omega$
is triangular for Haar, so $\Omega$ has precisely probability Haar
measure. The integrand is independent of all removed gauges.

Write $\tau j=j+1\bmod n$, $w_j=1$ for $j<n-1$ and
$w_{n-1}=\Omega$. Conditional on the root variables the nontree
spatial links and the nonroot temporal links after right multiplication
by $w_j^{-1}$ are independent Haar variables before weighting.
Use coordinates $z=(A_j,u_j)_{j<n}$ by writing the spatial links as
$e(A_j)$ and the temporal links as $e(u_j)w_j$, setting $A_j=0$ on
the tree and $u_j(o)=0$ at the origin. There are $N_b^2+1$ free
spatial triples and $N_b^2-1$ temporal triples per slice, giving
$6v_b$ real variables. Restrict each triple to the open ball
of radius $2\pi$, discarding only a Haar-null antipode. Write
$U_\Omega(z)$ for the reconstructed field and $\mc D_\Omega$ for
the points in this product with $U_\Omega(z)\in\mc U_b$ passing the
two cuts in every slice. Put
\[
 S_\Omega(z)=S_{*,k}(U_\Omega(z)),\quad
 V_\alpha(z)=\frac{\alpha\delta}{x}\sum_j P_{r_b}(e(A_j)),\qquad
 W(z)=-\sum_{a\ {\rm free\ triple}}\log\sinc^2(|a|/2).
\]
Here $P_{r_b}$ denotes the pin computed by the remaining
spatial plan. By \eqref{eq:rho-angles} we have the exact identity
\begin{equation}\label{eq:physical}
 I_{k,\alpha}=e^{kP_*}\int_G\int_{\mc D_\Omega}
     e^{-S_\Omega(z)-V_\alpha(z)-W(z)}\dd z\dd\Omega,\qquad
 P_*=C_1-2\ell N_b^2\log(16\pi^2).
\end{equation}
In particular there is no factor for choosing a conjugacy class
of $\Omega$. This also explains why dividing by the group volume
an extra time at the temporal seam would change the gap argument.

\Needspace{3.5\baselineskip}
\begin{lemma}[Two inclusions]\label[lemma]{lem:domain}
Uniformly in $\Omega$, with the maximum over free triples,
\[
 \{\|z\|_\infty\le x^{99/200}\}\subset\mc D_\Omega
 \subset\{\|z\|_\infty\le d_0\},\qquad
 d_0=4\pi N_b^4 x^\eta .
\]
\end{lemma}
\begin{proof}
For the first inclusion the plaquettes are products of at most four
small rotations after transporting across the seam. Their distances
are at most $4x^{99/200}=o(b^\eta)$. The remaining plan on a
constant identity input gives identity periods. Its derivative bound
gives a displacement at most $C R^C x^{99/200}=o(x^\eta)$.

For the reverse inclusion we first estimate how much the two
windings can have changed during the reductions beyond $b$.
The remaining
plan has only uniform steps. Set $\Delta=b^\eta$ and let $p$ be the
product of their pitches so far, starting at $p=1$. At count $N_b/p$
the plaquette bound is at most $p^3\Delta$. Indeed the one-step
filling estimate in \cref{sec:well} changes a blocked link from
the straight line by at most $C m^2p^3\Delta$ in round distance,
and increases the curvature bound by at most $m^3$. The smallness
needed for exact normalization holds since $N_b^3\Delta=o(1)$.
Straight segments concatenate around the old winding. Hence one
step changes it by at most
\[
 \frac{N_b}{pm}\,C m^2p^3\Delta=C N_b m p^2\Delta .
\]
Summing over the geometric list $p\le N_b/m$ costs at most
$C_m N_b^3\Delta$. The winding cuts therefore bound both original
root windings in round distance by $\pi x^\eta+C_m N_b^3\Delta$.
A spatial tree path closed by an edge has length at most $4N_b+1$.
Ordering its steps on the cover costs $O(N_b^2)$ plaquettes and
leaves bounded powers of the two windings. Thus every spatial
angle is at most $C_m N_b^3 x^\eta\le4\pi N_b^4x^\eta$ eventually.
Along each tree edge both spatial transports are one, so the mixed
plaquette bounds propagate the temporal root value in round
distance by at most $2N_b\Delta$ along the entire tree path. The
principal chart identifies these distances with angle norms.
\end{proof}

\subsection{Unwrapping the seam and the word estimate}\label{sec:words}
Put $O=\Ad\Omega$ on the imaginary quaternions, extending by the
identity on real scalars. Extend $Z=(A,u)$ periodically in space and
by $Z_{j+qn}=O^q Z_j$ in time. Indeed the change of frame by
$\Omega^q$ on layer $j+qn$, $0\le j<n$, removes $w$ from the
last edge of each period. It changes all angles in that period by
$O^q$. For reversed edges in this frame use the negative of the
forward angle. A rooted loop of \cref{sec:fiber} is closed on the cover itself,
so its product in this frame at a root in the original period is
the actual group product there. This applies even to a loop passing
through many translates of that period.

Let $\pi_X$ be the linear tree projection of \cref{sec:fiber} on the cover. Define
\begin{align}
 F_\Omega(z)&=b^{-1}\sum_{X\bmod\Lambda} F_{b,X}(Z,Z)
   =b^{-1}\sum_{X\bmod\Lambda}F_{b,X}(\pi_X Z,\pi_X Z),\label{eq:linear}\\
 Q_{\Omega,\alpha}(z)&=F_\Omega(z)+
         \frac{\alpha\delta}{2x}\sum_{j=0}^{n-1}|B_b A_j|^2,\label{eq:q}\\
 J_b(\Omega,\alpha)&=\int_{\R^{6v_b}}e^{-Q_{\Omega,\alpha}(z)}\dd z .
 \label{eq:jb}
\end{align}
Here $\Lambda$ denotes the periods, and $B_b$ is the linear period map
of $r_b$. The second equality of \eqref{eq:linear} uses that the
difference from $\pi_X$ is a gradient of at most polynomial growth,
annihilated by the absolutely summable cell form by \cref{cor:cells}.
All terms on the right converge absolutely. In particular the
field in this formula is extended with the twist \emph{before}
applying the form.

\Needspace{3.5\baselineskip}
\begin{lemma}[Uniform quadratic approximation]\label[lemma]{lem:half}
Write $O_j=\Ad w_j$ and $d_{\rm v}$ for the forward spatial
gradient on vertex triples. On the whole coordinate space,
\begin{equation}\label{eq:maxwell}
 \sum_j\big(\|\curl_s A_j\|^2+
   \|A_j+d_{\rm v}u_j-O_j A_{\tau j}\|^2\big)\le C b F_\Omega(z).
\end{equation}
Here $\curl_s$ is the unscaled spatial curl on the terminal
lattice. Uniformly on $\mc D_\Omega$ we have
\begin{equation}\label{eq:boxapprox}
           S_\Omega(z)+V_\alpha(z)+W(z)
                =Q_{\Omega,\alpha}(z)+o(1).
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:celltrace} to the bounded lifted field.
Summing over one period costs bounded multiplicity even at the
seam, since a common color rotation preserves each cell value.
The spatial and mixed faces give exactly the two squared norms in
\eqref{eq:maxwell}, up to the choice of orientation.

Consider one rooted loop from the definition of $\chi_X$, and
let $h$ be its length. In the frame on the cover the signed
angle at every occurrence has norm at most $d_0$. If $h d_0$ is
small, expansion of the exponentials followed by the logarithm
shows that the angle of the loop differs from the sum of the
signed angles by $O((h d_0)^2)$. The bound follows, for example,
by majorizing all terms of degree at least two by the exponential
series with argument $h d_0$. If $h d_0$ exceeds a fixed small
constant, use the uniform bound on the cutoff logarithm and the
triangle inequality on the sum. In both cases the two quantities
are $O(h d_0)$ and their difference is $O((h d_0)^2)$.
The sum is the corresponding entry of $\pi_X Z$.

In a bilinear term with two loop lengths bounded by $h$ the
replacement therefore costs at most $C(h d_0)^3$ times the
coefficient norm. Loop lengths grow at most linearly in the
largest slot distance. The exponential sum in \eqref{eq:cellnorm}
absorbs this third power. Equations \eqref{eq:terminalquad} and
\eqref{eq:linear} now give
\[
 |S_\Omega-F_\Omega|
 \le C_m v_b(b^{47/100}+d_0^3/b)
 \le C_m(R^6+R^{32})x^{47/100}=o(1).
\]
Notice that this bound includes loops visiting arbitrarily many
images of a time slice.

The pin has zero constant and linear terms. Its quadratic term
on a retained plane is $|B_b A_j|^2/2$. The derivative bounds on
the remaining plan and Taylor's formula bound the sum of the
remainders by $C_m n\delta R^{C_m}d_0^3/x=o(1)$, since
$3\eta-1=47/100$. Finally, $0\le W\le C v_b d_0^2=o(1)$ by the
small-angle expansion of $\sinc$. This proves \eqref{eq:boxapprox}.
\end{proof}

\Needspace{3.5\baselineskip}
\begin{proposition}[Relative comparison on the terminal space]\label[proposition]{prop:relative}
Uniformly in the stated parameters,
\begin{equation}\label{eq:relative}
 I_{k,\alpha}=e^{kP_*}\left(\int_G J_b(\Omega,\alpha)\dd\Omega\right)
                    \exp(o(1)).
\end{equation}
\end{proposition}
\begin{proof}
It remains to check that extending the Gaussian integral to the
whole space is harmless. We will show
\[
 \|z\|_2^2\le C_m N_b^6\sum_j\left(\|\curl_s A_j\|^2+
 \|A_j+d_{\rm v}u_j-O_j A_{\tau j}\|^2+|B_b A_j|^2\right).
\]
Let $Y$ be the orthogonal
projection of $A_j$ off the spatial gradients, and write
$Y=z_c/N_b+Y_f$ with $Y_f$ of mean zero. Use the Fourier estimate
and \cref{lem:winding} at count $N_b=32m^h$ with the remaining $h$
uniform steps. They give
\[
 \|Y_f\|\le (N_b/4)\|\curl_s A_j\|,\qquad
 |z_c|\le |B_b A_j|+\sqrt{32m}\,\|Y_f\| .
\]
To recover $A_j$ from $Y$ take the signed sums along the tree
loops, since they annihilate the removed gradient. Each row has
at most $4N_b+1$ occurrences and there are $3(N_b^2+1)$ free rows.
The operator norm is at most $C N_b^2$ by Cauchy--Schwarz, giving
\[
 \|A_j\|^2\le C_m\big(N_b^4|B_b A_j|^2+N_b^6\|\curl_s A_j\|^2\big).
\]
On spatial tree edges $A_j$ and $A_{\tau j}$ vanish, so the
mixed curl there is exactly the spatial difference $d_{\rm v}u_j$
of the temporal link angles. Sum along at most $2N_b$ tree edges from the zero
root and then over $N_b^2$ sites to obtain
$\|u_j\|^2\le 2N_b^3\|A_j+d_{\rm v}u_j-O_j A_{\tau j}\|^2$.

With \eqref{eq:maxwell}, $\delta\ge c/(mR^2)$ and $\alpha\ge1/2$,
the displayed bound gives $\|z\|_2^2\le C x R^{14} Q_{\Omega,\alpha}$.
Thus the Gaussian is positive definite, has covariance at most
$C x R^{14}I$, and lies outside the inner ball of \cref{lem:domain}
with probability at most
$C v_b\exp[-c_3 x^{-1/100}/R^{14}]=o(1)$ by the scalar normal
tail on the $6v_b$ coordinates. The Gibbs integrals are therefore
compared multiplicatively at every $\Omega$. The quadratic coefficients
vary continuously with $\Omega$ by uniform absolute summability of
the weighted words, so the positive finite Gaussian integral is a
measurable function of $\Omega$ (indeed continuous). Integrate the
uniform bounds and use \eqref{eq:physical}.
\end{proof}

\section{The Gaussian identity at a fixed temporal closure}\label{sec:layers}
The small fluctuations have left us with a finite Gaussian integral
$J_b(\Omega,\alpha)$ for each $\Omega$. Why not simply diagonalize
its quadratic form? The field at spacing $b$ has lost all modes
that average to zero. Their determinants enter the trace ratio.
It is easier to start with the microscopic Gaussian and integrate
these modes out, keeping track of the volume at each step.

There is one subtlety concerning the temporal boundary. Even in
a very small box the closing gauge transformation $\Omega$ need
not be close to one. Its adjoint action $O$ always has a fixed
axis. We will do the calculation at fixed $\Omega$, without
inverting $1-O$ or choosing an axis.

\subsection{Quotient coordinates and internal gradients}
For each listed spacing $r\le b$, let $N_r$ denote the spatial
count and let $n_r=n b/r$ be the number of time steps. Write
$v_r=n_r N_r^2$ and $\Lambda_r$ for the periods. In this section
all link variables are \emph{angles}. Boundary conditions are
ordinary in space, twisted by $O$ in time on every edge type.
Put $O_j=I$ except on the last step, where $O_j=O$, at each scale.
Let $\mc V_r$ be the real vector space of all such links. On it
consider the positive semidefinite action
\[
 \mc E_r(Z)=r^{-1}\sum_{X\bmod\Lambda_r} F_{r,X}(Z,Z).
\]
At the observation times add $\alpha\delta/(2x)$ times the sum of
squared linear periods obtained by the remaining spatial reductions
from that scale. Write $\mc B_r$ for this addition, so
$\mc E_b+\mc B_b=Q_{\Omega,\alpha}$ on the terminal tree section.

The redundant parameters at level $r$ act by
\begin{equation}\label{eq:red}
 (\phi_j(v),s_j),\qquad \phi_j(o)=0,\qquad
 (A_j,u_j)\longmapsto
 (A_j+d_{\rm v}\phi_j,\ u_j+O_j\phi_{\tau j}-\phi_j+s_j).
\end{equation}
Here $s_j$ is one color triple constant in space and $\tau$ is
successor at that scale. This action is free, since the spatial
differences first determine $\phi$ and the temporal root then
determines $s$. Each $F_{r,X}$ annihilates the added field. Indeed
on the cover the constant temporal additions are gradients of the
partial sums of the extended $s_j$, of at most linear growth, and
\cref{cor:cells} applies. The pin annihilates spatial gradients.
Use product coordinate volume on parameters and the spatial tree
and root-zero section $\mc Z_r$ as at the terminal scale. Ordinary
Lebesgue measure on $\mc V_r$ is the product of these two volumes.
In the reserved rows of the map from parameters and section to
$\mc V_r$, tree differences of based potentials have determinant
of magnitude one by ordering from the root, and root temporal
entries are the $s_j$. All other entries have identity derivative
in the section.

For a step $r\to r'=dr$ let $Q_r$ be the differential of the
\emph{full} exact blocking at identity, using the above parallel
frames. It is the average of the signed angle sums of the entire
paths including connectors. On the redundant parameters it sends
$\phi$ to its anchor values and the temporal constants to the sum
over each successive interval of $d$ fine steps. The first statement
is path telescoping. For the second, all temporal edges in a
coarse interval lie in one period with their initial vertices
in the chosen frame, even in the interval ending at the seam.
Thus $Q_r$ maps the redundant directions onto the coarse ones.
Since the pin uses no time offsets and its linear periods kill
spatial gradients, one has exactly
\begin{equation}\label{eq:pinpush}
                  \mc B_r=\mc B_{r'}\circ Q_r .
\end{equation}

\Needspace{3.5\baselineskip}
\begin{lemma}[Volume of the lost parameters]\label[lemma]{lem:lost}
In the kernel of this map of parameters the shifts
\eqref{eq:red} are precisely the gradients of fine vertex fields
zero on all coarse anchors. Furthermore fine parameter volume
factors into ordinary volume on those internal vertex values and
coarse parameter volume.
\end{lemma}
\begin{proof}
On an interval starting at $j_0$, replace its $d$ temporal constants
by their total and the $d-1$ partial sums $p_h=\sum_{i=0}^{h-1}
s_{j_0+i}$, $1\le h<d$. The absolute determinant is one.
Use $p_0=0$ and keep as the coarse based potentials the values
of $\phi_{j_0}$ on the anchors. For the kernel put
\[
 \psi_{j_0+h}(v)=\phi_{j_0+h}(v)+p_h,\qquad 0\le h<d .
\]
Then $\psi$ is zero at the retained vertices and its gradient gives
exactly the shifts since $p_d=0$ in the kernel. In the seam step
the endpoint value is $O\phi_0$, with no twisted partial sum to
add. Conversely read off $p_h$ at the root, take differences with
endpoints zero, and subtract these root values to recover $\phi$.
The change from nonroot values to their sums with the root value
is triangular of determinant one, also on the intermediate slices.
On retained slices the unkept values are simply free.

For the full splitting choose a linear section of coarse parameters
by extending coarse based values constantly over each half-open cell
and putting the temporal total on the final step of each interval.
Subtract this section first. The preceding kernel coordinates are
then changed only by translations depending on the coarse variables.
This proves the volume assertion.
\end{proof}

\subsection{The quotient Jacobian}
Use the reserved black stars and the forest of \cref{sec:fiber},
with one fixed
parity on the time cover. Let $y$ denote the free off-forest,
unreserved coordinates after subtracting the forest-fixed linear
reference of the output. The reference before forest fixing places
the output angle on crossings between adjacent half-open cells and
zero elsewhere. If a field changes by \eqref{eq:red}, its change
minus the change of this reference is an internal gradient.
For the spatial part of the parameter section in \cref{lem:lost}
the gradient is supported on crossings and is precisely the reference
of the coarse gradient. For the temporal part its last-step placement
is the reference of the coarse constants. The rest is in the kernel.
Thus the free $y$ are well defined on the quotient.

\Needspace{3.5\baselineskip}
\begin{lemma}[Jacobian on the actual quotient]\label[lemma]{lem:jac}
The map from $\mc Z_r$ to $\mc Z_{r'}\times\R^{6(v_r-v_{r'})}$
given by the coarse section representative of $Q_r Z$ and $y$
is a linear isomorphism. In volume integrals,
\begin{equation}\label{eq:jac}
 \dd Z_{\mc Z_r}
       = d^{24v_{r'}/2}\dd Z_{\mc Z_{r'}}\dd y .
\end{equation}
\end{lemma}
\begin{proof}
On the full space first separate internal gradients by the forest.
Tree differences have determinant of magnitude one in the internal
parameters and the remaining entries have identity derivatives.
When a lifted path crosses a seam, use a frame based at its anchor.
All individual frame changes are orthogonal. Alternatively, a
tree ordered from its root has one diagonal orthogonal block per
new vertex, so no seam changes the absolute determinant.

With forest fixed, solve the reserved links from the coarse outputs
holding the actual other links fixed. The stars are disjoint and
the determinant of each six by six map in one real color is
$d^{-8}$, by \eqref{eq:star}.
Indeed the two spatial differences have eigenvalues $1/d$, the
two spatial sums have eigenvalues $1,d^{-2}$, and the remaining
two diagonal entries are $d^{-2}$. This computation is in the
local frame at the black vertex. A consistent lift of its bounded
stencil exists even when an edge crosses the seam. Therefore there
are $v_{r'}/2$ identical absolute determinants $d^{-24}$. Subtract
the reference at fixed output, a shear. The free dimension is
$3(3v_r-(v_r-v_{r'})-3v_{r'})=6(v_r-v_{r'})$.

Finally split the output into coarse parameters and section. The
map just computed on the full space, in fine parameter and section
coordinates, has zero block from fine parameters to $(\mc Z_{r'},y)$.
Its block from the fine parameters to the coarse parameters and
the internal forest variables has determinant of magnitude one
by \cref{lem:lost} and the forest ordering. In coordinates of that
lemma the block fixes coarse parameters and adds to the internal
variables a linear function of coarse ones, up to the sign convention
for removing a tree potential. The complementary diagonal block
therefore has the full absolute determinant $d^{-24v_{r'}/2}$. This
proves bijectivity and \eqref{eq:jac} by finite-dimensional determinants,
without cancelling infinite volumes of noncompact fibers.
\end{proof}

\subsection{An exact stationary identity and its time-cover Hessian}
In this subsection $B$ denotes a coarse link field. Write
$Z=L B+U y$ in forest gauge for the inverse
chart at fixed full output $B$. Here $L,U$ stand for the two
finite-range linear maps at this step. They can be formed on the
cover first, since they use only the fixed forest, the star inverse,
and the reference. On one real color let $H$ be the Hessian in
$y$ of $r\mc E_r(LB+Uy)$. It is independent of $B$. Take the
spatial quotient by summing the spatial images, leaving time on
$\Z$. The entries are translation covariant by \emph{two} parent
layers because of the star parity. Group a pair of successive
parent layers into one time cell. There are
\begin{equation}\label{eq:layersizes}
 T_r=\frac{\ell b}{2r'},\qquad
 D_r=4(dN_r^2-N_{r'}^2)
\end{equation}
cells on the short circle and free entries per cell per color,
respectively. The count uses two parent layers, $2d$ child
layers and $2(v_r-v_{r'})$ variables per color in the full period.
In particular $3 k T_r D_r=6(v_r-v_{r'})$.

Write $H(p)$ for the real $D_r$-square block from column time $s+p$
to row time $s$. We suppress $r$ when no confusion results. The
following constants can all be fixed before selecting $x,N,k$.
\Needspace{3.5\baselineskip}
\begin{lemma}[Uniform symbol and the twisted minimum]\label[lemma]{lem:hessian}
For some $\lambda,M,h_-,h_+>0$,
\begin{align}
 H(-p)&=H(p)^{\mathsf T},\qquad
 \sup_a\sum_{b',p}e^{\lambda |p|}|H(p)_{a b'}|\le M,
       \label{eq:hrow}\\
 h_- I&\le \widehat H(\theta):=\sum_{p\in\Z} e^{\ii p\theta} H(p)
          \le h_+ I \qquad(\theta\in\R).\label{eq:hspec}
\end{align}
On $T=k T_r$ cells the three-color Hessian is
\begin{equation}\label{eq:image}
 H_T^O[(a,s),(b',s')]=
     \sum_{q\in\Z} H(s'-s+qT)_{a b'} O^q .
\end{equation}
It satisfies the same positive spectral bounds. For each fixed
coarse $B$ the minimum of $\mc E_r$ in the chart is exactly
$\mc E_{r'}(B)$, including the individual half-open cell assignments
after grouping.
\end{lemma}
\begin{proof}
The one-color Hessian is $U^{\mathsf T}$ times the Hessian of
the sum of the child forms times $U$. On the spatial and temporal
cover, the exponential row bound follows from \eqref{eq:cellnorm}.
Indeed, for an observed child edge sum over the possible roots
of a slot containing it. A root at distance $D$ costs $C e^{-\gamma D}$
before weakening the exponent, with a polynomial number of roots per
shell. Keep a smaller exponent on the separation of the two slots
by the triangle inequality. Multiplication by $U,U^{\mathsf T}$
has bounded range and bounded absolute row and column sums with
constants depending only on $m,c$. Spatial periodization preserves
this bound, and grouping time in pairs gives \eqref{eq:hrow}.
Symmetry follows from polarization. For finite spatial quotients
and arbitrary finitely supported free fields on the time cover
we have the lower bound
\[
 \|y\|_2^2\le C_m\sum_P |(\curl Uy)_P|^2
         \le C'_m \ip{y}{H y}.
\]
The first inequality is the zero-output loop filling of \cref{sec:local},
which uses the actual reserved-star constraints. For the second
one sum \eqref{eq:celltrace} over space modulo the periods
and over time. All sums converge, either by the row bounds or by
finite supports and positivity. The estimate applies to complex
vectors by taking real and imaginary parts. The upper bound is
Schur's estimate from \eqref{eq:hrow}. Test both bounds on
$y_s=e^{\ii s\theta}w$ for $-j\le s\le j$, zero elsewhere, and
divide by $2j+1$. The term of displacement $p$ has the additional
factor $(1-|p|/(2j+1))_+$, so dominated convergence proves
\eqref{eq:hspec} for every real $\theta$.

For a field with $y_{s+T}=O y_s$ the row action is \eqref{eq:image}
by substitution. It really is the Hessian of the sum of assigned
terms over one period. To differentiate such a sum at a fixed slot,
translate each occurrence of that slot to its chosen lift, moving
the root as well. The derivative of a translated input brings the
transpose of its rotation, exactly cancelled by expressing the
gradient in the translated frame. The other slot is then summed
over all its images. Absolute summability justifies regrouping.
In particular the index $q$ in \eqref{eq:image} carries $O^q$,
since the image at $s'+qT$ has that rotation. Diagonalize $O$ over $\C$.
For an eigenvalue $e^{\ii\theta_0}$ use the $T$ waves at frequencies
$(2\pi j+\theta_0)/T$, $0\le j<T$. They form an orthogonal basis
in that channel and their matrices are $\widehat H$ at these
frequencies, proving the bounds on the circle.

We detail why minimization on this quotient introduces no error.
On the full cover the free Hessian has the same gap on $\ell^2$
and the same exponential bound, by the preceding proof without
periodization. Its inverse has exponentially summable rows and
columns by conjugation with truncated exponential weights. For clarity, the change in operator norm is $O(\beta)$
for weight $\exp(\beta\min(\dist(\cdot,i),D))$ by Schur's test.
Choose $\beta$ with this error below $h_-/2$, apply the inverse
series, then send $D$ to infinity. Summing the resulting pointwise
exponential estimate at a smaller exponent uses only polynomial
growth of grid balls. Thus the stationary map
\[
 y_*(B)=-H^{-1}U^{\mathsf T}\big(\nabla^2(r\mc E_r)\big)L B
\]
is a local summable matrix on bounded lifted inputs, interpreting
the full-cover expression by its rows. It commutes with color
rotations and period translations. Acting on the twisted extension
it solves the actual finite equations by the same regrouping as
above. The gap proves that it gives the unique minimum in the chart.

For this map the grouped child value equals the assigned coarse
value at each root on periodically repeated data by \eqref{eq:group}. The forest and the use of the full paths only
change the gauge representative of that minimum. For arbitrary
bounded data on the cover choose larger and larger periodic repetitions
of boxes of the data, with periods multiple of the pattern and the
star parity. At each fixed slot their stationary fields converge
by the row estimate and have one common supremum bound. At a fixed
root the cell values converge by the absolute coefficient bound.
This proves the rooted identity on all bounded inputs, in particular
on the twisted extension. The change of prefactor is already
included in $\mc E_r,\mc E_{r'}$. Summing the identity over the
coarse period proves the last assertion.
\end{proof}

\subsection{The determinants of the eliminated modes}
Let $J_r$ be the integral of $\exp(-\mc E_r-\mc B_r)$ in the section
$\mc Z_r$, with $k,\Omega,\alpha$ suppressed. At $b$ it is
\eqref{eq:jb}. Apply \cref{lem:jac,lem:hessian} and
\eqref{eq:pinpush}. Translating the free coordinates by $y_*(B)$
does not change their measure. The remaining exponent in them is
$-\ip{y}{H_{kT_r}^O y}/(2r)$. Thus
\begin{align}
 J_r&=\mathcal G_r(k,O)J_{r'},\nonumber\\
 \mathcal G_r(k,O)
 &=\big(d^{24 N_{r'}^2}\big)^{kT_r}
   \frac{(2\pi r)^{3 k T_r D_r/2}}{\sqrt{\det H_{kT_r}^O}} .
 \label{eq:factor}
\end{align}
There are $N_{r'}^2$ black stars per two-layer cell. The identity
also proves integrability back to the microscopic lattice.
All factors are independent of the insertion strength.

\Needspace{3.5\baselineskip}
\begin{lemma}[One slope for the two lengths]\label[lemma]{lem:slope}
There exists $z_*$ depending on the list, $x,N$ and the short
length, independent of $k,\Omega,\alpha$, such that
\begin{equation}\label{eq:slope}
 \left|\log\prod_{r<b}\mathcal G_r(k,O)-k z_*\right|\le C x.
\end{equation}
\end{lemma}
\begin{proof}
Here is a direct determinant proof. For a fixed step
$\widehat H(\theta)$ is analytic in a strip by \eqref{eq:hrow}.
In a smaller strip its norm difference from the value on the real
axis is at most $C|\Im\theta|$ by the same bound on rows and
columns. The symbol $U=I-\widehat H/h_+$ has norm at most
$1-h_-/(2h_+)$ there by \eqref{eq:hspec}. Thus
\[
 f(\theta)=D_r\log h_+-\sum_{j\ge1}\frac{\Tr U(\theta)^j}{j}
\]
is analytic, $2\pi$-periodic and bounded by $C D_r$. It equals
$\log\det\widehat H$ on the real axis. Its Fourier coefficients are
bounded by $C D_r e^{-\beta |j|}$ by shifting the integration line
a fixed distance inside the strip. Averaging at the $T$ frequencies
in one color channel retains the constant coefficient and multiples
of $T$ with unit phases. By \eqref{eq:image}
\[
 |\log\det H_T^O-3T f_0|\le C T D_r e^{-\beta T},\qquad
 f_0=(2\pi)^{-1}\int_0^{2\pi} f(\theta)\dd\theta.
\]
Use $3T f_0$ in \eqref{eq:factor} and sum the resulting logs for
$k=1$ to define $z_*$. The factors containing $\log r$ are exactly proportional to
$k$. They require no uniform bound on $|\log r|$.

Number steps backwards, $i=0$ for the step ending at $b$.
Then $b/r'\ge m^i$ and
\[
 T_r\ge \frac{t_*}{2c}R^2 m^i\ge R^2+i,\qquad
 3T_r D_r\le C_m T_r^3 .
\]
Indeed $N_r\le x/r=d x/r'$ and $T_r=t x/(2c r')$.
The sum of the errors at $k=1,2$ is at most
$C\sum_{i\ge0}\exp[-\beta(R^2+i)/2]=O(x)$, since $R=\log(1/x)$.
No bound on the number of microscopic reductions is used.
\end{proof}

\subsection{The microscopic integral at fixed closure}\label{sec:micro}

We can now identify the Gaussian on the finest lattice. Use the
transverse space $\mc S$, projector $P$, dimensions $s,\nu$, map
$B$ of linear periods and frequencies $\omega_i$ of $W_0$ from
\cref{sec:linearperiod}. For $v>0$ define
\[
 C_v=\prod_{i=1}^s
   \left(\frac{\omega_i}{2\pi\sinh(v\omega_i)}\right)^{1/2},
 \qquad
 L_v(y,y')=\sum_i
  \frac{\omega_i\{\cosh(v\omega_i)(y_i^2+(y_i')^2)-2y_i y_i'\}}
       {2\sinh(v\omega_i)} .
\]
The ratios $\omega_i/\sinh(v\omega_i)$ are $1/v$ at zero. The
kernel $K_v=C_v e^{-L_v}$ is the free oscillator transfer on
$\mc S$, with the particle kernel in each zero mode. The desired
amplitude and sampled Gaussian trace are
\begin{align}
 \mathcal A_n(\Omega,\alpha)&=
 \int_{\mc S^n}\prod_{j=0}^{n-1}
 \left[e^{-\alpha\delta |B y_j|^2/2}
       K_\delta(y_j,y_{j+1})\dd y_j\right],
       \quad y_n=O y_0,\label{eq:amplitude}\\
 Z_n^{\rm G}(\alpha)&=\int_G\mathcal A_n(\Omega,\alpha)\dd\Omega .
 \label{eq:gaussian}
\end{align}
The closure acts in the chosen basis of $\mc S$. Invariance of
$|By|^2$ allows the pin to be split equally between the two
adjacent intervals also at $j=0$. In particular these
integrals depend on the actual microscopic frequencies. They will
enter our comparison before any limit in the mesh is taken.

We explain the normalization of the transfer kernel. In a single
mode of frequency $\omega>0$ the diagonal and off-diagonal
coefficients of the quadratic exponent are
$a_v=\omega\coth(v\omega)$ and $b_v=\omega/\sinh(v\omega)$,
so the exponent is
$\tfrac12(a_v y^2+a_v y'^2-2b_v yy')$. Integrating a shared
endpoint between intervals $v$ and $w$ gives the new coefficients
\[
 a_v-\frac{b_v^2}{a_v+a_w}
    =a_w-\frac{b_w^2}{a_v+a_w}=a_{v+w},
 \qquad \frac{b_v b_w}{a_v+a_w}=b_{v+w}.
\]
The same denominator gives the factor
$\sqrt{b_{v+w}/(2\pi)}$ in the integral. The limits at $\omega=0$
are ordinary free propagation, with $a_v=b_v=1/v$.
Thus $K_v K_w=K_{v+w}$, including in the six flat directions.

\Needspace{3.5\baselineskip}
\begin{proposition}[Exact fixed-closure identity]\label[proposition]{prop:fixed}
Define
\[
 c_a=(2\pi ca)^{\nu/2}\,x^{s/2}/C_\sigma,
 \qquad M_*=-\ell K\log c_a .
\]
For every $\Omega$,
\begin{equation}\label{eq:fixed}
 \mathcal A_n(\Omega,\alpha)=
 e^{k M_*}\left(\prod_{r<b}\mathcal G_r(k,O)\right)
 J_b(\Omega,\alpha).
\end{equation}
\end{proposition}
\begin{proof}
At the microscopic scale use variables $A_j=T_0 z_j$ and
$u_j(o)=0$ in the quotient. Put $A_j=Y_j+D_o\phi_j$ with
$Y_j=P A_j$. The square matrix $[T_0,D_o]$ has absolute determinant
one by elimination on the spatial tree. In orthonormal coordinates
on $\mc S\oplus\operatorname{ran}D_o$ it is block triangular, with
lower right block of absolute determinant
$\Delta_o=\sqrt{\det D_o^{\mathsf T}D_o}$. Therefore
\[
 |\det(P T_0)|=\Delta_o^{-1},\qquad
 \dd z_j=\Delta_o\,\dd Y_j .
\]
Use \eqref{eq:red} to remove the $D_o\phi_j$, translating the
temporal variables to $\tilde u_j=u_j-O_j\phi_{\tau j}+\phi_j$.
The root stays zero and the triangular translation costs one.
The pin is unchanged. At microscopic times the spatial part of
$Q_r$ is exactly the full spatial linear blocking on that time
slice, so its composition with the remaining periods is $B$.

In physical time the dimensionful one-interval minimum in $\mc E_a$
is the minimum of
\begin{equation}\label{eq:microaction}
 \frac12\int_0^{ca}
 \left(\left|\dot Y-D_o\tilde u_j/(ca)\right|^2+
                            a^{-2}|d_s Y|^2\right)\dd\tau
\end{equation}
from $Y_j$ to $O_jY_{\tau j}$. This follows from the microscopic
quadratic assignment in \cref{sec:base}, with the integrated temporal angle
redistributed at constant speed. Both endpoints are transverse.
The gradient path component has zero endpoints, hence zero integrated
cross term against the constant $D_o\tilde u_j/(ca)$. Its minimum
is attained at zero. The longitudinal cost is
$|D_o\tilde u_j|^2/(2ca)$ and integration contributes
$(2\pi ca)^{\nu/2}/\Delta_o$. In particular the tree determinant
cancels \emph{on every slice}, uniformly in the closure.

Set $\tau=xv$, $Y=\sqrt x\, y$. The transverse integral becomes
$\tfrac12\int_0^\sigma (|y'|^2+|W_0 y|^2)\dd v$, whose minimum
is $L_\sigma$ by solving $y_i''=\omega_i^2 y_i$ and evaluating
the endpoint term. At $\omega_i=0$ use the straight segment.
The volume contributes $x^{s/2}$ and writing $e^{-L_\sigma}$
as $K_\sigma/C_\sigma$ gives the remaining factors of $c_a$.
On retained planes $\alpha\delta|B Y_j|^2/(2x)$ becomes the
pin of \eqref{eq:amplitude}. Composing the $K$ consecutive
kernels in each interval gives $K_\delta$, by completing the
square for each mode, including convolution of ordinary Gaussians
when $\omega_i=0$. This calculation
uses only nonnegative kernels. Thus $J_a=c_a^{nK}\mathcal A_n$.
Combine this equality with \eqref{eq:factor} at every step.
\end{proof}

\Needspace{3.5\baselineskip}
\begin{corollary}[Common normalization of the three traces]\label[corollary]{cor:match}
Equation \eqref{eq:matching} holds with $A=(P_*-M_*-z_*)/t$.
\end{corollary}
\begin{proof}
By \eqref{eq:slope} and \eqref{eq:fixed} we may write
\[
 J_b(\Omega,\alpha)
   =e^{-k(M_*+z_*)+O(x)}\mathcal A_n(\Omega,\alpha),
\]
with an error uniform in the closure. All the factors are
positive, so the two bounds may be integrated against Haar
probability. Now \eqref{eq:relative} and \eqref{eq:boxdiscard}
give the first line of \eqref{eq:matching}. The second was proved
when we bounded the cost of restricting the integral. The
coefficient $A$ is independent of $\alpha$ and $k$, even though
each of its three terms can depend strongly on the microscopic
spacing.
\end{proof}

\section{From three sampled traces to the gap}\label{sec:shrink}

We have reduced the interacting problem to a sampled Gaussian
with $3(N^2+1)$ degrees of freedom on a spatial slice. It is
tempting to let the sampling interval $\delta$ tend to zero
at once. But $\delta$ times the largest frequency need not be
small. Instead we shall compute the sampled frequencies. The
corresponding ground energy may be large, but it is the same
at both time lengths.

\subsection{The frequencies seen at the observation times}

Use the notation of \cref{sec:linearperiod,sec:micro}. The
frequencies of $W_0$ are $\omega_i$, including six zeros.
We write $\alpha$ for the strength of the insertions.

\Needspace{3.5\baselineskip}
\begin{lemma}[Two uniform sampled bounds]\label[lemma]{lem:mesh}
Put
\[
 D_\delta^2=\frac{\sinh(\delta W_0)}{W_0},\qquad
 A_\delta=\cosh(\delta W_0)+
          \tfrac{\alpha\delta}{2}D_\delta B^*B D_\delta ,
 \qquad
 \lambda_i=\delta^{-1}\operatorname{arcosh} a_i ,
\]
where $D_\delta$ is the positive square root, $D_\delta^2=\delta I$
on the kernel, and $a_i$ are the eigenvalues of $A_\delta$.
Write $E_\delta(\alpha)=\tfrac12\sum_i\lambda_i$ and
$e_f=\tfrac12\Tr W_0$. For $0<\delta\le1$ and $1/2\le\alpha\le1$
there exist constants $\gamma>0,C$ depending only on $m$ such that
\[
 \min_i\lambda_i\ge\gamma,\qquad
 e_f\le E_\delta(\alpha)\le e_f+C .
\]
If $96m\delta^2\le1$ we can take $\gamma=2/5$. In that case
for $n\delta\ge t_*=40$ one has
\begin{equation}\label{eq:meshlog}
 |\log Z_n^{\rm G}(\alpha)+n\delta E_\delta(\alpha)|
 \le \log(11/10).
\end{equation}
\end{lemma}
\begin{proof}
First observe that
\[
 A_\delta-I=\tfrac\delta2 D_\delta
    \left(\tfrac{2W_0}{\delta}\tanh(\delta W_0/2)
                     +\alpha B^*B\right)D_\delta .
\]
On a positive frequency $\omega\ge4$ the first operator in
parentheses is at least $8\tanh(2)$ since $\tanh(v)/v$ decreases
for $v>0$. For $Y=z/N+Y_f$ in the orthogonal splitting one has
$|z|\le |B Y|+\|B\|\|Y_f\|$. Consequently the parentheses dominate
$c_m I$ and $D_\delta^2\ge\delta I$. Since
$\cosh(\gamma\delta)-1\le\delta^2(\cosh\gamma-1)$ for
$\delta\le1$, a sufficiently small $\gamma$ works.

We can get the explicit floor without losing powers of $N$.
Write $B_f$ for $B$ on the nonconstant transverse subspace, and on
that subspace put $W=W_0$ and $D=(2W/\delta)\tanh(\delta W/2)$.
Then
\[
 D^{-1}\le W^{-2}+\tfrac\delta2 W^{-1}
\]
by $\coth u=1+2/(e^{2u}-1)\le 1+1/u$. From \cref{lem:winding}
and its proof, $\|B_f W^{-1}\|^2\le1/6$ and $\|B_f\|^2\le32m$.
Thus
\[
 \|B_f D^{-1/2}\|^2\le
 \tfrac16+\tfrac\delta2\sqrt{32m/6}\le\tfrac13,\qquad
 \|D^{-1}\|\le \tfrac1{16}+\tfrac{\delta}8\le\tfrac3{16}
\]
when $96m\delta^2\le1$. For the middle term in the first bound
use $\|B_f W^{-1} B_f^*\|\le\|B_f W^{-1}\|\|B_f\|$.
Since $z=BY-B_fY_f$,
\[
 \|Y\|^2\le 2|BY|^2+(\tfrac23+\tfrac3{16})\ip{Y_f}{D Y_f}
 \le 4\left(\alpha|BY|^2+\ip{Y_f}{D Y_f}\right).
\]
Hence $A_\delta-I\ge\delta^2 I/8$. This implies $\lambda_i\ge2/5$
because $\cosh(2/5)-1<1/8$, as is seen from its positive series.

Order both spectra increasingly. By min--max
$\lambda_i\ge\omega_i$ and the lower energy bound follows.
For the upper bound increase $A_\delta$ by
$(\cosh\delta-1)P_0$, where $P_0$ is the constant projection.
Concavity and monotonicity of $\operatorname{arcosh}$ on $[1,\infty)$
give an upper bound on its trace by summing the function on the
diagonal of this increased matrix in the free eigenbasis. Indeed
each diagonal is a convex combination of the eigenvalues and
the coefficients sum to one down every column as well. Take
the tangent at $\cosh(\delta\omega_i')$ where $\omega_i'=\omega_i$
for $\omega_i>0$ and $1$ otherwise. Its derivative equals
$1/\sinh(\delta\omega_i')$. Dividing by $2\delta$ gives
\[
 E_\delta(\alpha)\le e_f+3+
 \frac{\alpha}{4}\sum_i |B e_i|^2
 \begin{cases}
    1/\omega_i,&\omega_i>0,\\
    \delta/\sinh\delta,&\omega_i=0,
 \end{cases}
 \le e_f+3+\tfrac14\operatorname{Tr}(B^*B).
\]
The last trace is at most $6\|B\|^2$. The use of the free eigenbasis has kept the large entries
of $D_\delta$ paired with small derivatives of the inverse
hyperbolic cosine.

For the partition function symmetrize the pin in
\eqref{eq:amplitude} and set $y_j=D_\delta z_j$ on each slice.
The determinant cancels the free widths, leaving coefficient
$(2\pi)^{-s/2}$ per slice. The pair exponent, before its negative
sign, is
\[
 \tfrac12\left(z_j^T A_\delta z_j+
 z_{j+1}^T A_\delta z_{j+1}-2 z_j^T z_{j+1}\right).
\]
Both $D_\delta$ and $A_\delta$ commute with $O$. In a common
frequency space of dimension $d_\lambda$ the kernel is Mehler
with frequency $w=\sinh(\delta\lambda)>0$ and time parameter
$\delta\lambda/w$. After $n$ steps the hyperbolic argument is
$n\delta\lambda$. For the rotation $O_\lambda$ on this space,
integrating with last argument $O_\lambda z_0$ gives
\[
 \frac{\exp(-n\delta\lambda d_\lambda/2)}
      {\det(I-e^{-n\delta\lambda}O_\lambda)} .
\]
In detail, Gaussian integration cancels the factors
$w/\sinh(n\delta\lambda)$ and gives the inverse square root of
the determinant of $2\cosh(n\delta\lambda)I-O_\lambda-O_\lambda^T$.
Factor this matrix as $e^{n\delta\lambda}(I-r O_\lambda)^T
(I-r O_\lambda)$, $r=e^{-n\delta\lambda}$. The determinant of
$I-rO_\lambda$ is positive by continuity from $r=0$.
Its log has absolute value at most $-d_\lambda\log(1-r)$.

Consequently the error in the log of every twisted integral and
in the log of their Haar average is bounded for $u=n\delta$ by
\[
 -6\log(1-e^{-u\gamma})
 -3\sum_{j\in\Z^2\setminus\{0\}}\log(1-e^{-4u|j|}).
\]
Use the floor on the first six sorted eigenvalues and the
free lower bounds on all others. For the small mesh use $\gamma=2/5$. At time one the sum of the
corresponding exponentials is at most
$6+24\sum_{j\ge1} j e^{-4j}$ by counting square shells. This is
less than
\[
 C_{\rm heat}=512\sum_{j\ge0}(j+1)^2e^{-j}
              =512\,\frac{1+e^{-1}}{(1-e^{-1})^3}<4096.
\]
For each frequency lower bound $w\ge2/5$ use
\[
 -\log(1-e^{-u w})\le
 \frac{e^{-(u-1)2/5}}{1-e^{-2/5}}\,e^{-w}.
\]
Multiplying by the heat sum bounds the log error for
$u\ge40$ by $4\cdot4096(2/5)^{15}<1/16$, since
$e>5/2$ and $1-e^{-2/5}>1/4$. As $e^{1/16}\le16/15<11/10$,
this proves \eqref{eq:meshlog}.
\end{proof}

\subsection{A single slice under the tilted physical law}
We next estimate the error in inserting the pin at discrete
times. For this subsection and the next write $P=P_N/x$ for the
potential, distinct from the linear projection in
\cref{sec:linearperiod}. A direct bound on the supremum of
$|\nabla P|$ would cost powers of the number of links. We only
need to bound an average at one observation time.

\Needspace{3.5\baselineskip}
\begin{lemma}\label[lemma]{lem:force}
On a microscopic spatial slice let $E_r$ denote the event that some
spatial plaquette after exact averaging to level $r\le b$ has
distance greater than $r^\eta$ from the identity. In the angular
metric, pointwise on the configuration space,
\begin{equation}\label{eq:exgradient}
 x|\nabla P|^2\le C_m P+
             \frac{C_m}{x}\sum_{r\le b}(x/r)^{C_m}\one_{E_r}.
\end{equation}
\end{lemma}
\begin{proof}
Use the Euclidean norm of link velocities modulo infinitesimal
gauges, that is, the infimum of their norm over representatives.
At a regular step of pitch $d$ all words in one average are within
$C_m r^\eta$ of its normalized mean link $U$ by filling. In
left angular components the variation of a product is the sum
of the variations of its letters transported by the preceding
partial products. Here our velocity convention is $\dot U U^{-1}$,
in the orthonormal Lie algebra basis. For a detour $C_v(s)D(s)C_w(s)^{-1}=U_s$, its
velocity has the form
\[
      c_v(s)+\Ad_{C_v(s)}d(s)-\Ad_{U_s}c_w(s),
\]
where $c_v,c_w$ are connector velocities and $d(s)$ is the
velocity of the straight part. The differential of normalization
is tangent projection divided by the length of the mean. Expressed
in the frame at $U$, the differential of the normalized average
therefore differs from the average of these velocities by at most
$C_m r^\eta$ times the norm of the velocities on that stencil.
The same estimate permits us to replace $\Ad_{U_s}$ by $\Ad_U$.

The connector terms now average to $\bar c_v-\Ad_U\bar c_w$,
an output gauge velocity since the outgoing connector distribution
is the same for every edge at the anchor. The errors have operator
norm at most $C_m r^\eta$ since stencils overlap a bounded number
of times. For the remaining straight terms the rotations are
isometries. Their norms are bounded by the scalar nonnegative
matrix of averaging weights. On a uniform step its row sum is
$d$. Its column sum is $1/d$, since for each longitudinal offset
the shifted segments tile a row and the transverse translates of
the tent sum to $1/d$. The product of the sums is one, so
Cauchy--Schwarz gives operator norm at most one. For the single
unequal step both sums are bounded in terms of $m$. Equivariance
allows us to minimize over input representatives. We obtain a
bound $1+C_m r^\eta$ on the quotient at a uniform step, and $C_m$
at the first step.

Before a first failure the product of these bounds is bounded since
$\sum_{r\le b}r^\eta\le C b^\eta$. If there is no failure, curvatures
at the remaining $O_m(1+\log R)$ inputs stay at most $C R^C b^\eta$.
Indeed a sufficiently small input bound is multiplied at most by
$C_m$ by a local filling and normalization, and the proposed upper
bound tends to zero. Their sum also tends to zero. Apply the
quotient bound through the end. At the final bounded lattice
the differential of the squared distances costs at most
$C_m\sqrt{P_N}$, and kills the simultaneous conjugation directions.
If the first failure is at $r$, the subsequent scalar function is
still gauge invariant and its full derivative costs at most a
fixed constant per remaining step times a bounded terminal derivative,
because the smoothed links stay in the closed unit ball.
There are $O_m(1+\log(x/r))$ remaining steps, and the preceding
bounded product acts on the quotient. This gives the other term
in \eqref{eq:exgradient} after squaring and rescaling. This proof
uses no smoothness of exact blocking at a zero average on a failed
step.
\end{proof}

\subsection{Refining just the longer trace}
Write $Z(\beta)=\Tr_{\phys} e^{-\beta\LL_{x,1}}$ and take $\beta=2t$ for now.
At refinement $j$ use $2^{j+1}\ell$ observations with mesh
$\delta_j=2^{-j}\delta$. Write $L_j(\alpha)$ for the log of
\eqref{eq:sample} with these parameters and let $\E_{j,\alpha}$
be expectation at one marked observation in its normalized ring.
For any $j$ and $\alpha\ge0$,
\begin{equation}\label{eq:double}
 0\le L_j(\alpha)-L_{j+1}(\alpha)\le
 \frac{\beta\alpha^2\delta_j^2}{16}\,
        \E_{j,\alpha}\big[x|\nabla P|^2\big].
\end{equation}
We give the argument because its direction matters. Only the
longer trace will require the upper bound on the loss.
Work on the physical space and put $H=\LL_{x,0}$, $d=\delta_j$,
$l=\beta/d$, $M_d=e^{-d\alpha P/2}$. At fixed $N,x$ the multiplier is
bounded $C^4$, $H\ge0$ and the heat operator is trace class at all
positive times. For $0\le s\le d$ write
\[
 F(s)=\Tr[(M_d e^{-sH}M_d e^{-(d-s)H})^l]
 =\|e^{-sH/2}M_d e^{-(d-s)H/2}\|_{2l}^{2l},
\]
using the Schatten norm and cyclicity. It is positive and symmetric
under $s\mapsto d-s$. Its logarithm is convex. In finite spectral
compressions of the operator inside the norm, the complex parameter
$s+\ii t$ contributes left and right unitary factors. Apply the
scalar three-lines inequality between any two vertical lines
against a norm-one dual functional attaining the norm at the
desired intermediate real point. This gives log convexity there.
The finite compressions converge in the indicated norm by the
heat factor of positive length, including at both endpoints.
Pass to the limit. Thus $0\le\log F(0)-\log F(d/2)
\le-(d/2)F'(0+)/F(0)$.

Let $T=e^{-dH}$. The right derivative under the trace is legitimate.
In fact $HM_d(H+1)^{-1}$ is bounded by the product rule since
$\|\nabla f\|^2\le(2/x)\ip f{Hf}$ and the multiplier has bounded
first two derivatives. Hence $HM_d T$ is trace class. For any $C$
with $C,HC$ trace class and range in the operator domain,
$(e^{-sH}-I)C/s\to-HC$ in trace norm by averaging $-e^{-vH}HC$
over $0\le v\le s$ and approximating $HC$ by finite rank operators.
The other heat factor differentiates in trace norm at positive
time by its spectral series. Splitting the product difference
with $M_dT$ held fixed in the first term proves the claim.
Differentiation and cyclicity now give
\[
 F'(0+)=-\tfrac l2\Tr\big([M_d,[H,M_d]]\,T(M_d^2 T)^{l-1}\big).
\]
Indeed the traces with $H M_d^2$ and $M_d^2 H$ in the commutator
expansion coincide. Move the initial $H$ in $H(M_d^2T)^l$ to
the end by taking diagonals in the $H$ eigenbasis. Both products
are trace class. Commute $H$ through $T$ and rotate the last factor
cyclically. The product rule gives the bounded multiplication
$[M_d,[H,M_d]]=x|\nabla M_d|^2=x d^2\alpha^2 M_d^2|\nabla P|^2/4$.
Consequently the tangent bound is exactly \eqref{eq:double} since
$F(0)$ and $F(d/2)$ are the two successive traces.

At fixed $N,x$, $L_j(1)\to\log Z(\beta)$. To see this, put the
commuting gauge average at closure. Conditional
on endpoints the heat bridges for the kinetic term have continuous
paths. Keep the bare potential weight throughout and pass to the
limit in the Riemann sums for $P$. All weights are bounded by one
under the finite free loop measure with that gauge closure, so
dominated convergence and the bridge formula give the trace.
The same monotonicity and limit hold for the short trace.

Let $D_j=L_0(1)-L_j(1)$, and first suppose $D_j\le1$. Convexity
of $L_j$ in $\alpha$, differentiation of the bounded insertions and
cyclic symmetry imply
\begin{align*}
 \tfrac{\beta}2\E_{j,1}P
 &\le L_j(1/2)-L_j(1)
 \le L_0(1/2)-L_0(1)+D_j \\
 &\le \beta\big(E_\delta(1)-E_\delta(1/2)\big)
                +2\log(11/10)+o(1)+D_j\le C_{m,t_*}.
\end{align*}
The common $A$ of \cref{cor:match} cancels between strengths.
In the unpinned measure the marked slice has the same distribution
at every refinement by the heat semigroup law. It agrees with a
spatial slice of the long unpinned history in \eqref{eq:ring},
by taking that slice as origin. The absence of time offsets gives
the same spatial blocking on this slice at every retained scale.
Thus $\Prob_{\rm bare}(E_r)\le C(x/r)^2\exp(-c_1 r^{-\kappa})$.
The extra nonnegative pin costs can only decrease an unnormalized
integral, and the worst ratio of normalizations is
$\exp(C R^7+D_j)$ by \eqref{eq:matching}. Consequently the expectation
of the second term of \eqref{eq:exgradient} is at most
\[
 \frac{C_m}{x}e^{C R^7+1}
 \sum_{r\le b}(x/r)^{C_m+2}e^{-c_1 r^{-\kappa}}=o(1).
\]
To check uniformity, $r^{-1}\ge b^{-1}$ and the fixed powers
of $r^{-1}$ can be absorbed in half of the exponential. The remaining
terms are summable with total at most $C\exp(-c_2 b^{-\kappa})$
since $r^{-\kappa}$ grows by a factor at least $m^\kappa$ going
backwards. Finally $b^{-\kappa}\ge e^{\kappa R}R^{2\kappa}$. No
union over the increasing number of insertions is taken.

By \eqref{eq:double}, $D_{j+1}-D_j\le C_{m,t_*}\delta^2 4^{-j}$
as long as $D_j\le1$. Choose $x$ so the infinite sum is below one.
Induction from $D_0=0$ and then the trace limit give the pair of
one-sided estimates
\[
 \log Z(2t)\ge\log Z_{2\ell}(1)-O(\delta^2),\qquad
 \log Z(t)\le\log Z_\ell(1).
\]
The second inequality requires no short-time half-strength comparison.

\subsection{Completion of the path argument}

\Needspace{3.5\baselineskip}
\begin{proposition}[The fully pinned gap at small volume]\label[proposition]{prop:weak}
For the chosen $m$ there is $x_*>0$ independent of $N$ such that
\[
 \gap\LL_{x,1}\big|_{\phys}\ \ge\ \frac{\log 2}{41}>\frac1{60}
 \qquad (0<x\le x_*,\ N\ge4\text{ even}).
\]
The numerical bound is in the units of $\LL$. The threshold $x_*$
is not evaluated numerically.
\end{proposition}
\begin{proof}
Here $E_0$ denotes the ground energy of $\LL_{x,1}$. For
counts in \eqref{eq:count} take $x$ small enough that each
logarithmic error in the first line of \eqref{eq:matching} is
at most $1/100$ in absolute value and the cost of refining the
longer trace is at most $1/20$. Use \eqref{eq:meshlog} at the
same mesh for both sampled traces. Both $A$ and $E_\delta(1)$
drop out of the ratio, giving
\[
 1+e^{-t\gap\LL_{x,1}}
 \le e^{t E_0}Z(t)
 \le \frac{Z(t)^2}{Z(2t)}
 \le (11/10)^3 e^{2/25}<3/2 .
\]
Indeed $2/25=3/100+1/20$ and $e^{2/25}\le25/23$.
The middle inequality follows by summing
$e^{-2t(E_i-E_0)}\le e^{-t(E_i-E_0)}$. Thus the gap is at least
$\log(2)/(t_*+1)$. For the rational comparison use
$\log 2=2\operatorname{arctanh}(1/3)>2(1/3+1/81)>41/60$.

For $N<m^2R^2$ we have \eqref{eq:smallcount}. Reduce $x_*(m)$
to satisfy both smallness requirements. Equality in the count
threshold belongs to the trace comparison, so all even $N\ge4$
are covered.
\end{proof}

\begin{proof}[Proof of \cref{thm:path}]
Take $a_*=\min\{x_*(m),X\}>0$. By \cref{cor:tilt} there is
$g_*>0$ such that $\gap\LL_{x,u}/x\ge g_*$ for
$a_*\le x\le X$ and $0\le u\le1$. Consequently
\[
         \gamma(m,X)=\min\{\log(2)/41,\ a_*g_*\}>0
\]
works on both segments, by \cref{prop:weak} on the rest of the
pinned segment. The lower bounds on $m$ came from the local
integration, the reflection estimates and the single-well
comparison. In each case $c$ and then $m$ can be fixed before
the box sizes. The dependence on $X$ in the compact-interval
proof enters through the two stopping scales and the resulting
comparison constants.
\end{proof}

\section{Preparing a wave function in spin registers}\label{sec:prep}

We turn to \cref{thm:circuit}. There are two quite different
accuracy requirements. Suppose for a moment that a candidate
state has probability at least $1/2$ of giving the ground energy
in a measurement at the target. Then $r$ independent copies
miss the ground state with probability at most $2^{-r}$. It is
enough to simulate the preparation path to modest accuracy if
we can subsequently compare energies very reliably. We use this
observation to keep all the high precision Hamiltonian simulation
at the endpoint, where the pin has disappeared.

The construction has three steps.
\begin{enumerate}
\item Prepare an approximation to the oscillator wave function
of \cref{sec:well} at a small positive $x_i$. This involves
correlated Gaussian amplitudes, a change to the spin basis on
each link, and multiplication along a spatial tree.
\item Evolve along the two segments of \cref{fig:path} in a
finite spin space. We will bound the error in the state, including
any leakage from that space.
\item Estimate the energies of independently prepared registers
at the common endpoint. Output the register with the lowest
median estimate. The proof in \cref{sec:precision} includes the
effect of discarding the estimates.
\end{enumerate}

Take an integer $p\ge3$, set $e_p=2^{-p}$, and work at size
$S=100(N+p+1+S_X)$ for a fixed nonnegative integer $S_X$.
At first we give estimates for sufficiently large $S$, uniformly
for $N,p\le S$. The choice of the padding $S_X$ is explained in
\cref{sec:finite}. Use
\begin{equation}\label{eq:schedules}
 x_i=\frac{X}{1+X}S^{-128},\qquad J_0=S^{140},\qquad J=S^{236}.
\end{equation}
Here $J_0$ is the spin cutoff before applying the tree words
and $J$ the cutoff during evolution. We have
$N^{15} x_i^{1/4}\le S^{-17}$, so \eqref{eq:independentwell}
is applicable. The exponents provide slack for several independent
approximations. They are large even for very modest lattices.

There is no need to know how large a ratio $m$ suffices for
\cref{thm:path}. Try every power of two $d$ in $[2,S]$, using
$d$ in place of $m$ in \cref{sec:average,sec:pin}. Fix one $m$
for which the proofs of \cref{thm:path} and \eqref{eq:independentwell}
apply. We call $d=m$ the good candidate. Only its path needs to
have the proven gap. Every candidate ends at $XH_{N,X}$, so all
of them can enter the same selection procedure.

\subsection{Elementary gates and numerical precision}\label{sec:compile}
Take a fixed finite gate set with reversible Boolean gates, swaps,
Hadamard, a fixed sufficiently fine inverse-closed net of one-qubit
special unitaries and their controlled versions. We can take the net
with algebraic entries, for instance normalized nonzero integer
four-vectors in a sufficiently large fixed box, viewed as unit
quaternions. Rounding the components of a large fixed multiple of
a unit vector and renormalizing proves the net property. A gate
with a bounded number of Boolean controls may use a clean bit
for their conjunction. We give details behind two uniform
compilation facts used below. The bit parameter $b'$ in this
subsection concerns arithmetic precision.

\Needspace{3.5\baselineskip}
\begin{lemma}[Compilation with polynomial bit cost]\label[lemma]{lem:compile}
\begin{enumerate}
\item Single-qubit special unitaries and their controlled versions
given to adequate bit precision can be synthesized to operator error
$2^{-b'}$ with polynomial work and gates in $1+b'$. The same holds
for a phase on a specified Boolean predicate.
\item Suppose $F:\C^a\to\C^b$ is an isometry with $a,b\le\poly(S)$
and entries computable to error $2^{-q}$ in $\poly(S,q)$ time.
There is a padded unitary circuit sending the designated input
subspace to within $2^{-b'}$ of $F$ in operator norm, with cost
$\poly(S,b')$. For a list of polynomially many nonnegative rational
masses of polynomial bit size summing to one, the vector of their
square roots can also be prepared conditionally on another register
whenever the list can be computed reversibly in polynomial time.
\end{enumerate}
\end{lemma}
\begin{proof}
We give the commutator argument for the Solovay--Kitaev
construction \cite{DNsk} to specify the precision model. The distance between two unit quaternions equals the operator norm
of the difference of the corresponding $2\times2$ matrices. For a target $U$ and approximation $V$ within
$\xi\ll1$, write $UV^*=s+w$ with $w$ imaginary,
$|w|\le\xi$, $s=1+O(\xi^2)$. Choose perpendicular vectors $a,b$
of length $\sqrt{|w|/2}$ such that $2a\times b=w$, taking zeros
if $w=0$. Use the quaternion orientation for the cross product.
Set $A=(1+a)/|1+a|$, $B=(1+b)/|1+b|$. Then
\[
 ABA^*B^*-I=(AB-BA)A^*B^*=w+O(\xi^{3/2}).
\]
Changing $A,B$ by at most $\xi$ each costs $O(\xi^{3/2})$ in
the commutator. Indeed $AB-BA$ is the commutator of $A-I,B-I$,
of norms $O(\sqrt{\xi})$, and the change of the final unitary
factor costs $O(\xi)$ times $O(\xi)$. Thus three calls at accuracy
$\xi$ for $V,A,B$, using adjoints of the last two words as well,
give error $C\xi^{3/2}$ for $U$ with an absolute $C$.

These estimates admit fixed finite guard margins. For example use
precision levels $\xi_j=2^{-b_j}$ with $b_0$ a large constant
and $b_{j+1}=\lfloor 4 b_j/3\rfloor$. At the base choose a net
point using distances accurate to $\xi_0/8$ with mesh $\xi_0/4$.
At the next level compute the residual vector within $\xi_j^3$.
If the rounded vector has length below $\xi_j^2$, use identity
for the correction. Otherwise use it to construct $a,b$, choosing
a coordinate axis with smallest absolute component in its direction
and normalizing the perpendicular cross product. The latter norm
for unit vectors is at least $\sqrt{2/3}$. The resulting targets
can be rounded to normalized dyadic vectors within $\xi_j^2$,
at $O(b_j)$ guard bits since the only small direction divisor
is at least $\xi_j^2$. Base targets too can first be approximated
by normalized dyadics, allocating half the desired error. The
norm estimates absorb these roundings. Taking $b_0$ large makes
$C\xi_j^{3/2}\le \xi_{j+1}$ with room for them. Products of
approximating words can be evaluated with $O(b_j+\log(\text{word
length}+1))$ bits up to constant factors by unitarity and telescoping.
There are $O(\log(2+b'))$ levels, with at most a factor five in
word length and a constant number of recursive calls per level
per node. This proves polynomial cost. Conditional versions use
controlled generators. A phase $e^{\ii t}$ can be realized by
$\diag(e^{\ii t},e^{-\ii t})$ on a fresh zero bit conditioned
on the predicate, so relative phases are retained.

For state preparation on a polynomial-size register, round the
desired amplitudes to dyadics, with Euclidean error below a small
fraction of the target and normalize. A binary tree of rotations
splits amplitude according to the sums of squared moduli on its
two subtrees. At zero total use the identity. Nonzero totals for
the dyadics have reciprocal of polynomial bit length, and all phases
can be applied on individual leaves. This construction and the
analogous tree for rational masses only take polynomial work.
For coherent classical data compute the needed angles, apply binary
controlled rotations to the target, and uncompute from the unchanged
input or prefix registers. Computing an angle to $q$ bits can use
bisection on a quadrant with sine and cosine evaluated to $O(q)$
bits, terminating on a small residual since chord and angle there
are comparable (one can compare both coordinates). Binary
decomposition of rotations on one axis and the first assertion
give polynomial cost. The uniform error of a controlled operation
is the maximum error over the controlling strings. All deterministic
finite computations used here admit reversible circuits by retaining
the intermediate bits, copying the outputs and reversing the gates.

For an isometry put disjoint input and output spaces in one padded
register. We can add a single bit to distinguish them. The unit vectors
$v_j=(|{\rm in},j\rangle-|{\rm out},Fj\rangle)/\sqrt2$, where
$Fj$ denotes column $j$, are orthonormal. The product of the
reflections $I-2v_jv_j^*$ sends every input column to its specified
output. Implement each reflection by state preparation, a phase
flip and inverse preparation. A vector error $\rho$ changes the
reflection by at most $4\rho$. With precision $b'+O(\log(ab+2))$
and the corresponding gate budgets we approximate the product of
reflections on the \emph{whole} padded data space, with the
auxiliary bits initially clean. This will be important when
the state temporarily leaves the input space. Padding, subspace labels and their removal on valid
outputs are reversible relabelings. This argument does not need
a computable choice of an arbitrary orthogonal complement.
\end{proof}

We use finite-precision addition and multiplication, positive square
roots, and elementary functions on arguments of polynomial size.
For clarity, square roots can be found by bisection, divisions use
a lower bound on the magnitude of a nonzero divisor, and the
exponential series after $O(1+|z|+q)$ terms with a large enough
constant gives absolute error $2^{-q}$ by the factorial bound.
The total absolute sum is at most $e^{|z|}$, so $O(1+|z|+q)$
guard bits up to logarithmic overhead suffice. The same applies
to sine and cosine, and the series with the removable value
at zero computes sinc. For $\pi$ one may use the arctangent addition
formula $\pi/4=4\arctan(1/5)-\arctan(1/239)$ and alternating series.
For fixed computable $X>0$ as in the theorem, positive rational
lower and upper bounds can be found once by increasing the requested
precision. Interval approximations then suffice for all uses of
$X,1/X$. Comparisons in the algorithms below are on rounded
rational numbers, including tests at thresholds.

\subsection{An explicit one-link basis}\label{sec:pw}
Write $U$ as a $2\times2$ special unitary. For $q=0,\ldots,2J$
and $0\le r,s\le q$ use the normalized matrix elements
\begin{equation}\label{eq:pw}
 \psi^q_{rs}(U)=
 \sqrt{(q+1)\binom qs/\binom qr}\,
 [z^r](U_{00}+U_{10}z)^{q-s}(U_{01}+U_{11}z)^s .
\end{equation}
Indeed these are $\sqrt{q+1}$ times the entries of the $q$th
symmetric power in the normalized occupation basis, as follows by
expanding the image of the monomial with $s$ second coordinates.
They are the Peter--Weyl basis at spin $q/2$. For completeness,
the torus weights in the symmetric power are distinct and the raising
and lowering operators join adjacent monomials, proving irreducibility.
Different $q$ have different dimensions.
Haar averaging a matrix between two such representations gives
an intertwiner. It vanishes between inequivalent irreducibles
and equals the normalized trace times the identity for equal
representations. Applied to matrix units this gives orthonormality
of \eqref{eq:pw}. For the Casimir write the Hermitian angular
momenta as $J_k$ and $J_\pm=J_1\pm\ii J_2$. Then
$\sum J_k^2=J_-J_++J_3(J_3+1)$ acts on a highest weight vector
by $(q/2)(q/2+1)$, hence by that scalar on the entire irreducible. The identity
$\operatorname{Sym}^q\otimes\C^2\simeq
\operatorname{Sym}^{q+1}\oplus\operatorname{Sym}^{q-1}$ for $q>0$
follows by multiplication of binary forms, whose kernel is the
alternating two-tensor times the degree $q-1$ forms. For $q=0$
only the first summand occurs. Since the coordinate functions and
their conjugates are linear combinations of fundamental entries,
this proves that degree at most $2J$ in real coordinates spans
exactly spins at most $J$. Completeness follows from
polynomial density on the sphere. The number of labels is
$\sum_{q=0}^{2J}(q+1)^2=O((J+1)^3)$.

The supremum of a basis function is at most $\sqrt{q+1}$ by
unitarity. Its first derivative in a unit direction is at most
$C(q+1)^{3/2}$ by differentiating the tensor power. Entries and
products on a fixed number of links can be computed to $q'$ bits
in polynomial time in $J,q'$. The polynomial expansions have
polynomially many distinct monomials for fixed real dimension,
and the sum of magnitudes of coefficients is bounded by
$\exp(\poly(J))$ by the binomial expansion. Thus polynomial
guard bits suffice even when values arise by cancellation.
For exact polynomial integrals over one unit quaternion use
\begin{equation}\label{eq:moments}
 \int\prod_{i=1}^4 U_i^{2a_i}\dd U=
 \frac{\prod_i(2a_i-1)!!}{\prod_{j=0}^{A-1}(4+2j)},\qquad
 A=\sum_i a_i ,
\end{equation}
with $(-1)!!=1$ and zero for any odd power. This follows by
factoring a standard four-dimensional normal into radius and
uniform direction, with radial moments from integration by parts.
In particular the rational moments have polynomial bit length.
No diagonalization of a matrix on the entire lattice is involved.

\subsection{The probability distribution to be prepared}\label{sec:starting}

For each candidate $d$ form the matrix $M$ of
\cref{sec:linearperiod} using its linear periods $B$. By
\cref{lem:winding} its restriction to $\mc S$ is positive, and
$M$ acts as the identity on gradients. Let $B_0$ be the derivative
of the residual words in \cref{sec:tree}. In the tree angles
$z=B_0 A$, the probability density of the oscillator ground
state at $x_i$ is a centered Gaussian with covariance
\begin{equation}\label{eq:cov}
 \Sigma=\tfrac{x_i}{2} B_0 M^{-1/2}B_0^* .
\end{equation}
Indeed $B_0$ kills gradients, so extending the frequency matrix
to the full link space has no effect. The factor $1/2$ occurs
because we square the wave function to get a probability density.
The number of scalar coordinates is $s=3(N^2+1)$.

For each real coordinate take $S^{99}$ half-open bins partitioning
$[-1/(8S),1/(8S))$ of width $w=1/(4S^{100})$, plus a symbol
for the two tails together. Let $p_z$ be the exact probabilities
of all joint digit strings for $\mathcal N(0,\Sigma)$. Retain
strings with no tail symbol. For one triple with cell $C$, write
\begin{equation}\label{eq:pixel}
 F_C(e(a))=w^{-3/2}\one_C(a)/\sqrt{\rho(a)},\qquad
 \rho(a)=\frac1{16\pi^2}\sinc^2(|a|/2),
\end{equation}
using $\sinc(t)=\sin(t)/t$ by continuity and extending by zero
off the chart. By \eqref{eq:rho-angles}
these columns are orthonormal in the one-link Haar space. For
the vector of retained amplitudes $(\sqrt{p_z})$ apply the tensor
product of these one-link maps, then the isometry of pullback
by the tree map $\mathcal R$. Denote the resulting vector by
$\Phi$. It has squared norm equal to the retained probability.

\Needspace{3.5\baselineskip}
\begin{lemma}[Uniform numerical bounds]\label[lemma]{lem:numerical}
For all the candidates $2\le d\le S$ one has
\begin{equation}\label{eq:covbounds}
 \tfrac56 I\le M\le C S^2 I,\qquad
 l I\le\Sigma\le u I,\qquad
 l=c_X S^{-129},\quad u=C_X S^{-124},
\end{equation}
with positive constants independent of $d$. The entries of $\Sigma$
and all successive one-coordinate regression coefficients and
conditional variances can be computed to absolute error $2^{-q}$
in $\poly_X(S,q)$ time.
\end{lemma}
\begin{proof}
By \cref{lem:winding} we have both $\|B\|^2\le32d$ and
$M\ge(5/6)I$, including when there is no reduction. The
four-edge bound gives $\|d_s\|^2\le8$. This proves the first
estimate. The bounds on the singular values of $B_0$ in
\cref{sec:tree} give the second by \eqref{eq:cov}.
For explicit rational inputs to the quadratures choose
$0<X_-\le X\le X_+$ rational as in \cref{sec:compile}. One may take
\[
 c_X=\frac{X_-}{16(1+X_+)},\qquad C_X=256 .
\]
Indeed $\|M\|\le 8N^2+32d+1\le50S^2$ and
$\|B_0\|^2\le3(N^2+1)(4N+1)^2\le150 N^4$ for $N\ge4$.
The least singular value of $B_0^*$ is at least one.

All entries of $M$ are rational of polynomial bit length.
Compute $P=I-D_o(D_o^*D_o)^{-1}D_o^*$ by rational elimination.
The gradient on based potentials is injective by connectedness.
Minors of polynomial-size rational matrices of polynomial bit
length have polynomial bit length by clearing denominators and
the determinant bound. Compute $B$ by applying the linear word
averages stage by stage. The derivative of normalization on
tangents at $1$ is the identity, and the two tent weights have a
common denominator at each stage. The product of these denominators
and the product of the word lengths have polynomial bit length.
This also describes a polynomial algorithm since there are only
polynomially many stored links and offsets and the intermediate
words use links of the immediately preceding stage.

Choose a rational $L\ge\|M\|$ of order $S^2$, for example $50S^2$.
Then
\[
 M^{-1/2}=L^{-1/2}\sum_{j\ge0}4^{-j}\binom{2j}j(I-M/L)^j .
\]
The coefficients are at most one and the norm ratio is at most
$1-5/(6L)$. A polynomial number $O(L(q+\log S+1))$ of terms
suffices, including the factors in \eqref{eq:cov} and conversion
of entrywise to matrix error. Finite sums may be formed exactly
over common rational denominators before scalar rounding. Products
of a polynomial number of such matrices have polynomial bit
length using the common denominator at each step.

For any earlier coordinate set $A$ in a fixed ordering and next
coordinate $i$ use the Gaussian conditional mean $a z_A$ and
variance $v$ given by
\[
 a=\Sigma_{iA}\Sigma_{AA}^{-1},\qquad
 v=\Sigma_{ii}-a\Sigma_{Ai},\qquad
 l\le v\le u,\quad \|a\|\le \sqrt{u/l}.
\]
The residual is uncorrelated with the past and hence independent
by the joint Gaussian characteristic function. Minimizing the
variance of $Z_i-bZ_A$ over $b$ gives the two variance bounds.
Also $a\Sigma_{AA}a^*\le u$ proves the norm bound. Rounding the
matrix within $l/2$ leaves the principal blocks invertible with
inverse norm at most $2/l$. The resolvent identity bounds the
error of each inverse by $2/l^2$ times matrix error. Thus a further
$O_X(1+\log S)$ bits beyond $q$ suffice for rational elimination
and the stated precision. The empty prefix gives the ordinary
one-dimensional marginal.
\end{proof}

\Needspace{3.5\baselineskip}
\begin{lemma}[Approximation to the initial vacuum]\label[lemma]{lem:seed}
For $d=m$ and all sufficiently large $S$, the normalized
ground state $\psi_i$ of $\LL_{x_i,1}$ satisfies
\[
        \inf_{|\theta|=1}\|\Phi-\theta\psi_i\|=O_X(S^{-17/2}).
\]
Here and below the constants for the good candidate may depend
on that fixed choice of $m$.
\end{lemma}
\begin{proof}
The trial state in \eqref{eq:independentwell} differs from
$\psi_i$ up to phase by $O_m(S^{-17/2})$. Put $s_0=x_i^{1/4}$.
For $x=x_i$ the image of $G_0^2\dd A$ under $z=B_0 A$ is
$\mathcal N(0,\Sigma)$ by \eqref{eq:cov}. Let $\Gamma$ be the
positive square root of its density in $z$. The unitary change
from flat $A$ to flat $z$ sends $G_0$ to $\Gamma$, and the chart
conversion back to Haar divides by the square root of the product
of the one-link densities. In particular the determinant of $B_0$
does not remain in a relative normalization of the two vectors.

Remove the cutoff and normalization of the trial in flat $z$
space at norm cost $O(Ns_0)=O_X(S^{-31})$ since $\E_{G_0^2}|A|^2\le C x_i N^2$ and $x_i=s_0^4$. On every retained product bin $C$ replace $\Gamma$ by its
root mean square $b_C=(|C|^{-1}\int_C\Gamma^2)^{1/2}$. Let
$a_C$ be its mean. Since $0\le a_C\le b_C$,
\[
 \int_C|\Gamma-b_C|^2
 \le 2\int_C|\Gamma-a_C|^2
 \le 2w^2\int_C|\nabla\Gamma|^2 .
\]
The last inequality follows by telescoping the successive
coordinate averages in $L^2(C)$. The differences are orthogonal
since these are commuting orthogonal projections. In one coordinate
subtract the average and integrate the fundamental theorem of
calculus followed by Cauchy--Schwarz to obtain the bound with $w^2$.
By \eqref{eq:covbounds},
$\int|\nabla\Gamma|^2=\Tr(\Sigma^{-1})/4=O_X(S^{131})$.
The mass of omitted cells is $O_X(S^{-120})$ by the union bound over
$s$ coordinates, each with variance at most $u$ in
\eqref{eq:covbounds}, since $su(8S)^2=O_X(S^{-120})$.
Thus the norm cost of this replacement and omission is
$O_X(S^{-69/2}+S^{-60})$. Both the original trial and the retained
piecewise constant vector are supported in the angular chart,
even though $\Gamma$ itself is used on all of Euclidean space for
this comparison. The latter vector maps exactly to $\Phi$ by
\eqref{eq:pixel}. The triangle inequality proves the claim.
\end{proof}

\subsection{Computing and preparing the amplitudes}

There are exponentially many strings. We will use a circuit
which computes one conditional distribution at a time, with
the preceding digits in superposition. Conditioning on digits
is slightly different from conditioning on the underlying real
coordinates.

For a prefix of interior digits use its vector of bin centers $z_A$
to evaluate the next normal. This is a controlled computation on
the prefix. Conditional on the \emph{digits} of the exact Gaussian
the next law is a mixture over points in the prefix box. Every such
point differs from $z_A$ by at most $\sqrt{s}\,w$. Translating a
normal density of variance $v$ by $h$ changes its $L^1$ norm of
difference by at most $|h|\sqrt{2/(\pi v)}$, by integrating its
absolute derivative. Binning contracts this difference. The error
per prefix in the $\ell^1$ norm of the transition law is therefore
at most
\[
 C\sqrt{u/l}\sqrt{s}\,w/\sqrt{l}\le C_X S^{-31}.
\]

For implementation compute for each interior interval a nonnegative
rational lower approximation to its probability with that conditional
mean and variance, with deficit at most $S^{-125}$. This can be done uniformly.
The scalar density has derivative bounded by $C/v\le C_X S^{129}$
in its argument. A uniform midpoint mesh of size at most $S^{-270}$
suffices eventually, with ample slack. The density and its first
derivatives in the mean and variance have polynomial bounds where
$v\ge l/2$, by the explicit formula and boundedness of
$|t|^j e^{-t^2/2}$ for fixed $j$. The exponent evaluated on this
bounded input region is of polynomial magnitude by
\cref{lem:numerical}. Thus interval evaluation with polynomial bit
precision gives the required lower estimate, clipping below at zero.
One can use the derivative bound with the known $l$ to choose the
mesh and subtract the quadrature error. Assign the remainder to the
tail. This contributes at most $2S^{99-125}$ per step in $\ell^1$.
Use an absorbing failure record after the first tail in both laws.

By induction the $\ell^1$ error of the joint laws is bounded by
$s(C_X S^{-31}+2S^{-26})=O_X(S^{-24})$. Indeed extending a law by
a fixed stochastic kernel is a contraction, and changing the kernel
costs its worst row error. The retained exact probabilities are
unchanged by the absorbing convention. Since
$(\sqrt a-\sqrt b)^2\le |a-b|$, the retained vector has norm
error $O_X(S^{-12})$. The exact tail probability is at most
$s u(8S)^2=O_X(S^{-120})$ by the union and second moment bounds.
Use \cref{lem:compile} at each coordinate, uncomputing the
probability list after the rotation. Prefixes are never enumerated.
The state on retained strings has the desired nonnegative square
roots, up to any further inverse-polynomial error budget.

\subsection{Changing basis and restoring the tree}
Write $F$ for the isometry with columns \eqref{eq:pixel}. Let
$\Pi^{(1)}_{J_0}$ be the one-link spin projection. With
$v_0=S^{-120}<w/2$, replace each indicator on its cube by a product
of three cutoffs, linear from zero to one on the two boundary strips
of width $v_0$ in each coordinate and one in the interior. Denote
the new map by $F_t$. Its columns have disjoint interiors and zero
boundary values. They belong to the form domain by extension by
zero. On this patch the metric and density and their necessary
inverses and first derivatives are uniformly bounded. It follows
for every coefficient vector $b$ that
\[
 \|(F-F_t)b\|\le C\sqrt{v_0/w}\|b\|,\qquad
 \|\nabla F_t b\|\le C(1+1/v_0)\|b\|.
\]
The first estimate uses the volume of six strips, and in both
estimates disjointness removes any factor of the number of cells.
As the omitted Casimir is at least $J_0^2$, we obtain
\begin{equation}\label{eq:pixelerror}
 \|(I-\Pi^{(1)}_{J_0})F\|
 \le C\left(\sqrt{v_0/w}+(1+1/v_0)/J_0\right)=O(S^{-10}).
\end{equation}

Form a rational complex matrix $A$ approximating
$\Pi^{(1)}_{J_0} F$ in its spin basis within $S^{-12}$ in
operator norm. For entry $(\psi,C)$ integrate
$w^{-3/2}\overline{\psi(e(a))}\sqrt{\rho(a)}$ on $C$. This is a
fixed three-dimensional integral with a polynomial bound on its
first derivatives by \eqref{eq:pw}. Midpoint quadrature with
inverse-polynomial mesh and the elementary evaluations above suffice,
targeting entry error $S^{-12}$ divided by the product of the two
matrix dimensions. Both dimensions are polynomial in $S$. Even
though this quadrature cost grows with the inverse tolerance, the
matrix is formed only at this one tolerance. In particular it is
unnecessary to compute these integrals to exponential accuracy.

By \eqref{eq:pixelerror}, $\|A-F\|=O(S^{-10})$ after embedding
in Haar space. Each singular value of $A$ is within this distance
of one. Therefore
\[
 F_{\rm spin}=A(A^*A)^{-1/2},\qquad
 \|F_{\rm spin}-F\|=O(S^{-10}).
\]
Indeed the polar factor changes each singular value to one and
preserves the two singular bases. Eventually $\|I-A^*A\|\le1/2$,
so the binomial series as in \cref{lem:numerical} computes this
specific isometry with polynomial cost in $S$ and the desired
number of bits. One may check the series condition using a rational
positive definiteness test, with arbitrary valid fallback on failure.
Apply \cref{lem:compile} to the matrix. Telescoping over free links
costs $O(S^{-8})$ in norm by the isometries. This tensor estimate
also holds on entangled digits.

To implement the pullback by $\mathcal R$, add constant spin-zero functions
on all tree links. Each residual word can be made by composing
two-link pullbacks of the forms
\[
 h(U,V)\longmapsto h(U,U^{\pm1}V),\qquad
 h(U,V)\longmapsto h(U,VU^{\pm1})
\]
where $U$ is always a tree link and $V$ a free link. For example
successive left substitutions by $U_1,U_2$ give
$h(U_1U_2 V)$ in the target argument, while the right substitutions
are performed in reverse word order. The other variables stay
unchanged. Each substitution preserves Haar measure, preserves
the spin of the target by the representation law, and increases
the allowed spin on its control by at most the target spin by
polynomial degree. There are at most $4N(N^2+1)$ substitutions.
Even charging every one to a single control fits into spin $J$.
Use the successive upper bounds as input and output spaces of
two-link isometries. Their entries are integrals over two unit
quaternions of products of \eqref{eq:pw} with elementary word
substitutions. Equation \eqref{eq:moments} and the fixed number
of variables give polynomial bit complexity. Thus
\cref{lem:compile} implements each of them. No global table for
the tree isometry is used.

\Needspace{3.5\baselineskip}
\begin{proposition}[The initial register]\label[proposition]{prop:warm}
There is a polynomial circuit producing a state supported on the
spin-$J$ tensor space for every candidate. For $d=m$ it is within
$O_X(S^{-8})$ in trace distance of the uncut initial ground state,
for all sufficiently large $S$.
\end{proposition}
\begin{proof}
Give all gate approximations in this section combined norm error
at most $S^{-12}$ by dividing the budget among the polynomially
many operations. In the ideal computation the retained vector
after conversion and pullback differs from $\Phi$ by $O_X(S^{-8})$
and the discarded probability is $O_X(S^{-24})$. The tail flag
may be measured, replacing its failure branch by a fixed valid
state. Together with \cref{lem:seed} this proves the estimate,
since $\|vv^*-ww^*\|_1\le(\|v\|+\|w\|)\|v-w\|$. Finally discard
work and test the validity of all spin labels, substituting spin
zero everywhere if any label is invalid. This channel fixes the
ideal converted state and is contractive in trace distance. Here
and below trace distance means half the trace norm of the difference.
Contraction follows by duality against effects $0\le E\le I$ and
the unital positive adjoint. The same argument bounds the effect of
finite gate errors using their vector error before discarding work.
\end{proof}

\section{Adiabatic transport with a nonlocal potential}\label{sec:circuits}

There are two different truncation questions. Does the ground
state of the finite matrix approximate the vacuum? And can we
implement the evolution of that matrix without enumerating its
entries? The first question is answered by an energy inequality.
The second requires some care because the pin can act on links
all across the lattice.

Write $\Pi_J$ for the projection imposing spin at most $J$ on
\emph{each} link. It commutes with all gauge actions since left
and right translations preserve the spin spaces. We use the full
tensor cutoff for the computation and its physical subspace for
the transport estimate. Write $W=2N^2 V+uP_N$, $F=W/x$ and
$H_J=\Pi_J\LL_{x,u}\Pi_J$ on its range. Here $P_N$ is the pin for the current
candidate. Two affine paths with
parameter $0\le z\le1$ are used in succession,
\[
 (x_i+(X-x_i)z,1),\qquad (X,1-z).
\]
Use real time $T=S^{1000}$ on each. We choose this time to accommodate
the full operator derivatives on the spin space.

\subsection{The low eigenvalues and the transport error}
For both paths, every candidate and all $z$,
\[
 0\le F\le B_*=(8N^4+16)/x_i=O_X(S^{132}).
\]
Let $\zeta=S^{-24}$ and split a form vector into $v+q$ in the
range and kernel of $\Pi_J$. There is no kinetic cross term.
Completing a square gives
\begin{equation}\label{eq:compression}
 \ip{v+q}{\LL_{x,u}(v+q)}
 \ge\ip v{H_J v}-\zeta\|v\|^2+
 \left(\tfrac{x_i}2 J^2-B_*^2/\zeta\right)\|q\|^2 .
\end{equation}
The last coefficient exceeds $B_*+1$ eventually, since the positive
term has order $S^{344}$ and the subtraction is $O_X(S^{288})$.
This calculation applies on either the full or the physical space.
The constant function belongs to both cutoff spaces and its
Rayleigh quotient is at most $B_*$. In the direct sum on the
right of \eqref{eq:compression} the lowest energy must therefore
come from the first block. If $E_0^J,E_1^J$ denote the two lowest
compressed energies and $E_0,E_1$ the uncut ones, min--max gives
\[
          E_0^J-\zeta\le E_0\le E_0^J,\qquad E_1\le E_1^J .
\]
Here the two upper bounds on the uncut energies follow by restriction.

For the good candidate let $g$ be a common physical gap bound
from \cref{thm:path}. The compressed physical gap is at least
$g-\zeta\ge g/2$ eventually. The compressed ground vector has
Rayleigh excess at most $\zeta$ in the uncut problem. Thus its
weight off the uncut ground line is at most $\zeta/g$, and its
trace distance to that line is at most $\sqrt{\zeta/g}$. We used
the identity
$\frac12\|vv^*-ww^*\|_1=\sqrt{1-|\ip vw|^2}$ for unit vectors,
obtained by diagonalizing the difference on their span.

\lead{The derivative on the first ramp.}
Write $K=\Pi_J D\Pi_J$ and $W_J=\Pi_J W\Pi_J$. With primes denoting
$z$-derivatives on that ramp one has
\[
 H_J'=\tfrac{x'}2 K-\tfrac{x'}{x^2} W_J,\qquad
 H_J''=\tfrac{2(x')^2}{x^3}W_J.
\]
On the other ramp the derivative is $-\Pi_J P_N\Pi_J/X$ and the
second derivative is zero. Since $\|K\|\le 2N^2 J(J+1)$, admissible
bounds for either path are
\begin{equation}\label{eq:speeds}
 \sup\|H_J\|\le C_X S^{474},\qquad
 B_1=\sup\|H_J'\|\le C_X S^{474},\qquad
 B_2=\sup\|H_J''\|\le C_X S^{388}.
\end{equation}
The largest term in $B_1$ comes from differentiating the electric
energy. We can see the dependence on $J$ already in the physical subspace.
The character of the spin-$J$ holonomy around a single plaquette
is gauge invariant and has spin $J$ on each of its four links.
It is nonzero by Haar orthogonality, and $K$ acts on it by
$4J(J+1)$. Thus increasing the spin cutoff can substantially
increase the norm of the derivative, even at fixed $N$.
We use a direct adiabatic bound of the type studied in \cite{JRS}.

\Needspace{3.5\baselineskip}
\begin{lemma}[Adiabatic estimate in the physical cutoff]\label[lemma]{lem:adiabatic}
For the good candidate let $P_z$ be the compressed physical
ground projection, and $U'=-\ii T H_J U$ with $U(0)=I$ on the
physical cutoff. Then for either ramp
\[
 \|U(1)^*P_1 U(1)-P_0\|
 \le C_g(B_1+B_1^2+B_2)/T=O_X(S^{-52}).
\]
Here and below constants in estimates for the good candidate may
depend on that fixed candidate.
\end{lemma}
\begin{proof}
Suppress subscripts on the physical restriction $H$ and the
rank-one projection $P$. Write $E$ for its eigenvalue and
$R=(H-E)^{-1}$ on $P^\perp$, extended by zero. These functions
are $C^2$ by the local circle formula for $P$ (diagonalize at
each point and integrate the resolvent on a fixed small circle
enclosing the eigenvalue locally), $E=\Tr(HP)$ and
$R=(H-E+P)^{-1}-P$. We have $\|R\|\le2/g$. Differentiating
$P^2=P$, $(H-E)P=0$ and $R(H-E)=I-P$, $RP=0$ gives
\[
 |E'|\le B_1,\qquad
 P'=-RH'P-PH'R,\qquad
 R'=-R(H'-E')R-RP'-P'R .
\]
For the first bound sandwich the differentiated eigenvalue equation
with $P$. The other two formulas follow by splitting into $P$ and
$I-P$ blocks. In particular $\|P'\|+\|R'\|\le C_g B_1$.
Put $Y=PH'R^2-R^2H'P$. Multiplying by $H-E$ gives $[H,Y]=P'$,
and the product rule gives
$\|Y\|\le C_g B_1$, $\|Y'\|\le C_g(B_1^2+B_2)$. Therefore
\[
 \frac{\dd}{\dd z}\big[U^*(P+\ii Y/T)U\big]
                  =\ii U^*Y'U/T .
\]
Integrate over $[0,1]$ and bound both boundary terms. This proves
the lemma using \eqref{eq:speeds}.
\end{proof}

The norm of the difference of rank-one projections is their pure
state trace distance. Thus the result controls transport from
the exact cutoff ground state. No gap for charged states along
the first ramp is needed.

\subsection{Positive quadrature for a tensor compression}\label{sec:quadrature}
Suppose we can evaluate $F(U)$ efficiently. Why not just
multiply a wave function by $e^{-\ii h F(U)}$? This can take it
out of the spin space. Even the compression of this phase need
not be unitary there. We shall first approximate the
\emph{generator} $\Pi_J F\Pi_J$ by a diagonal matrix pulled back
by a tensor product of one-link isometries. A reflection will
then cancel the unwanted off-diagonal blocks to first order in
the time step.

Use coordinates on the unit three-sphere
\[
 (\sqrt t\, e^{2\pi\ii a},\sqrt{1-t}\,e^{2\pi\ii b})\in\C^2,
 \qquad (t,a,b)\in[0,1]^3 .
\]
Uniform cube volume gives Haar probability. Indeed in two
independent complex standard Gaussians the angles are uniform and
the two squared radii are independent equal-rate exponentials.
Their first fraction of the sum is uniform by the change of
variables to sum and fraction. Divide each of the three axes
into $M_0=S^{4800}$ equal parts. Call the midpoints of the product
boxes, mapped to the sphere, $U_\beta$. Each image box has chord
diameter at most $C M_0^{-1/2}$. Let $D_J$ be the one-link spin
dimension and set
\[
 A_{\beta j}=M_0^{-3/2}\psi_j(U_\beta),\qquad
 W_1=A(A^*A)^{-1/2}\colon\C^{D_J}\to\C^{M_0^3}.
\]
The positive square root will be well defined by the next bound.
For a scalar function $f$ on one link write $C(f)$ for its exact
compression, $D(f)$ for the diagonal of sampled values.

\Needspace{3.5\baselineskip}
\begin{lemma}[Single and many link estimates]\label[lemma]{lem:quadrature}
With $\operatorname{Lip}$ taken in chord distance, one has
\[
 \|W_1^*D(f)W_1-C(f)\|
 \le C(J+1)^5 M_0^{-1/2}
                   (\|f\|_\infty+\operatorname{Lip} f).
\]
For a real function on $n_e$ links the same estimate holds with
$W_1^{\otimes n_e}$ and an extra factor $n_e$, using the largest
of the one-variable Lipschitz constants with all other links fixed.
\end{lemma}
\begin{proof}
Each $\overline{\psi_i}\psi_j$ has sup norm $O(J+1)$ and Lipschitz
constant $O((J+1)^2)$ by the derivative bound and comparability
of chord and shorter arc. Integrating the variation over each
box bounds the entry error for $A^*D(f)A$. Multiplication by
$D_J=O((J+1)^3)$ bounds the operator norm. The case $f=1$ gives
$\|A^*A-I\|=O((J+1)^5 M_0^{-1/2})=o(1)$. Thus $W_1$ exists,
and the same order bounds $\|W_1-A\|$ by singular values.
Inserting the two polar factors proves the first assertion.

The two one-link maps on functions are integration against positive
operator-valued measures of total mass $I$. For the exact rule
the density is $(\overline{\psi_i}\psi_j)_{ij}$ and for the new
rule the atoms are $W_1^*|\beta\rangle\langle\beta|W_1$.
Replace one measure at a time and telescope. At fixed values of all
other variables the error in that coordinate is bounded in order
between $\pm\lambda I$ by the single-link estimate. Tensoring
with the positive densities or atoms of the other measures and
integrating gives the very same order bound on the tensor space,
since those measures have mass $I$. Summing gives the claimed
factor. There is no exponential dimension factor.
\end{proof}
For the present $F$ there is a useful estimate uniform even over
unsuccessful candidates. The smoothing denominator of \eqref{eq:smoothing} is $1$-Lipschitz.
On the transition interval its rescaled polynomial is the degree-ten
Bernstein average of $(j/10-1/2)_+$, $0\le j\le10$. Differentiating
the Bernstein basis gives ten times consecutive differences averaged
in degree nine, between zero and one. The affine pieces have this
property as well. Thus the radial map $q\mapsto q/h(|q|)$ for that
denominator $h$ is $4$-Lipschitz, since $h\ge1/2$ and
$|q|/h(|q|)\le1$. Quaternion products in the unit ball telescope.
A reduction of pitch $r\ge2$ uses words of length at most $6r$,
so its maximum-link Lipschitz factor is at most $24r$. If there
are $k$ reductions and the last count is $L$, then
$L\prod r\le N$ and $k\le\log_2 N$, including unequal first pitches.
The final period has factor at most $N24^k\le N^6$. Squaring
the two distances costs only an absolute factor. Each plaquette
trace has constant Lipschitz bound in maximum distance. We have
proved
\[
 \sup\|F\|_\infty+\sup\operatorname{Lip} F
 \le C_X S^{134}
\]
even using maximum-link distance. In particular, on $n_e=2N^2$
links, writing $W_{\rm grid}=W_1^{\otimes n_e}$,
\begin{equation}\label{eq:xi}
 \|W_{\rm grid}^*D(F)W_{\rm grid}-\Pi_J F\Pi_J\|
 \le C_X S^{2+1180+134-2400}=C_X S^{-1084}
 \le \xi=S^{-1040}
\end{equation}
eventually and uniformly in ramp time.

The matrix $W_1$ is available to any $q$ bits in time polynomial
in $S,q$ by \eqref{eq:pw} and the binomial series. In this use
$A$ has computable entries. For clarity, one can truncate the series
for $A^*A$ with $\|I-A^*A\|\le 1/2$ after $O(q+\log S+1)$ terms.
Approximating the preliminary matrix by dyadics preserves a ratio
at most $3/4$ with adequate guard bits. For the perturbation one
can sum $j(3/4)^{j-1}$ times the perturbation norm by telescoping
the powers. This proves bit stability of the computed isometry.
The circuit in \cref{lem:compile} implements a local extension and
its inverse. The grid register uses $O(\log S)$ qubits per link,
even though each one-link matrix has a high polynomial cost. To evaluate $F$ coherently on a tuple of grid labels,
form the link values and use the local word averages in successive
arrays. Each stage has polynomially many entries, with polynomially
many offsets per entry. Work with the denominator as the continuous
piecewise polynomial above, evaluating at a rounded radius, so
no exact boundary decision is required. Square roots at zero can
use twice the requested bit precision in their arguments. Errors
can be bounded by projecting each rounded result back to the unit
ball (or rounding slightly towards zero with a certified margin).
Such a rounding costs at most a constant times the requested
absolute accuracy because the exact output is in that ball.
The preceding product bound propagates the errors with polynomial
loss. The affine ramp coefficients and the division by $x\ge x_i$
also have polynomial precision costs. Consequently the phase of
a diagonal entry can be computed to $q$ bits in $\poly_X(S,q)$
work. Separate binary controlled rotations and uncomputation use
\cref{lem:compile}. At no point do we form a table indexed by
whole lattice configurations.

\subsection{Dynamics on the encoded subspace}
Call the subspace of valid tensor spin labels with zero padding
and clean work registers the code. Let $C_0$ be its projection. Use a
unitary extension $W_{\rm ext}$ of $W_{\rm grid}$ there, supplied
locally by the reflection construction. Extend the grid diagonal
by zero outside grid labels. On the larger space define
\[
 R_c=2C_0-I,\qquad G=W_{\rm ext}^*D(F)W_{\rm ext},\qquad
 G_{\rm diag}=\tfrac12(G+R_c G R_c).
\]
The cross blocks of $G_{\rm diag}$ cancel, and its restriction to
$C_0$ is $W_{\rm grid}^*D(F)W_{\rm grid}$. The reflection is a
Boolean validity and padding test. Extend $xK/2$ diagonally, for
example by zero off $C_0$, and denote it by $K_x$. Thus
$K_x+G_{\rm diag}$ preserves the code, has norm at most $C_X S^{474}$
and approximates the desired restriction there within \eqref{eq:xi}.

For each ramp take time steps of length $h=S^{-2048}$ in
\emph{real} time, with $T/h=S^{3048}$ steps. Freeze coefficients
at the left end of each step. Use the unitary
\begin{equation}\label{eq:gate-step}
 e^{-\ii h K_x}\,e^{-\ii hG/2}R_c e^{-\ii hG/2}R_c .
\end{equation}
For bounded self-adjoint summands $A_j$ the error in replacing
the exponential of the sum by the product over a step is at most
$h^2(\sum\|A_j\|)^2$. Indeed the values and first derivatives in
$h$ agree at zero and the sum of the two second derivative bounds
is at most twice the square of this norm sum by unitarity. Apply
this to $K_x,G/2,R_c G R_c/2$. The exact compressed propagator on
the step differs from the one frozen at its start by at most
$h^2 B_1/(2T)$, by differentiation of the relative propagator and
integration. Changing the frozen generator on the code by at most
$\xi$ costs $h\xi$ in the same way. Therefore the total norm error
on code inputs in a ramp, with each step compiled within $S^{-3100}$,
is bounded by
\begin{equation}\label{eq:simulation}
 C_X(T h S^{948}+hS^{474})+T\xi+S^{3048-3100}=O_X(S^{-40}).
\end{equation}
This telescope uses exact code-preserving reference vectors and
unitary approximate steps, so it also bounds leakage. Padding need
not be postselected at every step. All terms of \eqref{eq:gate-step}
are available as just shown, with the kinetic phases computed by
summing the individual spin eigenvalues. Allocate the step error
among the local isometries, their adjoints and phases. This needs
only $O_X(1+\log S)$ bits of target accuracy up to polynomial
arithmetic guard costs. Additional clean work can be supplied
fresh if necessary, still at polynomial total cost.

\Needspace{3.5\baselineskip}
\begin{corollary}[One good candidate]\label[corollary]{cor:candidate}
For all sufficiently large $S$, the two simulated ramps on the
input of \cref{prop:warm}, with a validity test and
replacement as in its proof after the second ramp, output a valid state for every candidate. For
$d=m$ its trace distance to the uncut endpoint ground state tends
to zero uniformly in $N,p$.
\end{corollary}
\begin{proof}
Compare the input to the compressed physical ground state by
\cref{prop:warm} and \eqref{eq:compression}. The exact full cutoff
evolution agrees on physical states with the physical evolution.
Apply \cref{lem:adiabatic} on each ramp, whose meeting ground
lines agree at $(X,1)$. Use \eqref{eq:simulation}, contraction
under the final channel, and \eqref{eq:compression} at $(X,0)$.
The total trace error is $O_X(S^{-8}+S^{-12}+S^{-52}+S^{-40})$.
The physical subspace was used to estimate the ideal evolution.
The circuit itself only checks the validity of the spin labels.
\end{proof}

\section{Obtaining the desired accuracy at the endpoint}\label{sec:precision}
At the end of every candidate path the pin is absent. Each
plaquette then changes the spin of any link by at most $1/2$.
This elementary selection rule has a powerful consequence. Although
the estimate \eqref{eq:compression} along the path is only
algebraic in the cutoff, the endpoint vacuum has an exponentially
small tail. Thus we can ask for many more bits of accuracy at the
endpoint than we used in simulating the path.

\subsection{Full gap and exponential spin tail}
Let $H_f=\LL_{X,0}$, $E_0$ its lowest energy, $\psi$ its unit
positive ground state and $F_f=2N^2 V/X$.
The ideal adiabatic argument only required a gap on the physical
subspace, since the exact dynamics preserves that subspace.
A numerical output can have a small component in other sectors.
We will perform the energy measurements in the full space.
We claim that there the gap of $H_f$ is at least
\begin{equation}\label{eq:full-gap}
                    g_f=\min\{g,3X/64\}>0.
\end{equation}

At each fixed $N$ the ground vector has a smooth
representative bounded away from zero. Indeed the half-step tail
recursion in the proof of \cref{lem:endpoint} below uses only the
eigenvalue equation and $E_0\le8N^4/X$, independently of any gap.
It gives exponential decay of the $L^2$ norms on successive spin
shells. For fixed $N$ the number of basis elements on each shell
and the supremum norms of any fixed number of their derivatives
are bounded by polynomials in the cutoff, by differentiating the
tensor powers in \eqref{eq:pw}. Thus the differentiated series
converge uniformly by Cauchy--Schwarz. At any fixed positive time the continuous free heat
kernel has positive minimum by compactness. The comparison in
\cref{sec:spectrum} and the ground equation then give a strictly
positive lower bound for $\psi$ at this $N$.

Take smooth $f=\psi h$ orthogonal to invariant functions. The
orbit average of $f$ is zero, so that of $h$ is zero as well
by invariance and positivity of $\psi$. Testing the ground
equation against $\psi|h|^2$ cancels its potential and the
terms involving derivatives of $\psi$ in the energy of $f$,
giving
\[
 \ip f{(H_f-E_0)f}=\tfrac X2\int\psi^2|\nabla h|^2 .
\]
On the product of vertex groups the Poincaré constant in gap units
is $3/4$, by the first nonconstant spin and tensor products.
Apply that inequality to the orbit function of $h$ and integrate
against $\psi^2$ times Haar measure. At each vertex the derivative
is a sum of four link derivatives transported by isometries.
Squaring costs at most four, and each link has two endpoints.
Thus $(3/4)\|f\|^2\le8\int\psi^2|\nabla h|^2$. Smooth functions
suffice by form closure and averaging over the gauge group.
This proves the charged bound. Together with the invariant sector
bound and commutation it gives $g_f$.

\Needspace{3.5\baselineskip}
\begin{lemma}[Endpoint approximation]\label[lemma]{lem:endpoint}
For all sufficiently large $S$, $H_f^J=\Pi_J H_f\Pi_J$ on the
full cutoff has a simple lowest eigenvalue, gap at least $g_f/2$
and a ground line of trace distance at most $e_p/8$ from $\psi$.
\end{lemma}
\begin{proof}
Put $B_f=8N^4/X$ and $Q_j=I-\Pi_j$ for half-integers $j\ge0$.
Then $0\le E_0\le B_f$ and $\|F_f\|\le B_f$.
A plaquette uses four distinct links since $N\ge4$, and multiplication
by a fundamental entry changes spin by at most $1/2$ from
\eqref{eq:pw} and the tensor product rule. Thus
$Q_jF_f\Pi_{j-1/2}=0$. For $j\ge j_*=\lceil\sqrt{6B_f/X}\rceil+1$
apply $Q_j$ to the eigenvalue equation and invert the kinetic
energy minus $E_0$ there. This gives
\[
 \|Q_j\psi\|\le
 \frac{B_f}{Xj^2/2-E_0}\|Q_{j-1/2}\psi\|
 \le\tfrac12\|Q_{j-1/2}\psi\|.
\]
The kinetic floor holds as soon as \emph{one} link exceeds $j$.
Iteration in half steps gives $\|Q_J\psi\|\le 2^{-2(J-j_*)}$ for
$J\ge j_*$. For $J\ge j_*+1$ the normalized $\Pi_J\psi$ has
Rayleigh excess
\[
 -\frac{\Re\ip{\Pi_J\psi}{F_f Q_J\psi}}{\|\Pi_J\psi\|^2}
 \le 2B_f\,2^{-2(J-j_*)}.
\]
Eventually this is at most $g_f e_p^2/64$, since $j_*=O_X(S^2)$,
$p\le S$ and $J=S^{236}$. The second compressed eigenvalue is
at least $E_0+g_f$ by min--max. This proves the gap and simplicity.
The same Rayleigh excess bound applies to the compressed ground
vector, so its squared overlap with $\psi$ is at least $1-e_p^2/64$.
\end{proof}

\subsection{Controlled evolution at high accuracy}\label{sec:taylor}
The product formula in
\cref{sec:circuits} gave inverse-polynomial accuracy, sufficient
for substantial overlap with the vacuum. We give
the high-accuracy argument for the local endpoint separately.
We use the truncated Taylor construction of Berry, Childs, Cleve,
Kothari and Somma \cite{BCCKS}. We include the block calculation
and the dependence on bit precision.

\Needspace{3.5\baselineskip}
\begin{lemma}[High precision simulation]\label[lemma]{lem:controlled}
Let $\tau$ be a time of polynomial size computable to any $q$
bits in $\poly_X(S,q)$ work. For each $b\ge1$ the controlled exponential of
$H_f^J$ has an implementation with vector error at most $2^{-b}$
on clean ancillary inputs, uniformly on the system including any
reference, with cost $\poly_X(S,b)$.
\end{lemma}
\begin{proof}
A link label takes $O(\log S)$ bits. Pad each term by zero on
invalid labels of its own support. This extension of the Hamiltonian
preserves the valid subspace. Each kinetic or plaquette term is
on at most four links, hence on a space of polynomial dimension.
Entries are computable to any specified bits by \eqref{eq:pw}
and \eqref{eq:moments}, with the bounded four-link trace expanded
into products and $X$ evaluated to enough bits. Expand each padded
term in tensor products of the four one-qubit Pauli matrices.
A coefficient is the normalized trace against that Pauli, real
by Hermiticity and bounded in magnitude by the term norm. Thus the
number of coefficients and their absolute sum are polynomial.
These are local expansions, tensoring identity elsewhere.

Take rational approximations to all the real coefficients and to
$\tau$ such that their total contribution to the exponential error
is at most $2^{-b}/8$. Indeed the Hamiltonian norm perturbation is
at most the sum of the coefficient errors and the exponential
perturbation is at most $|\tau|$ times this norm plus the time
error times the rounded norm. This takes $b+O_X(1+\log S)$ bits
of target precision. Write the rounded operator as
$\widetilde H=\sum_\nu c_\nu U_\nu$ with signs absorbed in the
Paulis and $c_\nu\ge0$. Adding cancelling signed identities if
needed makes $\Lambda=\sum c_\nu\ge1$. Split the rounded time
into $r=O(1+\Lambda|\widetilde\tau|)$ equal segments of length
$s_0$ with $\Lambda|s_0|\le1/2$.

For one such segment the Taylor polynomial
\[
 D_k=\sum_{a=0}^k\frac{(-\ii s_0)^a}{a!}\widetilde H^{\,a}
\]
has remainder at most $\sigma$ in norm with
$k=O(1+\log(1/\sigma))$, by the scalar majorant. Its expansion
has absolute weight $\mu=\sum_{a=0}^k(\Lambda|s_0|)^a/a!<2$.
Supply two extra terms $\pm I$ of equal weight $(2-\mu)/2$.
Prepare a length register with the square roots of the length
weights divided by two inside the root, including the two extra
terms. Use $k$ coefficient registers with probabilities $c_\nu/\Lambda$.
On the length-$a$ branch apply the first $a$ selected Paulis in
the specified product order with the Taylor phase, ignoring the
unused registers. On each extra branch apply its signed identity.
Unprepare. This is a unitary $U$ whose zero-work block is $A=D_k/2$.
Only the polynomial length and coefficient lists are enumerated.
The required rational weights have bit lengths polynomial in $S,k,b$.
They can be prepared by \cref{lem:compile}.

Here the length register and the coefficient registers are
uncomputed only after applying all selected operations. Let $P_0$
project onto zero work. By expansion and $U^*U=UU^*=I$
the zero-work block of
\[
 -U(I-2P_0)U^*(I-2P_0)U
\]
is $3A-4AA^*A$. At $A=e^{-\ii s_0\widetilde H}/2$ this equals
the desired unitary. Since $\|A\|\le1$, telescoping the cubic
shows block error at most $8\sigma$ for the truncated series.
Unitarity then bounds the norm of the orthogonal leakage on any
unit input by $4\sqrt{\sigma}$ for small $\sigma$. The resulting
vector bound includes entanglement with an arbitrary reference
by the operator norm estimate on the input subspace. In the
controlled version the leading minus sign is a controlled phase.
Take, for example, $\sigma=(2^{-b}/(100r))^2$. Telescoping with
fresh zero work for each segment gives the stated precision with
room for synthesizing all controlled operations to combined norm
error $2^{-b}/4$. The gate set may include controlled versions
of its fixed elementary gates, or use conjunctions of controls
and \cref{lem:compile} for the variable rotations. The final
or intermediate validity labels need no postselection.
\end{proof}

\subsection{Selecting a state without a spectral oracle}
We use phase estimation \cite{Kitaev,AL} at an energy resolution
which decreases only as $1/S$. Choose a known rational $B\ge1$ bounding $\|H_f^J\|$, for instance
$1+X_+ N^2 J(J+1)+8N^4/X_-$ with rational $0<X_-<X<X_+$.
For an eigenvalue $E$ use phase
$\varphi(E)=1/4+E/(4B)\in[1/4,1/2]$. Take $M_1$ the least power of
two at least $1024 BS$. Prepare the uniform clock on
$0,\ldots,M_1-1$, apply to each time $j$ the phase
$e^{2\pi\ii j\varphi(H_f^J)}$ using controlled powers, apply the
inverse discrete Fourier transform, and read $y$. Output the
energy estimate $4B(y/M_1-1/4)$. The total evolution time is
$O(M_1/B)=O(S)$, and even the entire clock dimension is polynomial
in $S$. Thus the clock transform can use \cref{lem:compile}.

Conditional on an eigenstate, with $\Delta$ the circular distance
from $y/M_1$ to $\varphi(E)$, the probability at $y$ is
\[
 \left|\frac1{M_1}\sum_{j=0}^{M_1-1}
       e^{2\pi\ii j(\varphi(E)-y/M_1)}\right|^2
 \le\frac1{4M_1^2\Delta^2}\qquad(\Delta>0)
\]
by the geometric sum and $\sin(\pi\Delta)\ge2\Delta$. Each annulus
$k\le M_1\Delta<k+1$ contains at most four labels.
Consequently $\Prob(\Delta>1/(4BS))\le\sum_{k\ge256}k^{-2}<1/32$.
On the complement there is no wraparound and the energy error
is at most $1/S$. Ideal repetitions on one eigenstate leave it
unchanged and give independent estimates.

Use the following procedure on fresh systems and discard all
registers except the selected one and the success flag.
\begin{enumerate}
\item For every candidate prepare $4p+20$ independent outputs as
in \cref{cor:candidate}, including any replacements. Denote the
total number of registers by $A_0$.
\item For each register perform $r_0$ energy estimates on that
same register and compute the median. Take the smallest odd $r_0$
at least $2p+\lceil\log_2 A_0\rceil+12$.
\item Keep the register having the smallest median, breaking
ties by a fixed order. Check the validity of the output labels,
replace any invalid output by a valid one, and set success to one.
\end{enumerate}

\Needspace{3.5\baselineskip}
\begin{proposition}[Trace distance of the selected register]\label[proposition]{prop:select}
For all sufficiently large $S$ this procedure, with combined
implementation error at most $e_p/16$ in the energy tests, gives
trace distance less than $e_p$ to the uncut vacuum.
\end{proposition}
\begin{proof}
First use ideal energy tests on the actual outputs of the ramps. By
\cref{lem:endpoint,cor:candidate}, for all sufficiently large
$S$ each good preparation has weight at least $1/2$ in the
unique compressed ground line. Indeed the trace distance bounds
control the expectation of its projection. The good candidate
occurs since $m$ is fixed.

Here is the precise classical experiment for computing the final
ground weight. Draw an energy on each register according to its
spectral probabilities, then draw the repeated estimates from
the corresponding eigenstate laws and perform the selection.
To prove the assertion, a fixed string of ideal clock outcomes
has a Kraus operator on one register of the form
$\sum_E a_E P_E$ for the spectral projections $P_E$ of $H_f^J$.
The coefficient is the product of the corresponding clock
amplitudes. For a joint outcome string, the effect of asking if
the selected register is in the ground line is obtained by inserting
that projection on the chosen factor and identity on the others
between the Kraus operator and its adjoint in the trace. All
off-diagonal energy blocks vanish by cyclicity and orthogonality.
What remains is exactly the indicated probability. This proves
the assertion for mixed inputs and arbitrary degeneracy above
the ground, without assuming the output density matrix itself
diagonal in energy.

The probability of no ground draw among the good copies is at most
$2^{-4p-20}$. Conditional on any energy draw, a median fails to
be within $1/S$ with probability at most
$2^{r_0}(1/32)^{r_0/2}\le2^{-r_0}$ by summing over bad subsets.
If any ground draw occurs and no median fails, then the winner
is a ground draw as soon as $g_f/2>2/S$. Thus the ground
weight missing from the selected register after forgetting all
records is at most
\[
 2^{-4p-20}+A_0\,2^{-r_0}\le e_p^2/100.
\]
For any state $\rho$ and unit vector $v$, its distance to $vv^*$
is at most $\sqrt{1-\ip v{\rho v}}$, by decomposing $\rho$ into
pure states and using concavity of the square root. The ideal
output is therefore within $e_p/10$ of the compressed ground state.

By \cref{lem:controlled,lem:compile} the total implementation error
can be made at most $e_p/16$ in trace distance. For example keep
clock records coherently, use reversible median and selection
followed by controlled swaps, then trace out the records.
Divide the budget among the polynomially many controlled evolutions
and clock operations. This costs $O_X(p+\log S)$ target bits with
polynomial guard work. The vector error on purifications bounds
trace distance including after the validity channel. Finally
\cref{lem:endpoint} costs at most $e_p/8$. The sum is below $e_p$.
\end{proof}

\subsection{Cost and uniformity}\label{sec:finite}

\begin{proof}[Proof of \cref{thm:circuit}]
Choose $p=\lceil\log_2(1/\varepsilon)\rceil$. The comparison of
\cref{cor:candidate} supplies a candidate with substantial ground
weight. By \cref{prop:select} the selected output is within
$2^{-p}\le\varepsilon$ in trace distance of the vacuum in the
uncut Hilbert space. The replacements on failed internal tests
and the discarding of records are part of the channel that was
analyzed. There is no conditioning on an unlikely event. We
may report success with probability one.

For clarity, the sizes used in this construction are collected in
\cref{tab:cost}. A local table of dimension polynomial in $S$ can
be generated classically and compiled using \cref{lem:compile}.
Computations controlled by many link registers, including the
evaluation of the pin, use reversible arithmetic. The tensor
product of the one-link tables never has to be stored. Each
candidate uses two ramps. The number of candidates is at most
$\log_2 S$ and the total number of output registers before selection
is $A_0=O((1+p)\log S)$. Each register requires $O(p+\log A_0)$
energy estimates. For each estimate \cref{lem:controlled} has
polynomial cost in $S$ and the requested number of bits, and
$O_X(p+\log S)$ target bits suffice. These bounds cover both
classical preprocessing and the total number of elementary gates
and qubits, even if we supply fresh ancillas throughout.

\begin{table}[htb]
\centering
\caption{One choice of sizes for the circuit. The exponents
bound the cost of the construction and have not been optimized.}
\label{tab:cost}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Choice or bound \\
\midrule
Starting size $x_i$ & $X S^{-128}/(1+X)$ \\
Spin cutoffs before and after the tree words & $S^{140},\ S^{236}$ \\
Bins per real coordinate, excluding the tail & $S^{99}$ \\
Quadrature intervals per one-link coordinate & $S^{4800}$ \\
Duration and step length of each ramp & $S^{1000},\ S^{-2048}$ \\
Number of steps per ramp & $S^{3048}$ \\
Independent outputs per candidate & $4p+20$ \\
Energy resolution for the median test & $S^{-1}$ \\
\bottomrule
\end{tabular}
\end{table}

Finally, what constants does the generator have to know? The
input includes neither a gap bound nor the ground energy. The
candidate search also removes the need to supply $m$. All the
sufficient-size conditions hold simultaneously once $S$ exceeds
one threshold depending on $X$, with $N,p\le S$. Fix an integer
$S_X$ above this threshold in the program for this $X$. With
$S=100(N+p+1+S_X)$ the same program now works for all $N,p$,
and $S$ is linear in $N+p+1$ at fixed $X$. This is an existence
proof of a uniform generator for each fixed polynomial-time
computable $X$. It gives no numerical estimate of the padding
constant $S_X$.
\end{proof}

We have used the pin twice, in quite different ways. At small
volume it localizes the two holonomies and lets us write down a
starting wave function. At the target volume we remove it, so that
every trial is tested against exactly the same Hamiltonian. The
precision in \cref{thm:circuit} measures the error in preparing
that finite-lattice vacuum. Bounding the error made when one
replaces a continuum observable by a lattice observable is a
separate question.

\Needspace{7\baselineskip}
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}

\bibitem{KS}
J.~Kogut and L.~Susskind,
\href{https://doi.org/10.1103/PhysRevD.11.395}{Hamiltonian formulation
of Wilson's lattice gauge theories},
\emph{Phys. Rev. D} \textbf{11}, 395--408 (1975).

\bibitem{JLP}
S.~P.~Jordan, K.~S.~M.~Lee and J.~Preskill,
\href{https://doi.org/10.1126/science.1217069}{Quantum algorithms for quantum
field theories}, \emph{Science} \textbf{336}, 1130--1133 (2012).

\bibitem{LT}
L.~Lin and Y.~Tong,
\href{https://doi.org/10.22331/q-2020-12-14-372}{Near-optimal ground
state preparation}, \emph{Quantum} \textbf{4}, 372 (2020).

\bibitem{TAMPS}
Y.~Tong, V.~V.~Albert, J.~R.~McClean, J.~Preskill and Y.~Su,
\href{https://doi.org/10.22331/q-2022-09-22-816}{Provably accurate
simulation of gauge theories and bosonic systems},
\emph{Quantum} \textbf{6}, 816 (2022).

\bibitem{JW}
A.~Jaffe and E.~Witten,
\href{https://www.claymath.org/wp-content/uploads/2022/06/yangmills.pdf}{Quantum
Yang--Mills theory}, in \emph{The Millennium Prize Problems},
J.~Carlson, A.~Jaffe and A.~Wiles, eds., Clay Mathematics Institute
and American Mathematical Society (2006).

\bibitem{Feynman}
R.~P.~Feynman,
\href{https://doi.org/10.1016/0550-3213(81)90005-5}{The qualitative
behavior of Yang--Mills theory in $2+1$ dimensions},
\emph{Nucl. Phys. B} \textbf{188}, 479--512 (1981).

\bibitem{Singer}
I.~M.~Singer,
\href{https://doi.org/10.1088/0031-8949/24/5/002}{The geometry of
the orbit space for non-Abelian gauge theories},
\emph{Phys. Scr.} \textbf{24}, 817--820 (1981).

\bibitem{MMM}
V.~Moncrief, A.~Marini and R.~Maitra,
\href{https://doi.org/10.4310/AMSA.2019.v4.n2.a3}{Orbit space
curvature as a source of mass in quantum gauge theory},
\emph{Ann. Math. Sci. Appl.} \textbf{4}, 313--366 (2019).

\bibitem{Mondal}
P.~Mondal,
\href{https://doi.org/10.1007/JHEP12(2023)191}{A geometric approach
to the Yang--Mills mass gap}, \emph{J. High Energy Phys.}
\textbf{12}, 191 (2023).

\bibitem{KKN}
D.~Karabali, C.~Kim and V.~P.~Nair,
\href{https://doi.org/10.1016/S0550-3213(98)00309-5}{Planar
Yang--Mills theory: Hamiltonian, regulators and mass gap},
\emph{Nucl. Phys. B} \textbf{524}, 661--694 (1998).

\bibitem{Nair}
V.~P.~Nair,
\href{https://arxiv.org/abs/2608.10133}{Towards a proof of mass gap
in 3d Yang--Mills theory}, arXiv:2608.10133 (2026).

\bibitem{LuscherBox}
M.~L\"uscher,
\href{https://doi.org/10.1016/0550-3213(83)90436-4}{Some analytic
results concerning the mass spectrum of Yang--Mills gauge theories
on a torus}, \emph{Nucl. Phys. B} \textbf{219}, 233--261 (1983).

\bibitem{KvB}
J.~Koller and P.~van Baal,
\href{https://doi.org/10.1016/0550-3213(88)90665-7}{A non-perturbative
analysis in finite volume gauge theory},
\emph{Nucl. Phys. B} \textbf{302}, 1--64 (1988).

\bibitem{Teper}
M.~Teper,
\href{https://doi.org/10.1103/PhysRevD.59.014512}{$\mathrm{SU}(N)$
gauge theories in $2+1$ dimensions},
\emph{Phys. Rev. D} \textbf{59}, 014512 (1999).

\bibitem{Twist}
M.~Garc\'ia P\'erez, A.~Gonz\'alez-Arroyo, M.~Koren and M.~Okawa,
\href{https://doi.org/10.1007/JHEP07(2018)169}{The spectrum of
$2+1$ dimensional Yang--Mills theory on a twisted spatial torus},
\emph{J. High Energy Phys.} \textbf{07}, 169 (2018).

\bibitem{tHooft}
G.~'t Hooft,
\href{https://doi.org/10.1016/0550-3213(79)90595-9}{A property of
electric and magnetic flux in non-Abelian gauge theories},
\emph{Nucl. Phys. B} \textbf{153}, 141--160 (1979).

\bibitem{Wightman}
A.~S.~Wightman,
\href{https://doi.org/10.1103/PhysRev.101.860}{Quantum field theory
in terms of vacuum expectation values},
\emph{Phys. Rev.} \textbf{101}, 860--866 (1956).

\bibitem{OS1}
K.~Osterwalder and R.~Schrader,
\href{https://doi.org/10.1007/BF01645738}{Axioms for Euclidean
Green's functions}, \emph{Commun. Math. Phys.}
\textbf{31}, 83--112 (1973).

\bibitem{OS2}
K.~Osterwalder and R.~Schrader,
\href{https://doi.org/10.1007/BF01608978}{Axioms for Euclidean
Green's functions II}, \emph{Commun. Math. Phys.}
\textbf{42}, 281--305 (1975).

\bibitem{GJ}
J.~Glimm and A.~Jaffe,
\href{https://doi.org/10.1007/978-1-4612-4728-9}{\emph{Quantum
Physics: A Functional Integral Point of View}}, 2nd ed.,
Springer (1987).

\bibitem{ChatSurvey}
S.~Chatterjee,
\href{https://doi.org/10.1007/978-3-030-15338-0_1}{Yang--Mills
for probabilists}, in \emph{Probability and Analysis in Interacting
Physical Systems}, Springer Proc. Math. Stat. \textbf{283},
1--16 (2019).

\bibitem{YM}
C.~N.~Yang and R.~L.~Mills,
\href{https://doi.org/10.1103/PhysRev.96.191}{Conservation of
isotopic spin and isotopic gauge invariance},
\emph{Phys. Rev.} \textbf{96}, 191--195 (1954).

\bibitem{Wilson}
K.~G.~Wilson,
\href{https://doi.org/10.1103/PhysRevD.10.2445}{Confinement of quarks},
\emph{Phys. Rev. D} \textbf{10}, 2445--2459 (1974).

\bibitem{Luscher}
M.~L\"uscher,
\href{https://doi.org/10.1007/BF01614090}{Construction of a
selfadjoint, strictly positive transfer matrix for Euclidean lattice
gauge theories}, \emph{Commun. Math. Phys.} \textbf{54}, 283--292
(1977).

\bibitem{OSe}
K.~Osterwalder and E.~Seiler,
\href{https://doi.org/10.1016/0003-4916(78)90039-8}{Gauge field
theories on a lattice}, \emph{Ann. Phys.} \textbf{110}, 440--471 (1978).

\bibitem{BFS}
D.~Brydges, J.~Fr\"ohlich and E.~Seiler,
\href{https://doi.org/10.1016/0003-4916(79)90098-8}{On the
construction of quantized gauge fields. I. General results},
\emph{Ann. Phys.} \textbf{121}, 227--284 (1979).

\bibitem{Borgs}
C.~Borgs,
\href{https://doi.org/10.1007/BF01225259}{Confinement, deconfinement
and freezing in lattice Yang--Mills theories with continuous time},
\emph{Commun. Math. Phys.} \textbf{116}, 309--342 (1988).

\bibitem{SZZ}
H.~Shen, R.~Zhu and X.~Zhu,
\href{https://doi.org/10.1007/s00220-022-04609-1}{A stochastic
analysis approach to lattice Yang--Mills at strong coupling},
\emph{Commun. Math. Phys.} \textbf{400}, 805--851 (2023).

\bibitem{Shen}
H.~Shen,
\href{https://arxiv.org/abs/2611.39042}{Anisotropic lattice
Yang--Mills: mass gap at semi-strong couplings},
arXiv:2611.39042 (2026).

\bibitem{Polyakov}
A.~M.~Polyakov,
\href{https://doi.org/10.1016/0550-3213(77)90086-4}{Quark
confinement and topology of gauge theories},
\emph{Nucl. Phys. B} \textbf{120}, 429--458 (1977).

\bibitem{GM}
M.~G\"opfert and G.~Mack,
\href{https://doi.org/10.1007/BF01961240}{Proof of confinement of
static quarks in three-dimensional $\mathrm{U}(1)$ lattice gauge
theory for all values of the coupling constant},
\emph{Commun. Math. Phys.} \textbf{82}, 545--606 (1982).

\bibitem{FS}
J.~Fr\"ohlich and T.~Spencer,
\href{https://doi.org/10.1007/BF01213610}{Massless phases and
symmetry restoration in Abelian gauge theories and spin systems},
\emph{Commun. Math. Phys.} \textbf{83}, 411--454 (1982).

\bibitem{ChatConf}
S.~Chatterjee,
\href{https://doi.org/10.1007/s00220-021-04086-y}{A probabilistic
mechanism for quark confinement}, \emph{Commun. Math. Phys.}
\textbf{385}, 1007--1039 (2021).

\bibitem{AB}
M.~F.~Atiyah and R.~Bott,
\href{https://doi.org/10.1098/rsta.1983.0017}{The Yang--Mills
equations over Riemann surfaces}, \emph{Philos. Trans. Roy.
Soc. London Ser. A} \textbf{308}, 523--615 (1983).

\bibitem{Witten}
E.~Witten,
\href{https://doi.org/10.1007/BF02100009}{On quantum gauge
theories in two dimensions}, \emph{Commun. Math. Phys.}
\textbf{141}, 153--209 (1991).

\bibitem{GKS}
L.~Gross, C.~King and A.~Sengupta,
\href{https://doi.org/10.1016/0003-4916(89)90032-8}{Two dimensional
Yang--Mills theory via stochastic differential equations},
\emph{Ann. Phys.} \textbf{194}, 65--112 (1989).

\bibitem{Driver}
B.~K.~Driver,
\href{https://doi.org/10.1007/BF01218586}{$\mathrm{YM}_2$:
continuum expectations, lattice convergence, and lassos},
\emph{Commun. Math. Phys.} \textbf{123}, 575--616 (1989).

\bibitem{Levy}
T.~L\'evy,
\href{https://arxiv.org/abs/math/0101239}{Yang--Mills measure on
compact surfaces}, \emph{Mem. Amer. Math. Soc.} \textbf{166},
no.~790 (2003).

\bibitem{DN}
N.~V.~Dang and E.~Nohra,
\href{https://arxiv.org/abs/2602.08591}{The Yang--Mills measure on
compact surfaces as a universal scaling limit of lattice gauge models},
arXiv:2602.08591 (2026).

\bibitem{CG}
N.~Charalambous and L.~Gross,
\href{https://doi.org/10.1063/1.4927250}{Neumann domination for the
Yang--Mills heat equation}, \emph{J. Math. Phys.} \textbf{56},
073505 (2015).

\bibitem{CC}
S.~Cao and S.~Chatterjee,
\href{https://doi.org/10.1007/s00220-023-04870-y}{A state space for
3D Euclidean Yang--Mills theories}, \emph{Commun. Math. Phys.}
\textbf{405}, 3 (2024).

\bibitem{CCHS}
A.~Chandra, I.~Chevyrev, M.~Hairer and H.~Shen,
\href{https://doi.org/10.1007/s00222-024-01264-2}{Stochastic
quantisation of Yang--Mills--Higgs in 3D},
\emph{Invent. Math.} \textbf{237}, 541--696 (2024).

\bibitem{BalabanProp}
T.~Ba{\l}aban,
\href{https://doi.org/10.1007/BF01215753}{Propagators and
renormalization transformations for lattice gauge theories. I},
\emph{Commun. Math. Phys.} \textbf{95}, 17--40 (1984).

\bibitem{Balaban}
T.~Ba{\l}aban,
\href{https://doi.org/10.1007/BF01229380}{Ultraviolet stability of
three-dimensional lattice pure gauge field theories},
\emph{Commun. Math. Phys.} \textbf{102}, 255--275 (1985).

\bibitem{Balaban4}
T.~Ba{\l}aban,
\href{https://doi.org/10.1007/BF01238433}{Large field
renormalization. II. Localization, exponentiation, and bounds
for the $R$ operation}, \emph{Commun. Math. Phys.} \textbf{122},
355--392 (1989).

\bibitem{Fed}
P.~Federbush,
\href{https://doi.org/10.1007/BF01225039}{A phase cell approach
to Yang--Mills theory. IV. The choice of variables},
\emph{Commun. Math. Phys.} \textbf{114}, 317--343 (1988).

\bibitem{MRS}
J.~Magnen, V.~Rivasseau and R.~S\'en\'eor,
\href{https://doi.org/10.1007/BF02097397}{Construction of
$\mathrm{YM}_4$ with an infrared cutoff},
\emph{Commun. Math. Phys.} \textbf{155}, 325--383 (1993).

\bibitem{DST}
W.~Dybalski, Y.~Tanimoto and A.~Stottmeister,
\href{https://arxiv.org/abs/2612.00046}{Towards an understanding of
the Yang--Mills existence and mass gap problem},
arXiv:2612.00046 (2026).

\bibitem{OpenAIYM}
OpenAI,
\href{https://github.com/yang-mills-group/OpenAI-YM-20261028}{Wilson
Yang--Mills construction}, Lean sources, October 2026 submission
to the Yang--Mills group.

\bibitem{Assessment}
M.~R.~Douglas, A.~Jaffe, R.~Nissim and F.~Rajasekaran,
\href{https://github.com/yang-mills-group/YM/blob/main/docs/assessment-1.pdf}{Validation
of the OpenAI Yang--Mills construction}, Yang--Mills group
assessment, 10 November 2026.

\bibitem{Cohen}
A.~R.~Cohen,
\href{https://aixiv.online/abs/2612.11065}{Short-distance limits
of the Kogut--Susskind Hamiltonian in $2+1$ dimensions:
$\mathrm{U}(1)$, $\su$ and Wilson's lattice},
aiXiv:2612.11065 (2026).

\bibitem{Uhlenbeck}
K.~K.~Uhlenbeck,
\href{https://doi.org/10.1007/BF01947069}{Connections with $L^p$
bounds on curvature}, \emph{Commun. Math. Phys.} \textbf{83},
31--42 (1982).

\bibitem{Lean}
Y.~Tong, \emph{KogutSusskindGroundState}, Lean sources for the
spectral gaps of the unmodified and pinned Hamiltonians.
\href{https://github.com/YuTong94/KogutSusskindGroundState/tree/6d35c5eaeecb4fc881ac6a1551f310dc5f74f6b8}{Proof revision \texttt{6d35c5e}}.\\
\url{https://github.com/YuTong94/KogutSusskindGroundState}.

\bibitem{Menz}
G.~Menz,
\href{https://doi.org/10.1214/EJP.v19-2997}{A Brascamp--Lieb type
covariance estimate}, \emph{Electron. J. Probab.} \textbf{19},
no.~77, 1--15 (2014).

\bibitem{FILS}
J.~Fr\"ohlich, R.~Israel, E.~H.~Lieb and B.~Simon,
\href{https://doi.org/10.1007/BF01940327}{Phase transitions and
reflection positivity. I. General theory and long range lattice
models}, \emph{Commun. Math. Phys.} \textbf{62}, 1--34 (1978).

\bibitem{DNsk}
C.~M.~Dawson and M.~A.~Nielsen,
\href{https://arxiv.org/abs/quant-ph/0505030}{The Solovay--Kitaev
algorithm}, \emph{Quantum Inf. Comput.} \textbf{6}, 81--95 (2006).

\bibitem{JRS}
S.~Jansen, M.-B.~Ruskai and R.~Seiler,
\href{https://doi.org/10.1063/1.2798382}{Bounds for the adiabatic
approximation with applications to quantum computation},
\emph{J. Math. Phys.} \textbf{48}, 102111 (2007).

\bibitem{BCCKS}
D.~W.~Berry, A.~M.~Childs, R.~Cleve, R.~Kothari and R.~D.~Somma,
\href{https://doi.org/10.1103/PhysRevLett.114.090502}{Simulating
Hamiltonian dynamics with a truncated Taylor series},
\emph{Phys. Rev. Lett.} \textbf{114}, 090502 (2015).

\bibitem{Kitaev}
A.~Yu.~Kitaev,
\href{https://arxiv.org/abs/quant-ph/9511026}{Quantum measurements
and the Abelian stabilizer problem}, arXiv:quant-ph/9511026 (1995).

\bibitem{AL}
D.~S.~Abrams and S.~Lloyd,
\href{https://doi.org/10.1103/PhysRevLett.83.5162}{A quantum algorithm
providing exponential speed increase for finding eigenvalues and
eigenvectors}, \emph{Phys. Rev. Lett.} \textbf{83}, 5162--5165 (1999).

\end{thebibliography}
\end{document}